%% file: main.tex
\documentclass[letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{microtype,graphicx,booktabs}
\usepackage[hyperfootnotes=false]{hyperref}

\usepackage[letterpaper,textwidth=6.98in,textheight=9in]{geometry}
\usepackage{times,natbib,algorithm,algorithmic}
\usepackage{amsmath,amssymb,amsthm,tikz}
\allowdisplaybreaks[2]
\definecolor{inkblue}{HTML}{173F63}
\definecolor{sea}{HTML}{006D68}
\definecolor{clay}{HTML}{A64312}
\definecolor{slate}{HTML}{526371}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\TV}{\operatorname{TV}}

\newcommand{\Ber}{\operatorname{Ber}}
\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\eps}{\epsilon}
\newcommand{\app}[1]{Appendix~\ref{#1}}
\newcommand{\sect}[1]{Section~\ref{#1}}
\newcommand{\thm}[1]{Theorem~\ref{#1}}
\newcommand{\fig}[1]{Figure~\ref{#1}}
\newcommand{\tbl}[1]{Table~\ref{#1}}
\newcommand{\lead}[1]{\textbf{#1}\enspace}
\newcommand{\script}[1]{\texttt{#1}}
\newcommand{\mclass}{\mathcal{J}}

\input{computed}
\newenvironment{resultline}[1]{\def\theequation{#1}\begin{equation}\label{eq:#1}}{\end{equation}}
\makeatletter
\newcommand{\outlineentry}[3]{\Hy@writebookmark{}{#2}{#3}{#1}{toc}}
\makeatother
\begin{document}
\hypersetup{pdftitle={The Value of Repeated Histories in Noisy Imitation Learning},pdfauthor={Zhonghan Wang}}
\twocolumn[\begin{center}
{\Large\bfseries The Value of Repeated Histories in Noisy Imitation Learning\par}\medskip
\href{https://orcid.org/0009-0005-0318-3804}{Zhonghan Wang}\\
Independent Researcher\quad 28 December 2026
\end{center}\bigskip]

\hypersetup{pdfauthor={Zhonghan Wang},pdfsubject={Preprint}}
\input{introduction}

\input{width}

\input{localization}
\input{evidence}

\label{end:main}
\clearpage
\input{statements}
\pdfbookmark[1]{References}{nav-references}
\bibliographystyle{plainnat}
\bibliography{literature}
\clearpage
\appendix
\onecolumn
\input{guide}

\input{app-frequency}
\input{app-analytic}
\input{app-upper}
\input{app-lower}
\input{app-local}
\input{app-accuracy}

\input{app-jointbounds}
\input{app-proxy}
\input{app-finite}
\input{app-separation}
\input{app-forward}
\input{app-degree}
\input{app-experiments}
\end{document}

%% file: computed.tex
\newcommand{\mainrows}{%
Pool, shared frequencies & 3.905 & 5.158 \\
Pair, individual records & 5.002 & 5.465 \\
Brier & \textbf{2.798} & 13.468 \\
Clipped log loss & 2.953 & 7.054 \\
OB & --- & 4.942 \\
OL & --- & \textbf{3.791} \\%
}
\newcommand{\detailrows}{%
Pool & 3.905 & --- & --- & 5.158 & --- & --- \\
Pair & 5.002 & $-1.097$ & $[-1.536,\,-0.658]$ & 5.465 & $-0.307$ & $[-1.459,\,0.845]$ \\
Brier & 2.798 & $1.108$ & $[0.686,\,1.530]$ & 13.468 & $-8.310$ & $[-9.646,\,-6.975]$ \\
Log & 2.953 & $0.952$ & $[0.532,\,1.373]$ & 7.054 & $-1.896$ & $[-3.197,\,-0.596]$ \\
OB & --- & --- & --- & 4.942 & $0.216$ & $[-0.955,\,1.386]$ \\
OL & --- & --- & --- & 3.791 & $1.367$ & $[0.168,\,2.566]$ \\
Legacy & 5.002 & $-1.097$ & $[-1.536,\,-0.658]$ & 5.465 & $-0.307$ & $[-1.459,\,0.845]$ \\
Plug & 14.207 & $-10.301$ & $[-10.770,\,-9.832]$ & 64.418 & $-59.260$ & $[-60.735,\,-57.785]$ \\
Signed & 168.380 & $-164.475$ & $[-167.269,\,-161.681]$ & 198.289 & $-193.132$ & $[-197.680,\,-188.583]$ \\
Zero & 168.573 & $-164.667$ & $[-167.461,\,-161.874]$ & 198.389 & $-193.231$ & $[-197.777,\,-188.686]$ \\%
}
\newcommand{\FirstPool}{(0,10.044489) (1,6.036908) (2,5.618731)}
\newcommand{\FirstPair}{(0,10.044489) (1,10.044489) (2,10.044489)}
\newcommand{\FirstControl}{(0,4.678367) (1,4.678367) (2,4.678367)}
\newcommand{\StressPool}{(0,11.660447) (1,10.558178) (2,10.282777)}
\newcommand{\StressPair}{(0,11.660447) (1,11.660447) (2,11.660447)}
\newcommand{\StressControl}{(0,8.214584) (1,8.214584) (2,8.214584)}
\newcommand{\visitrows}{%
First & 0 & 52 & 0.0000 & 1.255 & 1.255 & 1.185 & 1.581 & --- & --- \\
First & 0 & 4 & 0.4652 & 1.212 & 1.255 & 1.185 & 1.581 & --- & --- \\
First & 0 & 0 & 0.8755 & 1.192 & 1.255 & 1.185 & 1.581 & --- & --- \\
First & 0.25 & 52 & 0.0000 & 3.707 & 3.707 & 2.529 & 2.573 & --- & --- \\
First & 0.25 & 4 & 0.4651 & 3.108 & 3.707 & 2.529 & 2.573 & --- & --- \\
First & 0.25 & 0 & 0.8755 & 2.974 & 3.707 & 2.529 & 2.573 & --- & --- \\
First & 0.5 & 52 & 0.0000 & 10.044 & 10.044 & 4.678 & 4.706 & --- & --- \\
First & 0.5 & 4 & 0.4651 & 6.037 & 10.044 & 4.678 & 4.706 & --- & --- \\
First & 0.5 & 0 & 0.8755 & 5.619 & 10.044 & 4.678 & 4.706 & --- & --- \\
\midrule
Stress & 0 & 52 & 0.0000 & 0.007 & 0.007 & 12.191 & 0.706 & 0.460 & 0.007 \\
Stress & 0 & 4 & 0.5337 & 0.007 & 0.007 & 12.191 & 0.706 & 0.460 & 0.007 \\
Stress & 0 & 0 & 0.9021 & 0.007 & 0.007 & 12.191 & 0.706 & 0.460 & 0.007 \\
Stress & 0.25 & 52 & 0.0000 & 4.728 & 4.728 & 12.745 & 7.448 & 4.506 & 3.152 \\
Stress & 0.25 & 4 & 0.5340 & 4.642 & 4.728 & 12.745 & 7.448 & 4.506 & 3.152 \\
Stress & 0.25 & 0 & 0.9022 & 4.530 & 4.728 & 12.745 & 7.448 & 4.506 & 3.152 \\
Stress & 0.5 & 52 & 0.0000 & 11.660 & 11.660 & 15.469 & 13.009 & 9.861 & 8.215 \\
Stress & 0.5 & 4 & 0.5338 & 10.558 & 11.660 & 15.469 & 13.009 & 9.861 & 8.215 \\
Stress & 0.5 & 0 & 0.9021 & 10.283 & 11.660 & 15.469 & 13.009 & 9.861 & 8.215 \\%
}

%% file: introduction.tex
\begin{abstract}
How much do repeated histories help when each student visit reveals just one noisy teacher action? We seek a single policy competitive with the best candidate in squared Hellinger distance to the clean teacher's trajectory law, even for a teacher outside the class. Let $N$ bound the number of histories per depth that any pair can both reach and on which they disagree, and let $r$ be the horizon times the known replacement rate. With $\ell=\log(eN)$ and $r\ge C_A\ell^3$, the minimax episode count is of order $(Nr/\ell^3)\min\{1,r/\ell^4\}$ for fixed class size, accuracy, confidence and approximation factor $A\ge4000$. Our estimator exploits unusually high counts without knowing visit probabilities, while the converse matches moments of visit intensities and fixed teacher responses. A separate upper bound depends logarithmically on class size.
\end{abstract}

\outlineentry{1}{1. Introduction}{section.1}
\section{Introduction}

Suppose a student follows the same path in two ten-step episodes. The teacher gives an independent suggestion at every step. Choosing either answer at each step yields $2^{10}$ strings from twenty observations. How much information do these strings contain?

A repeated state need not be a repeated history. Imagine attaching a fresh random identifier to every prompt. If all policies ignore the identifier, every student keeps the same loss. Yet a learner that must work for teachers who can read the entire prompt cannot safely pool answers across identifiers. Even when histories coincide, one early answer can enter many comparisons, making the estimates dependent.

We study this question in imitation learning with a known replacement channel. The learner must select one of $M$ policies, and the benchmark is the best of their own trajectory laws relative to the clean teacher. Unrestricted histories can make the price of noise exponential in the cube root of the cumulative noise $r$ \citep{prior}. We identify a structural parameter that can reduce this cost to a polynomial.

\lead{Where repetitions matter.}At a given depth, count the histories that two students can both reach and at which their next-action distributions differ. Take the maximum over pairs and depths. We call the result the \emph{disagreement width}. A policy can reach exponentially many histories while its disagreement width with another policy is one. The teacher is unrestricted even on histories that no two students share.

\lead{What determines the rate.}Write $\ell=\log(eN)$ for a width bound $N$. In the range $r\gtrsim_A\ell^3$, the key scale is $v=r/\ell^3$, the label count per coordinate suggested by the variance of a path comparison. Direct pooling gives a sufficient budget of order $Nv$. When $v$ is smaller than $\ell$, an estimator can instead use the histories that receive unusually many visits. It needs only order $Nv^2/\ell$ episodes, even when the histories with the highest visit probabilities have systematically different teachers. For example, at $r=\ell^{7/2}$, the budgets scale as $N\sqrt{\ell}$ and $N$ (\fig{fig:rate}).

\input{rate-figure}

Histories with too few visits drop out with unknown probabilities. To correct this bias, we construct a signed function of the count whose expectation rises from zero to nearly one on the required scale.

A second obstacle is that many estimates reuse the same records. A backward partition of each trajectory makes the requests nested or disjoint within each group. For nested requests we control both shared counts and shared labels. The converse exploits precisely the ability of an unknown environment to associate a teacher with a visit frequency. Two moment cancellations hide complementary parts of the joint data.

\lead{A separate guarantee for many students.}This matching rate fixes $M$ and the target parameters. We also give a bound uniform in these parameters. It uses the current sampling mixture to decide which parts of a pairwise comparison to omit. Averaging the lost signal over opponents allows us to eliminate a factor of $M$ from a uniform-collection bound. Tracking the first stage at which the rule drops an optimal student controls the loss of any surviving candidate.

\outlineentry{1}{2. Model and Main Result}{section.2}
\section{Model and Main Result}\label{sec:model}

In each episode, before an independent reset, the learner chooses a member of a known class $\{\pi_i\}_{i=1}^M$. It runs that policy for $H$ steps. The reset law and transition kernels are common and unknown. All spaces are finite, with no bound on their sizes. The environment, candidates and teacher may depend on the full history $x=(s_1,a_1,\ldots,s_h)$ preceding an action. The learner can evaluate candidate action probabilities exactly.

After the episode each visited $x$ supplies one label with distribution
\[
       (1-\eta)q_x+\eta\nu_x,\qquad 0\le\eta\le 1/2 .
\]
The rate $\eta$ and replacement rows $\nu_x$ are known. Teacher rows $q_x$ are fixed and unknown. Labels are independent conditionally on the current path and the past. Each revisit gives a fresh draw. The learner cannot query teacher probabilities, reset to a chosen history or request a teacher continuation. The budget is $T$ episodes, or $HT$ labels.

Write $P_i$ and $P_*$ for the trajectory laws induced by candidate $i$ and the clean teacher in this environment. Use squared Hellinger distance normalized as
\[
 \begin{aligned}
  D(P,Q)&=1-\sum_{\tau}\sqrt{P(\tau)Q(\tau)},\\
  L_i&=D(P_i,P_*),\qquad D_*=\min_i L_i .
 \end{aligned}
\]
The output is an index $\hat i$ with
\[
          \Pr\{L_{\hat i}\le A D_*+\eps\}\ge1-\delta .
\]
The class need not contain the teacher. In particular, $D_*$ measures mismatch under whole trajectory laws. The sampling mixture can differ from every candidate.

Let $P_i(x)$ denote the probability of visiting $x$. Put
\[
 \mclass_{ij}=\{x:P_i(x)P_j(x)>0,\ \pi_i(\cdot|x)\ne\pi_j(\cdot|x)\}.
\]
The width is $\max_{i<j,h}|\mclass_{ij}\cap\mathcal{X}_h|$, where $\mathcal{X}_h$ contains all histories at depth $h$. If it is zero all candidates have the same trajectory law. For integer $N\ge1$ let $T_N^*$ denote the least sufficient episode budget uniformly over instances of width at most $N$, at given $M,H,\eta,A,\eps,\delta$. The supremum includes the known replacement kernel. Logs are natural unless marked otherwise. We write $u\ll v$ for $u/v\to0$.

\begin{theorem}[Unknown visit probabilities]\label{th:width}
Fix $M\ge2$, $A\ge4000$, $0<\eps\le1/256$ and $0<\delta\le1/4$. For every integer $N\ge1$, let $\ell=\log(eN)$ and $r=\eta H$. Whenever $r\ge C_A\ell^3$,
\begin{resultline}{M5}
 T_N^*\asymp_{M,A,\eps,\delta}
      \frac{Nr}{\ell^3}\min\left\{1,\frac r{\ell^4}\right\}.
\end{resultline}
One rule attains the upper bound without knowing $N$ or the visit probabilities. The lower bound holds even for adaptive exploratory actions, access to the current label before acting, and arbitrary output policies or trajectory laws.
\end{theorem}

The constants are independent of the horizon, alphabet sizes and minimum positive mass. The proof allows $C_A=256(2^{24}A)^2 5^3$. Smaller thresholds and the precise rate below this range remain open. Both theorems assume exact operations on candidate rows. Appendices~\ref{ap:analytic3} and~\ref{ap:precision} quantify the precision needed for angular integration.

\lead{The value of visit estimates.}Suppose the learner is given $G\ge1$ and, at each visited history, a fixed estimate within a factor $G$ of its probability under the uniform student mixture. Write $T_{N,G}^*$ for the resulting budget. Under the hypotheses of \thm{th:width}, \app{ap:proxy} shows that
\[
    \log\frac{eT_N^*}{T_{N,G}^*}\asymp_{M,A,\eps,\delta}
                    1+\frac{\ell^4}{Gr}.
\]
For $\ell^3\ll r\ll\ell^4$, exact knowledge can save an unbounded factor even though the reset law in the lower construction approaches uniformity in total variation. The original learner can compute ratios of student reaches by canceling common environment factors. It lacks their absolute scale.

%% file: rate-figure.tex
\begin{figure}[t]
\centering
\begin{tikzpicture}[x=4.2cm,y=1.30cm, every node/.style={font=\small}]
 \tikzset{every path/.append style={line width=.55pt}}
 \draw[slate!72,densely dashed] (1,-1)--(1,1.58);
 \draw[slate!72,dotted] (0,1)--(1,1);
 \draw[slate!72,dotted] (.5,-1)--(.5,.50);
 \draw[slate,->] (0,-1.04)--(0,1.72);
 \draw[slate,->] (-.012,-1)--(1.61,-1);
 \draw[slate!90] (0,0)--(1.54,0);
 \foreach \v in {-1,0,1}{
  \draw[slate] (-.018,\v)--(0,\v) node[left=3pt,text=slate] {$\v$};
 }
 \foreach \t/\lab in {0/0,.5/0.5,1/1,1.5/1.5}{
  \draw[slate] (\t,-1)--(\t,-1.06) node[below=1pt,text=slate] {$\lab$};
 }
 \draw[clay,thick,dashed] (0,0)--(1.5,1.5);
 \draw[sea,very thick] (0,-1)--(1,1)--(1.5,1.5);
 \fill[white,draw=sea,line width=.65pt] (0,-1) circle[radius=1.6pt];
 \fill[white,draw=clay,line width=.65pt] (0,0) circle[radius=1.6pt];
 \fill[sea] (1,1) circle[radius=1.7pt];
 \fill[sea] (.5,0) circle[radius=1.7pt];
 \draw[<->,inkblue,line width=.6pt] (.5,.045)--(.5,.46);
 
 \node[anchor=west,text=clay] at (.022,.88) {Direct pooling};
 \draw[clay,line width=.6pt] (.30,.72)--(.36,.42);
 \node[text=sea,anchor=west] at (.66,-.48) {Minimax};
 \draw[sea,line width=.6pt] (.72,-.34)--(.64,.21);
 \node[text=slate,anchor=west,font=\footnotesize] at (.024,1.43) {Power of $\ell$ in $T/N$};
 \node[text=slate,anchor=north,font=\footnotesize] at (.78,-1.32) {Noise exponent $a$};
\end{tikzpicture}
\caption{Episode counts at $r=\ell^{3+a}$ for fixed $a>0$ as $N$ grows. Direct pooling gives a sufficient exponent $a$ in $T/N$. The minimax exponent is $\min(2a-1,a)$. The arrow at $a=1/2$ marks a factor $\sqrt{\ell}$. The two powers agree for $a\ge1$.}
\label{fig:rate}
\end{figure}

%% file: width.tex
\outlineentry{1}{3. Using Histories with Unusually Many Visits}{section.3}
\section{Using Histories with Unusually Many Visits}\label{sec:upper}

First we reduce a policy comparison to a test at one random endpoint. A signed function of the visit count then lets us use tests that require more labels than a typical history receives. Finally we bound the covariance from sharing records. \app{ap:upper} gives the algorithm and constants.

\outlineentry{2}{3.1. From Trajectories to One Endpoint}{subsection.3.1}
\subsection{From Trajectories to One Endpoint}

Fix a pair $i,j$ and orient scores in favor of $i$. At history $x$, write $l_x=\min(P_i(x),P_j(x))$. Allocate endpoint mass
\[
 k_x=l_x-\sum_{x'\text{ child of }x}l_{x'}
\]
with an empty sum at depth $H$. The mass in each subtree is $l_x$, hence $k$ is a probability law. Writing $\bar P=M^{-1}\sum_iP_i$, the ratio $\alpha_x=k_x/\bar P(x)$ at any observed $x$ is computable. The next-state probabilities sum to one and the environmental factors on the path cancel.

Draw one student uniformly and run it once to obtain an \emph{anchor path}. For $W=\sum_{x\text{ on path}}\alpha_x$, the subtree bound \eqref{eq:4} in \app{ap:frequency2} gives $\E W=1$ and $\E W^2\le2M$. Set $\gamma=\eps/256$ and $R_{\rm wt}=2M/\gamma$. When $0<W\le R_{\rm wt}$, draw one endpoint with probability $\alpha_x/W$ and set $W'=W$. Otherwise use weight zero. The expected discarded weight is at most $\gamma$. Write $Z$ for the path and sampled endpoint without labels.

On the prefix ending at the endpoint, evaluate the two candidate action distributions at each successive history. Let $P,Q$ be the products of these rows and $U$ the analogous product of clean teacher rows. These are products along a \emph{fixed student path}. For example, if the teacher first chooses one and then copies the first action, a student starting with zero receives clean labels $10$ while a teacher rollout gives $11$. The following comparison is designed for this difference.

For two rows define
\[
 J(p,p')=\tfrac12\sum_y (p_y-p'_y)^2/(p_y+p'_y)
\]
with zero contribution at common zeros. Let $s_x$ sum $J$ through $x$, stopping inclusively when it first reaches one. Put $e_x=D(P,U)$ and $S_{ij}=\sum_x k_xs_x$. Then
\[
 s_x\le2,\quad D(P_i,P_j)\le4.5S_{ij},\quad
                    \sum_x k_x e_x\le4L_i.
\]
These overlap inequalities follow from the trajectory comparison of \citet{prior}. We reproduce their proofs in \app{ap:frequency2}.

Keep differing rows up to the crossing, or to the endpoint if earlier. Suppose coordinate $u$ is assigned $k_u'$ fresh labels, with these counts specified by the anchor alone. Invert the channel at that coordinate using its empirical frequency $\hat p_u$,
\[
       \widetilde q_u=(\hat p_u-\eta\nu_u)/(1-\eta).
\]
The entries can be negative. A multilinear score of these rows has the same conditional mean as its clean version. Put $z=\sum_u\eta/k'_u$ and $t=1250/A$. The analytic test of \app{ap:analytic}, multiplied by $W'$, gives a score $U_i$ with
\[
 \begin{aligned}
 f_i(Z):=\E[U_i\mid Z]&\ge W'(.55s_x-17e_x/t),\\
 \E[U_i^2\mid Z]&\le C_0\exp(C_1 z^{1/3}).
 \end{aligned}
\]
The mean can depend on the prescribed counts. This is why we prescribe them before drawing the auxiliary paths.

The cube root comes from balancing two costs. On an arc of radius parameter $\rho$ the product factors have modulus at most one and differ from one by $O(t\rho)$. Inverting the noise then costs $\exp(O(t^2\rho^2 z))$ in second moment. The analytic weight used to recover the comparison from the arc costs $\exp(O(1/\rho))$. Choosing $\rho^{-1}$ of order $1+(t^2z)^{1/3}$ gives \eqref{eq:M6}. For $n$ anchors, order $r/\log^3 n$ labels per coordinate would keep the second moment below a small power of $n$. The challenge is to obtain them on an unknown tree.

\outlineentry{2}{3.2. A Signed Statistic for a Poisson Count}{subsection.3.2}
\subsection{A Signed Statistic for a Poisson Count}

Suppose the comparison requires $d$ visits and a batch provides $K\sim\Pois(\lambda)$, with $\lambda$ unknown. Retaining only histories with $K\ge d$ gives almost no signal at $\lambda\ll d$. We need a weight that is zero whenever the comparison cannot be formed and is exactly one at large counts to limit dependence between nested requests.

\begin{lemma}[Count weights]\label{lem:count}
For integers $D\ge256d\ge256$ there is a function $G$ with
\[
 \begin{gathered}
 G(k)=0\ \ (k<d),\quad G(k)=1\ \ (k>D),\\
 |G(k)|\le e^{6D},\qquad 0\le Q(\lambda):=\E G(K)\le1,\\
 1-Q(\lambda)\le4^{-d}\quad
       \text{if }\lambda\ge 2^{17}d^2/D .
 \end{gathered}
\]
\end{lemma}

To see the scale $d^2/D$, construct the derivative of $Q$. Take $m'=\lfloor D/(2d)\rfloor$, $B=16D$ and
\[
 F(x)=\frac{1-T_{m'}(1-2x)}{2(m')^2x},
 \; Q'(y)\propto e^{-y}y^{d-1}F(y/B)^{2d},
\]
where $T_{m'}$ is the Chebyshev polynomial. This density concentrates at scale $B/(m')^2$. Taking a cumulative integral guarantees $0\le Q\le1$. Integration by parts yields $Q(y)=1-e^{-y}P_D(y)$ for a polynomial of degree at most $D$. Hence $G(k)=1-k![y^k]P_D(y)$ is exactly one beyond $D$. At zero, $Q$ vanishes to order $d$, forcing the first $d$ weights to vanish. The tail and coefficient estimates are in \app{ap:upper2}.

Individual weights can be large and negative. For $d=2$ and $D=512$, the construction has 30 negative weights and maximum absolute weight about $7.68\cdot10^6$. Only the expectation may be interpreted as a retained fraction.

\outlineentry{2}{3.3. Collecting the Labels without a Reset Oracle}{subsection.3.3}
\subsection{Collecting the Labels without a Reset Oracle}

A request for a rare terminal history would force all previous coordinates to use its small count. Instead work backward on the list of differing histories. Place a coordinate in segment $j$ when the number of listed coordinates from there to the end lies in $(H2^{-j-1},H2^{-j}]$. For a nonempty segment denote its last history by $x_j$. A path through $x_j$ supplies labels for every coordinate in that segment.

Use $n$ anchors, $L_n=\log n$ and $m=\max\{1,C_2r/L_n^3\}$. For each $j$ with $m2^{-3j/4}\ge1$, collect an independent Poisson batch of mean $n_j=n2^{-j/8}$ from the uniform student mixture. Every pair and anchor uses these same batches. The prescribed count and degree are
\[
 d_j=\lceil c_*m2^{-3j/4}\rceil,\qquad
 D_j=\lfloor b L_n2^{-j/8}\rfloor.
\]
Here $b$ is universal and $c_*$ depends on $M,\eps$. The degree test \eqref{eq:M8} in \app{ap:upper3} ensures $D_j\ge256d_j$. For shorter segments use the anchor's own labels. The segment lengths give $z\le C r/m$, so \eqref{eq:M9} bounds the conditional second moment by $C_0 n^{.01}$.

\begin{algorithm}[t]
\caption{Count-weighted comparison for one anchor}
\label{alg:anchor}
\begin{algorithmic}[1]
\STATE Draw the endpoint and compute $W'$ from the path.
\IF{$W'=0$}
 \STATE Return $(0,0)$.
\ENDIF
\STATE Set $\Phi=1$ and partition the list backward.
\FOR{each nonempty segment $j$ with a batch}
 \STATE Count its $K_j$ visits to $x_j$ in batch $j$.
 \IF{$K_j<d_j$}
  \STATE Return $(0,W')$.
 \ENDIF
 \STATE Draw $d_j$ of the $K_j$ records uniformly without replacement, independently for each anchor.
 \STATE Use their labels throughout the segment.
 \STATE Set $\Phi\gets\Phi G_j(K_j)$.
\ENDFOR
\STATE Use the anchor's labels on the remaining segments.
\STATE Form $U_i$ at these counts and return
\STATE \hspace{1em}$(Y,B')=(\Phi U_i,W'(1-\Phi))$.
\end{algorithmic}
\end{algorithm}

Algorithm~\ref{alg:anchor} reports both a comparison and an estimate of the missing weight. Conditional on the anchor, different batches are independent. With $p(x)=\bar P(x)$ and $Q_Z=\prod_j Q_j(n_jp(x_j))$ over requested batches,
\[
 \E[Y\mid Z]=f_i(Z)Q_Z,\quad
 \E[B'\mid Z]=W'(1-Q_Z).
\]
Every successful subset draw has exactly the prescribed number of labels. The choice of records is independent of their labels, and labels at distinct histories remain independent even within a record. Since $0\le Q_Z\le1$ and $s_x\le2$, we can charge all lost positive signal to the discarded and missing weights. Thus
\[
 \E Y\ge .55S_{ij}-68L_i/t-1.1(\gamma+\E B').
\]
The learner estimates the last term from the same paths. In particular, $\overline{B'}$ can be negative on an individual sample. The sign constraint applies to its expectation.

\lead{Why width per depth is enough.}Take $p_j^*=a2^{-9j/8}/N$ with $a$ small. If the requested $x_j$ has reach below $p_j^*$, then more than $H2^{-j-1}$ listed histories have such small reach, since all subsequent probabilities can only decrease. The expected number of these histories on a path is at most $HNp_j^*$. Markov's inequality bounds the chance of this request by $2a2^{-j/8}$ even though the list depends on the path. Otherwise $n_j p(x_j)D_j\gtrsim d_j^2$ with the constant of Lemma~\ref{lem:count} once
\[
                    n\ \gtrsim\ N m^2/L_n .
\]
Summing these bounds and $4^{-d_j}$ gives $\E B'\le\gamma$. The sufficient condition \eqref{eq:M11} in \app{ap:upper4} is used only in the proof. The learner never tests $N$.

\outlineentry{2}{3.4. Two Sources of Dependence}{subsection.3.4}
\subsection{Two Sources of Dependence}

For a fixed pair, each statistic has conditional second moment at most $V=C_0n^{.022}$ given the paths and subsets, since $\prod_j |G_j|\le n^{.006}$. Consider two anchors. In a given batch, the sets of paths through their requests are disjoint or nested. Disjoint sets give independent Poisson records. For nested requests let $x$ be the ancestor, $p=p(x)$ and $K_x$ its batch count. Equality of the requests is allowed.

\lead{Shared labels.}Fix the subset through the descendant. The chance that the other subset intersects it is at most $d_j^2/K_x$ when both can be drawn. Averaging gives at most $2d_j^2/(n_jp)$. Off such collisions the scores are conditionally independent over labels.

\lead{Shared counts.}Even disjoint subsets need not give independent weights. In the conditional means only, replace the ancestor factor by one in every nested batch. The two modified means are then independent given the anchors. A change requires $K_x\le D_j$ and thus has probability at most $(D_j+1)/(n_jp)$ by the reciprocal Poisson moment. The same comparison on independent copies controls the product of expectations.

For a fixed first anchor, the other path must visit $x$ to request a descendant. Its probability of doing so is at most $p$, canceling the reciprocal $1/p$ in both bounds. Accounting also for the reverse ordering, \app{ap:upper5} gives, for either empirical mean,
\[
 \Var(\overline Y),\ \Var(\overline {B'})
 \le V\left[\frac1n+16\sum_j\frac{(D_j+1)^2}{n_j}\right].
\]
This is $O(n^{-.978}(1+\log^2n))$. The public test \eqref{eq:M12} in \app{ap:upper5} controls this variance and the Poisson overflow probability. We analyze the uncapped experiment and count overflows as failures.

\lead{Certifying one candidate.}Use antisymmetric pair scores and symmetric missing-weight estimates. If every $\overline{B'}_{ij}\le2\gamma$, select the column minimizing $\max_i\overline Y_{ij}$ with zero diagonal. On simultaneous accuracy to $\gamma$, every pair has $\E B'\le3\gamma$. For an optimal index $o$,
\[
      \overline Y_{oj}\ge .55 S_{oj}-(68/t)D_*-6\gamma.
\]
Antisymmetry bounds the maximum entry in column $o$ by $(68/t)D_*+6\gamma$. Comparing with the selected column and using the root-distance triangle inequality proves the target. Conversely, if \eqref{eq:M11} holds, the check passes on this same event. This controls the joint event of a wrong certified answer without conditioning on acceptance.

\lead{The resulting rate.}For $C_A\ell^3\le r\le c_3\ell^4$ with $c_3$ sufficiently small and $N$ large, take $n$ of order $Nr^2/\ell^7$. Then $\log n\gtrsim\ell$, $m=O(r/\ell^3)$, and this budget meets the preceding conditions. For larger $r$, the direct pooling bound \eqref{eq:1} in \app{ap:frequency1} gives $O(Nr/\ell^3)$ for fixed parameters. This also covers the bounded values of $N$ after changing constants. The learner can use a fixed budget fraction for the count procedure and reserve fresh data for a fallback. \app{ap:upper6} specifies the allocation without a width estimate.

\outlineentry{1}{4. Why the Counts Cannot Reveal More}{section.4}
\section{Why the Counts Cannot Reveal More}\label{sec:lower}

A lower bound needs to explain why the learner cannot discover the most useful histories by tracking every revisit. We build a binary instance where a frequent key may have a systematically different teacher. The two hidden worlds make the \emph{joint law} of counts and all their labels close. The teacher is drawn once and then held fixed.

\outlineentry{2}{4.1. Two Hidden Arrays}{subsection.4.1}
\subsection{Two Hidden Arrays}

At reset draw a key $i\in[N]$ with probability proportional to a hidden intensity $\lambda_i$. Later states are constant. Student zero always plays zero and student one takes action one with probability $1/H$ at every step. The only jointly reachable histories are the all-zero prefixes at each key. The teacher takes action one with probability $z_i/H$ even off these prefixes. Replacement is a fair coin.

Take $m=\lceil4\ell\rceil$, $L=2^{24}A$ and
\[
 k=\min\{m,\lfloor r/(256L^2m^3)\rfloor\}\ge1 .
\]
The construction uses two kinds of moment matching.

\lead{Teacher parameters.}There are two distributions $\mu_0,\mu_1$ on $\{0,1,L,4L,\ldots,Lm^2\}$ matching moments through $m$, each putting at least $1-8/L$ mass at the corresponding bit. For $s$ visits to a key, define
\[
 Q_{b,s}=\int\Ber\big(\eta/2+(1-\eta)z/H\big)^{\otimes Hs}
                \,d\mu_b(z).
\]
There is one integral outside the entire product. Expanding the likelihood in orthogonal functions of the $Hs$ Bernoulli labels gives $\TV(Q_{0,s},Q_{1,s})\le e^{-m}$ for $s\le k$ by \app{ap:lower4}. Larger counts can expose the bit.

\lead{Visit intensities.}Set $B=m/100$, $a=k^2/(1600m)$, $\theta=1/(2^{30}A)$ and $\lambda_0=\theta a$. A signed measure $\sigma$ has unit mass at $\lambda_0$ and its other atoms in $[a,B]$. Interpolation at Chebyshev extrema gives
\[
 \begin{aligned}
 \int\lambda^j\,d\sigma&=0,\qquad k<j\le 2m,\\
 \int_{[a,B]}\lambda\,d|\sigma|&\le\lambda_0(8\theta)^k .
 \end{aligned}
\]
The second bound controls the \emph{reset mass} of exceptional keys. Counting how many keys are exceptional would not give this guarantee.

For hidden bit $b$, independently at each key draw $\lambda_i$ from $|\sigma|/\|\sigma\|_1$. At a positive atom draw $z_i$ from $\mu_b$, and at a negative atom from $\mu_{1-b}$. Freeze both arrays. Their joint prior is a distribution over ordinary fixed problems.

\outlineentry{2}{4.2. The Marked Count Experiment}{subsection.4.2}
\subsection{The Marked Count Experiment}

Observe, for each key, an independent Poisson count of mean $\lambda_i$ and all its label strings in order. The learner sees neither latent array. The difference of the two one-key laws on the slice of count $s$ factors as
\[
 \frac{Q_{0,s}-Q_{1,s}}{\|\sigma\|_1}
          \int e^{-\lambda}\frac{\lambda^s}{s!}\,d\sigma(\lambda).
\]
For $s\le k$ the first factor is small. At $k<s\le m$, replacing $e^{-\lambda}$ by its degree-$m$ Taylor polynomial makes the second factor vanish. The remainder and the Poisson tail above $m$ cost at most $e^{-3m}$ each. Total variation over all keys is at most $N(e^{-m}+2e^{-3m})<.01833$.

Conditional on the arrays and the total count, uniformly shuffle the multiset of keys and supply each key's label strings in order. This exactly simulates independent resets with the normalized intensities. Exploratory actions cannot change the state or label parameters, so a common randomized map produces the entire adaptive record, including every student action. If $N\lambda_0\ge64$ and $T\le N\lambda_0/2$, the chance of running out of episodes is below $.001$.

On all but $.01$ of the prior, student $b$ has loss at most $1/(4096A)$. Thus success decodes $b$ by the probability of ever playing one. Even for an output policy evaluated under the hidden reset law, the decoder can compute this event under \emph{uniform} keys. By the first absolute moment bound, the root Hellinger error from this substitution is below $.003$ except on another $.001$ of the prior. The two candidate event laws have squared distance at least $1-e^{-1/2}$. The resulting test would require total variation at least $.476$, a contradiction.

Including $N\lambda_0<64$ by the zero-observation bound gives $\Omega_A(Nk^2/m)$. Before the cap $k=m$ this is $\Omega_A(Nr^2/\ell^7)$. At the cap, known uniform keys and a bound on the entire occupancy tail give $\Omega_{A,\eps}(Nr/\ell^3)$ by \eqref{eq:3} in \app{ap:frequency6}. The small-count threshold $k$ is of order $r/\ell^3$ before it saturates. The intensity interval must reach down to order $k^2/m$ for the second cancellation. This is the same quadratic dependence on the label requirement as the threshold $d^2/D$ in Lemma~\ref{lem:count}.

Together the bounds prove the lower half of \eqref{eq:M5}. \app{ap:lower} also shows how a single unknown transition after a deterministic reset suffices.

%% file: localization.tex
\outlineentry{1}{5. A Separate Bound for Growing Classes}{section.5}
\section{A Separate Bound for Growing Classes}\label{sec:local}

The count construction fixes $M$. To obtain a guarantee uniform in $M$, we change how the learner collects paths. The following bound applies at every horizon.

\begin{theorem}[Localization over candidates]\label{th:local}
Let $M\ge2$, $H\ge1$, $0\le\eta\le1/2$, $A\ge4000$, $0<\eps\le1/256$ and $0<\delta\le1/4$. Write $\ell_N=\log(e+N/A^2)$. A rule using neither $N$ nor $D_*$ returns a single index meeting the target whenever
\begin{resultline}{L1}
 T\ge C\log(M/\delta)
 \left[\frac1\eps+\frac r{\eps^2}
       +\frac{Nr}{\eps A^2\ell_N^3}\right],
\end{resultline}
where $C$ is universal. One learner attains both upper bounds \eqref{eq:M5} and \eqref{eq:L1} up to their respective constants.
\end{theorem}

The first two terms times $\log(M/\delta)$ are necessary even at width one. For varying parameters we can further match the \emph{logarithm} of the budget. With $\mathcal B=\log(M/\delta)$ and $R_0=1/\eps+r/\eps^2$, \app{ap:jointbounds} proves
\[
 \begin{aligned}
 \log(eT_N^*)\asymp{}&\log(e\mathcal B R_0)\\
 &+\min\{\log(1+N/A^2),(r/A^2)^{1/3}\}.
 \end{aligned}
\]
This leaves a multiplicative gap in episode count when all parameters vary.

\outlineentry{2}{5.1. Pooling and Its Variance}{subsection.5.1}
\subsection{Pooling and Its Variance}

Consider a block of $n$ paths sampled from a fixed mixture $P_w=\sum_j w_jP_j$, with no label feedback used inside the block to choose students. Pool all $n_x$ labels at each history $x$ and evaluate a pair score at every endpoint on every path. Give the endpoint weight $\alpha_x=k_x/P_w(x)$ and average the path scores over the block.

In the direct test, first delete every coordinate at which the candidate rows agree. On the remaining coordinates let $P',Q'$ denote the products. The contrast on label vector $y$ is proportional to
\[
          \frac{\sqrt{P'(y)}-\sqrt{Q'(y)}}
               {\sqrt{P'(y)}+\sqrt{Q'(y)}} .
\]
Use zero at a common zero of the reduced products. Reversing the order can introduce dependence on arbitrarily many shared rows. A seven-step example in \app{ap:frequency4} increases the noise second moment from zero to $1008$.

How much can pooling save? Condition on every path in the block. Expand the second moment of the multilinear score by subsets of coordinates carrying fluctuations. A surviving subset must be a chain. Only paths through its deepest member can contribute, and the cost of summing their cross terms cancels one inverse count. For a bounded endpoint test of magnitude $K$, the resulting noise cost is controlled by
\[
 K^2\sum_{u}\beta\prod_{v<u}(1+\beta/n_{x_v}),
 \qquad \beta=4\eta/(1-\eta),
\]
over its retained coordinates. \app{ap:frequency3} gives the full block inequality, including clean-label fluctuations. To see the effect of long paths, set $z=\eta\sum_{v<h}1/n_{x_v}$ over its differing strict ancestors at an endpoint of depth $h$. For $z>4$ the analytic test bounds the noise cost by $Cr\exp(C(z/A^2)^{1/3})$. At a visited node of probability $p$, the other $n-1$ paths give
\[
 \E\frac1{1+\operatorname{Bin}(n-1,p)}
       =\frac{1-(1-p)^n}{np}.
\]
Multiplication by the reach probability leaves the probability of at least one visit. This is how an expected distinct count replaces the total number of visits in the upper bound. It also explains why the same effective width must enter both the numerator and the logarithm in its distributional version (\app{ap:frequency5x1}).

\outlineentry{2}{5.2. Paying for Two Deletions}{subsection.5.2}
\subsection{Paying for Two Deletions}

Uniform collection gives $l_x/\bar P(x)\le M/2$ for every pair. This produces the extra factor $M$ in \eqref{eq:1}. To remove it, sample from current weights $w$ and stop each comparison before the first $l_x>B_0P_w(x)$, where $B_0=4096$. For fixed $i$, let $E_i$ be the event that $P_i(x)>B_0P_w(x)$ at some prefix. All deleted subtrees for this pair lie in $E_i$. Their total overlap mass is at most $P_j(E_i)$. Write~\mbox{$\Delta_i(w)=\sum_jw_jD(P_i,P_j)$}. Averaging the bound over opponents gives
\[
 \sum_jw_jP_j(E_i)\le
       \frac{2\Delta_i(w)}{(\sqrt{B_0}-1)^2}.
\]
This follows by reporting the first crossing and applying Hellinger contraction. Thus the first deletion consumes a small fraction of the signal we seek to estimate.

At a scale $R$, a second deletion drops endpoints until the conditional noise bound is at most $R^2$. Charge the omitted positive signal explicitly in the update. A leave-one-path-out calculation shows that the expected charge is at most $10^{-4}R$ once the block has order
\[
           1/R+r/R^2+Nr/(R A^2\ell_N^3)
\]
episodes and the active diameter is at most $9R$. No union bound over candidate pairs is needed for this expectation.

Clip the \emph{whole} pair score, add the charge and update by exponential weights between blocks. Antisymmetry leaves only the charges in the weighted mean. On a passing stage, the regret and concentration bounds in \app{ap:local5} give, for an active optimizer $o$ with $D_*\le10R/A$,
\[
          .092\Delta_o\le .02 A D_*+.0005R ,
\]
where $\Delta_i$ averages the pre-update $\Delta_i(w)$ over the stage. Estimate it on the same student trajectories. For a run of $j$, the raw statistic $1-\sqrt{P_i(\tau)/P_j(\tau)}$ has mean $D(P_i,P_j)$. Flooring it at $-1000$ raises this mean by at most $.002D(P_i,P_j)$.

Retain candidates whose estimates are at most $R$ and halve the scale. If the optimum first fails this test, then $\Delta_o>.996R$, hence $\Delta_o<.22AD_*$. Every possible later output $j$ satisfies $\Delta_j\le1.008\Delta_o$ at that stage, including the empirical minimizer used if no one survives. The triangle inequality gives $D(P_o,P_j)\le4.02\Delta_o$. This suffices for the original loss target. When $D_*>10R/A$ the diameter already suffices. Otherwise an optimum surviving to the last scale is within $O(\eps)$ of every survivor. Summing the geometrically allocated budgets yields \eqref{eq:L1}.

The count and localized rules each certify a single index or defer to a fresh sample. Each bounds the probability of a wrong certified return against the same $D_*$. The factors therefore do not multiply. \app{ap:local7} gives one rule attaining both theorems, including a direct proof at zero noise. \app{ap:accuracy} treats integration and confidence amplification.

%% file: evidence.tex
\outlineentry{1}{6. What Happens in 200 Episodes?}{section.6}
\section{What Happens in 200 Episodes?}\label{sec:data}

In the worst cell of each design, Pool missed the target in $164/256$ stress runs and $303/512$ first-design runs. Both cells had $\eta=1/2$ and no repeated histories.

We compare two uses of identical records. Pair evaluates the direct test on individual records. Pool uses empirical rows shared across visits. At this budget the count estimator and localized stages are both unavailable. For the noisy setting below with $\eta=1/2$, the count rule requires $\log_{10}T\approx53{,}583{,}040$ to pass its degree test \eqref{eq:M8}. The variance test alone would give about $48$ (\app{ap:budgets}). The experiments evaluate the direct branch only.

We used four binary policies, seven steps, and 200 episodes per learner. Adding an independent identifier of 0, 4 or 52 bits changes repetition while leaving the true losses fixed. The candidates and teachers ignore the identifier. We use $A=4000$, $\eps=1/256$, $\delta=1/8$ and $\eta\in\{0,.25,.5\}$. The first design has 192 settings, including teachers inside and outside the class. The second has 432 settings with zero or rare branches. For the methods in \tbl{tab:finite}, each comparison uses the same paths and labels. We compute losses over the full tree after fixing the decisions. Appendix~\ref{ap:experiments} gives the designs, tie rules, checks and all methods.

\begin{table}[t]
\caption{Mean excess trajectory loss $10^3(L_{\hat i}-D_*)$. Each design averages equally over its settings. OB and OL are the overlap-weighted Brier and log comparisons introduced for the stress design. Lower is better.}
\label{tab:finite}
\centering
\begin{tabular}{@{}lrr@{}}
\toprule
Method & First design & Stress design\\
\midrule
\mainrows
\bottomrule
\end{tabular}
\end{table}

Pooling improves on the same pairwise test with individual records in the first design. The paired difference in table units is $-1.097$ with simultaneous 95\% interval $[-1.536,-.658]$. The stress interval $[-1.459,.845]$ includes zero. Against the best simple control in each design, Pool loses on average. Pool minus Brier is $1.108$ with interval $[.686,1.530]$ in the first design. Pool minus OL is $1.367$ with interval $[.168,2.566]$ in the stress design. Coverage is simultaneous within each design. The first design's 96 out-of-class settings all have $AD_*+\eps>1$, so we emphasize excess loss. In the stress design only the best candidate meets the target in every setting.

\input{revisit-figure}

At $\eta=1/2$ and 52 bits no two episodes in any run shared an initial history (\fig{fig:revisits}). At zero bits repeat fractions reached $.876$ and $.902$. Pool reduced excess loss relative to Pair by $4.426$ and $1.378$ in table units. These are descriptive means. At zero bits all three stress intervals by teacher mode include zero. In the absence of a repeat, the two scores agree record by record.

\lead{When does the decision change?}Two examples isolate the role of repetitions at the same $H,T$ and highest noise level, now with two students. On the pair in \app{ap:finite1}, Pool achieves $L_{\hat i}\le12D_*$ with probability at least $.884$ for every teacher when there is one initial state. Adding a 52-bit identifier makes Pool miss even the original target with probability above $.208$ for a realizable teacher. Brier achieves the factor 12 in both environments with failure probability below $.00015$. In a different misspecified family, Pool errs with probability below $.003$ while Brier errs with probability above $.9893$ on the same records (\app{ap:separation}). Both examples were constructed after the first experiment.

\lead{What variance cannot tell us.}For fixed endpoints the pooled score is the conditional expectation of the individual score given the paths and label histograms. This lowers its variance, but selection uses its sign. In a realizable two-step instance, pooling raises error from $20429/125000$ to $19/100$ (\app{ap:finite2}). At width one, overlap-weighted log and Brier scores can converge to the worse candidate (\app{ap:forward}). More generally, consider a batch of paths collected independently of the labels, followed by one polynomial threshold in all labels. On a width-one family, the minimum degree for confidence $1-\delta$ has order $1+\log(1/\delta)/\log(eA)$ even with unlimited episodes (\app{ap:degree}). The restriction to this decision rule matters. A nonlinear combination of thresholds can fall outside it.

\outlineentry{1}{7. Related Work}{section.7}
\section{Related Work}\label{sec:related}

\lead{Imitation learning.}Interaction changes which histories receive supervision \citep{ross}. Under realizability, the horizon and the value of interaction depend on how demonstrations are obtained \citep{foster,sriraman,lee}. For a known channel, \citet[Theorem~13]{lee} allow approximation through pointwise domination $q_x\le e^\gamma\pi_i(\cdot|x)$ and pay an $H\gamma$ term in expectation. An arbitrarily small teacher mass on an action absent from every candidate can rule out all finite $\gamma$ even at small $D_*$. The guarantee of \citet[Theorem~3.4]{liu} uses full probability feedback. Even the action-feedback model in that work reveals associated probabilities. Robust comparisons for independent observations \citep{baraud} apply to teacher trajectory samples \citep{rohatgi}. Labels on student histories have a different joint law.

The closest result, \citet{prior}, gives the clean guarantee and the unrestricted noise exponent for the same goal. We build on its overlap geometry and analytic factors. Our upper bounds in \eqref{eq:M5}, \eqref{eq:L1} and \eqref{eq:C3} have direct proofs. The optional online procedure retains additional guarantees from that work (\app{ap:frequency5x2}).

\lead{Statistical tools.}Product-form estimators recombine independent coordinates \citep{kuntz}. Here two path comparisons can share a random part of their input. Noisy population recovery already exhibits a cube-root exponent \citep{psw}. Support estimation uses count polynomials and matching priors \citep{wu}, and predicted frequencies can reduce its cost \citep{eden}. Our count polynomial must suppress the first $d$ counts to supply enough labels for a comparison and stabilize at high counts to control nested requests. In the converse, the teacher and intensity cancellations act on different slices of one marked experiment.

\outlineentry{1}{8. Discussion}{section.8}
\section{Discussion}

At $r=C_A\ell^3$, \eqref{eq:M5} costs order $N/\ell$ episodes. Under uniform resets the expected visits per key then tend to zero. The learner can still exploit the few keys observed unusually often. For fixed $M,A,\eps,\delta$, \eqref{eq:C2} gives a broader criterion. The budget grows at most polynomially in $H$ exactly when
\[
        \min\{\log(1+N),r^{1/3}\}=O(\log(eH)).
\]
Even two states per layer can give exponential cost in $r^{1/3}$ when policies can use the full history \citep[Appendix~D.6]{prior}.

Under our sufficient threshold the minimum in \eqref{eq:M5} is below one only for $\ell>C_A$ (\app{ap:budgets}). The explicit estimator remains far from practical. Its degree test must supply enough labels per segment while limiting the product of signed weights. Even at $m=1$, \eqref{eq:M8} forces $n\ge(2^{20}M/\eps^2)^{512/(b\log4)}$ for this construction. Can we exploit unusually high counts at moderate budgets? Matching episode counts when $M,A,\eps,\delta$ vary together also remains open.

%% file: revisit-figure.tex
\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.26cm,y=.34cm,every node/.style={font=\footnotesize}]
 \def\showcurve#1#2{\edef\coords{#2}\draw[#1] plot coordinates {\coords};}
 \foreach \dx/\panel in {0/First design,2.80/Stress design}{
  \begin{scope}[shift={(\dx,0)}]
   \foreach \y in {4,6,8,10,12}{
     \draw[slate!65,line width=.52pt] (-.12,\y)--(2.12,\y);
     \ifdim\dx pt=0pt \node[left,text=slate] at (-.12,\y) {$\y$};\fi
   }
   \node[inkblue,font=\small\bfseries] at (1,13.25) {\panel};
   \foreach \x/\bits in {0/52,1/4,2/0}{
     \node[text=slate] at (\x,3.19) {$\bits$};
   }
  \end{scope}
 }
 \showcurve{clay,thick,dashed}{\FirstPair}
 \showcurve{inkblue,thick,densely dotted}{\FirstControl}
 \showcurve{sea,very thick,mark=*,mark size=1.55pt}{\FirstPool}
 \node[clay,anchor=west] at (.81,10.78) {Pair};
 \node[sea,anchor=west] at (1.15,6.78) {Pool};
 \node[inkblue,anchor=west,fill=white,inner sep=.8pt] at (.09,4.72) {Brier};
 \begin{scope}[shift={(2.8,0)}]
   \showcurve{clay,thick,dashed}{\StressPair}
   \showcurve{inkblue,thick,densely dotted}{\StressControl}
   \showcurve{sea,very thick,mark=*,mark size=1.55pt}{\StressPool}
   \node[clay,anchor=west,fill=white,inner sep=.8pt] at (1.37,11.7) {Pair};
   \node[sea,anchor=west] at (.97,9.62) {Pool};
   \node[inkblue,anchor=west,fill=white,inner sep=.8pt] at (.17,8.22) {OL};
 \end{scope}
 \node[text=slate,rotate=90] at (-.69,8) {Excess loss $\times\,10^3$};
 \node[text=slate] at (2.4,2.1) {Identifier length in bits};
\end{tikzpicture}
\caption{More repeats at fixed noise $\eta=1/2$. Each point shows mean excess loss in units of $10^{-3}$. Shorter identifiers allow more pooling on the same random draws. At 52 bits Pool and Pair coincide. The dotted line is the best control on average within each full design. These are descriptive means.}
\label{fig:revisits}
\end{figure}

%% file: statements.tex
\pdfbookmark[1]{AI Disclosure Statement}{nav-ai}
\section*{AI Disclosure Statement}
Zhonghan Wang directed the research, set its objectives and verification criteria, and takes responsibility for the work. Generative AI tools contributed substantially to formulating claims, deriving upper and lower bounds, developing and revising proofs, comparing prior results and designing mathematical checks. They also helped design the synthetic experiments, implement and run the simulators, analyze the results and draft the manuscript, tables and figures. A separate model family examined earlier drafts for counterexamples and gaps. Checks included rederivations, comparisons with cited theorem statements, exact finite calculations, interval bounds and replays from fixed seeds. The numerical checks cover the specified cases. The simulators draw observations from the stated probability models. Reproduction requires no generative AI.

\pdfbookmark[1]{Impact Statement}{nav-impact}
\section*{Impact Statement}
A learner can extract information about a policy from sampled responses even when the service withholds action probabilities. Repeated interactions can make such responses more informative. These results motivate attention to authorization, consent and limits on repeated queries when providing access to a teacher. The minimax lower bounds give no privacy guarantee for an individual teacher. A small average trajectory loss can also conceal severe errors on rare histories. Applications in which those histories matter require separate evaluation of their consequences.

%% file: guide.tex
\pdfbookmark[1]{Guide to the Appendices}{nav-guide}
\section*{Guide to the Appendices}\label{guide}

\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llr@{}}
\toprule
Where to look & Main argument or calculation & Page\\
\midrule
\app{ap:frequency} & Uniform collection, label reuse, online fallback and a fixed-table lower bound & \pageref{ap:frequency}\\
\app{ap:analytic} & Analytic factors and the angular integral & \pageref{ap:analytic}\\
\app{ap:upper} & \thm{th:width}, count weights and dependence between anchor paths & \pageref{ap:upper}\\
\app{ap:lower} & \thm{th:width}, unknown intensities and adaptive records & \pageref{ap:lower}\\
\app{ap:local} & \thm{th:local}, weighted deletion, updates and first loss of an optimum & \pageref{ap:local}\\
\app{ap:accuracy} & Quadrature, confidence amplification and actual use of the budget & \pageref{ap:accuracy}\\
\app{ap:jointbounds} & Matching log budgets and a direct bound for unrestricted replacement & \pageref{ap:jointbounds}\\
\app{ap:proxy} & Visit estimates with a known multiplicative error bound & \pageref{ap:proxy}\\
\app{ap:finite} & A finite guarantee and a reversal between score and decision risk & \pageref{ap:finite}\\
\app{ap:separation} & Pooling and forward losses on identical data & \pageref{ap:separation}\\
\app{ap:forward} & Width-one obstructions for forward losses and affine decisions & \pageref{ap:forward}\\
\app{ap:degree} & A degree bound for one threshold after label-independent collection & \pageref{ap:degree}\\
\app{ap:experiments} & Algorithms, designs, intervals and reproducibility & \pageref{ap:experiments}\\
\bottomrule
\end{tabular*}

\paragraph{Reading the proofs.}
For \eqref{eq:M5}, the upper bound starts from \eqref{eq:4}--\eqref{eq:5} and the test in \app{ap:analytic}. It uses the count construction \eqref{eq:M7} in the intermediate range. At larger $r$ the simpler \eqref{eq:1} suffices with $M$ fixed. The converse combines \eqref{eq:M1} for hidden reset probabilities with \eqref{eq:3} for known uniform keys. For \eqref{eq:L1} the essential inputs are \eqref{eq:7}--\eqref{eq:9}, \eqref{eq:16}--\eqref{eq:17} and the refined endpoint inequality \eqref{eq:L2}. This second argument does not use the count polynomial.

\paragraph{One rule, several budgets.}
The combined rule starts in \app{ap:upper6}. At positive noise it tries the count procedure if available. If needed it proceeds to \app{ap:local7} for localization, then \app{ap:frequency5x2} for the frequency rule and an optional online learner. At zero noise it uses the explicit clean choice in \app{ap:frequency5x2}. Skipped procedures cost no episodes. Each certificate bounds the joint event of returning an index and missing the same target. The output is always one index.

For a proof of both theorem statements without invoking the online results, use the alternative in \app{ap:local7}. The zero-noise argument is at the end of \app{ap:local6}. The unrestricted upper bound in \eqref{eq:C3} also follows directly from localization in \app{ap:jointbounds4}. The online results supply the sharper explicit clean guarantee and adaptation to a domination bound.

\paragraph{Notation.}
We keep $M,H,\eta,A,\eps,\delta,r,N,L_i,D_*$ fixed in meaning. The local comparison parameters $m,t,L,R$ and the probability laws denoted by $P,Q,U$ are defined separately in each argument. The weight cutoff $R_{\rm wt}$ in \app{ap:upper1} and the scales $R_s$ in \app{ap:local6} play separate roles. The products attached to a fixed prefix differ from the trajectory laws $P_i$. We use $E$ and $\E$ for expectation. Constants denoted by $c,C$ can change between displays. Subscripts on order relations indicate which parameters may enter the constants.

%% file: app-frequency.tex
\outlineentry{1}{A. Uniform Collection and the Cost of Reusing a Label}{appendix.A}
\section{Uniform Collection and the Cost of Reusing a Label}\label{ap:frequency}
\outlineentry{2}{A.1. Result and Scope}{subsection.A.1}
\subsection{Result and Scope}\label{ap:frequency1}

In each of $T$ episodes choose one member of a known class of $M\ge2$ policies before an independent reset. Run it for all $H$ steps in a common unknown environment. The finite state and action spaces can be arbitrarily large. All kernels, candidates and the fixed teacher may depend on the complete history. At each visited pre-action history $x$ obtain one conditionally independent action with law $(1-\eta)q_x+\eta\nu_x$ after the episode. The number $\eta\in[0,1/2]$ and the rows $\nu_x$ are known. The teacher rows $q_x$ are unknown. No label changes the path. The method uses no other teacher access. Rows are evaluated exactly for the candidates. Across visits to the same history, fresh independent label draws use the same fixed parameters. This describes the conditional sampling mechanism, without conditioning on future adaptive choices. The upper bounds return a single index. We relax the output requirement in the converses.

Let $P_i,P_*$ be the candidate and clean teacher trajectory laws, $D(P,Q)=1-\sum\sqrt{PQ}$, $D_{ij}=D(P_i,P_j)$, $L_i=D(P_i,P_*)$, $D_*=\min_i L_i$ and $r=\eta H$. For a pair let
\[
 {\cal J}_{ij}=\{x:P_i(x)P_j(x)>0,\ \pi_i(\cdot|x)\ne\pi_j(\cdot|x)\}.
\]
These are complete histories, even when different histories give the same current state. Define the width $N$ as the maximum over pairs and depths of the number of these histories at that depth. The method is given neither $N$ nor the visitation laws. It does not assume a known partition of the teacher's rows. It only pools exact matches of a complete history.

\textbf{Uniform collection bound.} Let $0<\epsilon\le 1/256$, $0<\delta\le1/4$ and $A\ge4000$. Write $\ell_N=\log(e+N/A^2)$ and $R_0=1/\epsilon+r/\epsilon^2$. With unrestricted computation, the following sufficient sample size has a universal constant $C$.
\begin{resultline}{1}
 T\ \ge\ C M\log(M/\delta)
 \left[R_0+\frac{Nr}{\epsilon A^2\ell_N^3}\right].
\end{resultline}
There is also a single rule that succeeds whenever \eqref{eq:1} \emph{or} the worst-case budget of \citet[Theorem~2]{prior} holds, with universal constant changes. Success means $\Pr\{L_{\widehat i}\le A D_*+\epsilon\}\ge1-\delta$. The rule takes $T,\delta,\epsilon,A$ as inputs. It preserves adaptation to unknown noise domination. For clean labels we combine \eqref{eq:14} with the existing online rule to obtain a choice with factor 240 and $O(\log(M/\delta)/T)$ remainder. \app{ap:frequency5} gives a finer guarantee in terms of observed counts and a distributional version involving distinct, shared, visited histories.

For $M=2$, any integer $N\ge1$, and
\begin{resultline}{2}
 r\ \ge\ C_0 A^2\ell_N^4,
\end{resultline}
every procedure that succeeds on the class of width at most $N$ needs
\begin{resultline}{3}
 T\ \ge\ c\left[R_0\log(1/\delta)+\frac{Nr}{\epsilon A^2\ell_N^3}\right].
\end{resultline}
This lower bound permits arbitrary exploration, knowledge of the environment and arbitrary output trajectory laws. The second term holds for all $A\ge1$ subject to \eqref{eq:2}. The first term needs no condition \eqref{eq:2}. In particular, for two candidates and fixed confidence the dependence on $N,r,A,\epsilon$ matches under \eqref{eq:2}. For fixed $A,\epsilon,\delta$ and growing $N$ this gives order $Nr/\log^3 N$ in that regime. Neither the lower bound outside \eqref{eq:2} nor a sharp dependence on $M$ or on varying confidence in the width term is asserted here.

The disagreement width can be large even on a binary tree with only one environmental state. It can be one when the candidates share a single narrow branch of arbitrarily many histories at different depths. In particular the common width does not bound the total number of teacher rows or the support of a single candidate. All costs above count episodes. Multiply by $H$ for teacher calls.

\outlineentry{2}{A.2. The Comparison Tree}{subsection.A.2}
\subsection{The Comparison Tree}\label{ap:frequency2}

Here and below a prefix means the complete history through the current state, before the current action. We use the overlap and analytic constructions of \citet{prior}. The steps that allow observed frequencies, record-dependent tests and a repeated-table converse are given separately below.

For a pair $i,j$ put $a=P_i(x),a'=P_j(x)$, $l_x=\min(a,a')$, $p=\pi_i(\cdot|x)$ and $p'=\pi_j(\cdot|x)$. Define $k_x=l_x$ at depth $H$ and $k_x=l_x-\sum_y\min(ap_y,a'p'_y)$ elsewhere. The sum of $k$ in the subtree below and including $x$ is $l_x$, since the next state kernel is common. Thus $k$ is a probability law. Under the uniform per-episode mixture $\bar P=M^{-1}\sum_j P_j$, write $\alpha_x=k_x/\bar P(x)$ on observed prefixes. These ratios use only products of candidate probabilities, with common environment factors canceled. Put $m=M/2$, so $l_x/\bar P(x)\le m$ for distinct candidates.

For any nonnegative function $f_x$ of a prefix,
\begin{resultline}{4}
 E_{\bar P}\sum_h\alpha_{x_h} f_{x_h}=\sum_x k_x f_x,\qquad
 E_{\bar P}(\sum_h\alpha_{x_h} f_{x_h})^2\le4m\sum_x k_x f_x^2.
\end{resultline}
For the second inequality let $V_h=\sum_{v\le h}\alpha_{x_v} f_{x_v}$. The conditional expected remaining sum of $\alpha$ including $h$, given the prefix but marginalizing the executed index, is $l_{x_h}/\bar P(x_h)\le m$. Expanding $V_h^2$ in increments therefore gives $E\sum_h\alpha_{x_h} V_h^2\le m E V_H^2$. Use $V_H^2\le 2\sum_h\alpha_{x_h} f_{x_h} V_h$ and Cauchy--Schwarz. The same proof holds when $f$ includes independent labels seen through the prefix. The uniform frequency score uses the weights without normalizing by their realized sum.

On the history ending at $x=x_h$, let $P,Q,U$ be the products of the candidate $i$, candidate $j$ and teacher rows at the successive prefixes of this history. Write $d_x^\circ=D(P,Q)$, $e_x=D(P,U)$. Let
\[
 J(p,p')=\tfrac12\sum_y(p_y-p'_y)^2/(p_y+p'_y).
\]
A zero over zero contributes zero. Write $s_x$ for the sum of $J$ through $h$, stopped inclusively the first time it reaches one. Thus $s_x\le 2$. Put $S^\circ=\sum k d^\circ$ and $S=\sum k s$. We use
\begin{resultline}{5}
 \sum k e\le4L_i,\qquad D_{ij}\le6S^\circ,\qquad D_{ij}\le(9/2)S.
\end{resultline}
The full $k$ gives the same stopped sum as moving all descendant mass to the first crossing. These are the transfer and two distance inequalities of \citet[Appendix~A]{prior}. For completeness, the following gives their derivation.

The sum of $\sqrt{aa'}D(p,p')$ over all histories telescopes to $D_{ij}$ by common transitions. For a teacher comparison let $e_v^0$ be the local row loss and let $u_v=e_v^0\prod_{b<v}(1-e_b^0)$. Then $\sum k e=\sum_x l_xu_x\le\sum_xP_i(x)u_x$. Apply the same randomized first-stop kernel with hazards $e_v^0$ to the candidate and teacher paths, retaining a distinct no-stop outcome. At the stopped outcomes $v_x=P_i(x)u_x,w_x=P_*(x)u_x$. Contraction of Hellinger distance under a kernel follows from Cauchy--Schwarz on each output. Thus $\sum v_x\le\sum(\sqrt v_x-\sqrt w_x)^2+2\sum\sqrt{v_xw_x}\le2L_i+2L_i$. The last term uses the telescoping identity for $e_v^0$. This kernel is an analysis device.

For the clean distance set $d=D(p,p')$, $c_x=\prod_{v<h}(1-d_v)$. Then $S^\circ=\sum_x l_x c_x d$. The potential $G=2aa'/(a+a')$ is zero at the origin. For $0<a\le a'$ and $v=a/a'$, its local decrease before discount is
\[
 \frac{2av}{(1+v)^2}\sum_y\frac{(p_y-p'_y)^2}{vp_y+p'_y}\le\frac{4a}{1+v}d,
\]
where $v(\sqrt{p_y}+\sqrt{p'_y})^2\le(1+v)(vp_y+p'_y)$. Discounting children by $1-d$ costs at most $Gd$. Summing the decreases of $c_xG$ gives at most $6S^\circ$. The initial sum is one and the last is at most the leaf affinity.

For the stopped distance set $G=(3l-l^2/\max(a,a'))/2$ with value zero at the origin. It lies below both $3l/2$ and $\sqrt{aa'}$. With $\phi(z)=G(z,1)$, for $0<v\le1$,
\[
 2(\phi(v)+\phi'(v)(z-v)-\phi(z))\le 3(z-v)^2/(z+v).
\]
For $z\le1$ the left side is $(z-v)^2$. For $z\ge1$, multiply the difference right minus left by $z+v$. Its value and derivative at one are $(2-v)(1-v)^2,(1-v)(3-v)$ and its second derivative is $4v-2v/z^3\ge0$. Substitute $z=vp_y/p'_y$ and multiply by $a'p'_y$ with the limit at zero. Summing cancels the tangent and bounds the local decrease of $G$ by $3lJ$. By symmetry, and zero decrease for $l=0$, this covers all histories. Up to first crossings these terms sum to at most $3S$. The remaining drop below disjoint crossing nodes is at most $3/2$ times their total $l$, at most $3S/2$. Telescoping proves \eqref{eq:5}.

\outlineentry{2}{A.3. Conditional Variance with Shared Histories}{subsection.A.3}
\subsection{Conditional Variance with Shared Histories}\label{ap:frequency3}

Collect a block of $n$ independent paths with uniform candidate draws, without using this block's labels to choose these paths. Condition on the paths $X$. The number of paths through $x$ is $n_x$. At each visited history form the signed row
\[
 \widetilde q_x=\frac{\widehat p^{\,obs}_x-\eta\nu_x}{1-\eta}.
\]
Here $\widehat p^{\,obs}_x$ is the frequency vector of the $n_x$ labels. Do not project or clip the row. Apply functions to these rows by multilinear extension. Independence across histories conditional on the paths gives the clean expectation, including when a true row has zeros. Dependence across paths remains.

A statistic in one block has the form
\begin{resultline}{6}
 Z=\frac1n\sum_{a=1}^n\sum_{h=1}^H
 \alpha_{ah}\left(\bigotimes_{v\le h}\widetilde q_{x_{av}}\right)F_{ah}.
\end{resultline}
Here indices $a,h$ specify trajectory and depth. The real endpoint functions may use all of $X$ and must be independent of the labels given $X$. A discarded endpoint has $F=0$. Let $Z^0$ use empirical latent clean labels, coupled by putting the replacement channel after a clean draw. Then $E[Z\mid X,\text{latent labels}]=Z^0$. The latent labels are never available to the learner.

\textbf{Variance lemma.} For each nonzero endpoint let $I_{ah}$ be an ordered set of coordinates on which it depends. If $|F_{ah}|\le K$, define
\begin{resultline}{7}
 \beta=4\eta/(1-\eta),\qquad
 B_{ah}=K^2\sum_{v\in I_{ah}}\beta
                    \prod_{u\in I_{ah},\,u<v}(1+\beta/n_{x_{au}}).
\end{resultline}
For a complex product $\prod_{v\in I}g_v(y_v)$, $|g_v|\le1$, $|g_v-1|\le d$, replace $K$ by one and $\beta$ by $\beta d^2$. Constants added to the test are irrelevant to this noise bound. Taking a real or imaginary part cannot increase it. A linear combination or integral satisfies the triangle inequality in $\sqrt B$, using absolute coefficients. For zero functions set $B=0$. Then
\begin{resultline}{8}
 E[(Z-Z^0)^2\mid X]\le
 V(X):=\frac1{n^2}\sum_a
              \left(\sum_h\alpha_{ah}\sqrt{B_{ah}}\right)^2.
\end{resultline}
For clean label fluctuations,
\begin{resultline}{9}
 \operatorname{Var}(Z^0\mid X)
 \le n^{-2}\sum_a
 E_{U_a}\left(\sum_h\alpha_{ah}F_{ah}(Y_{1:h})\right)^2 .
\end{resultline}
Here $U_a$ is the product of the true clean rows on path $a$. The count of the last noise interaction does not occur in each product in \eqref{eq:7}.

\emph{Proof.} For one draw write $D_x= \operatorname{Cov}(\mathbf e_{Y^0})$ and
\[
 B_x^0= E\operatorname{Cov}\left(
 (\mathbf e_Y-\eta\nu_x)/(1-\eta)\mid Y^0\right).
\]
For a visited row, its second-moment matrices for the noisy signed and latent empirical rows are respectively $q_xq_x^\top+(D_x+B_x^0)/n_x$ and $q_xq_x^\top+D_x/n_x$.

If $v(y)$ belongs to a Hilbert space and has norm at most $K$, contraction against $B_x^0$ gives a squared norm at most $\beta K^2$. Conditional on the clean label $y$, set $a=\|v(y)\|/K\le1$. The second moment of the as-yet unscaled vector is at most $K^2[(1-\eta)a^2+\eta]$ and its mean has norm at least $K[(1-\eta)a-\eta]_+$. Subtracting the square gives at most $4K^2\eta(1-\eta)$, since the difference increases up to $a=1$ and $\eta\le1/2$. Divide by $(1-\eta)^2$. Constant vectors lie in the null space of $B_x^0$. The inequality also holds for $K=0$.

Regard each path function $F_a=\sum_h\alpha_{ah}F_{ah}$ as a function of the union of all visited coordinates, constant outside its path. Expand the difference of the two product second moments on this union. This gives the conditional variance of the residual by the coupling. Each summand is a positive semidefinite tensor indexed by $\varnothing\ne R\subseteq S$, using $B_x^0$ on $R$, $D_x$ on $S\setminus R$ and $q_xq_x^\top$ elsewhere, with scalar $\prod_{x\in S}1/n_x$. Write $\|f\|_{S,R}$ for the corresponding seminorm before scalar multiplication. For complex functions use the Hermitian inner product. A function independent of any coordinate of $S$ has seminorm zero. Thus $S$ must lie on one chain. If $w$ is its deepest node,
\[
 \left\|\sum_a F_a\right\|_{S,R}^2
       \le n_w\sum_a\|F_a\|_{S,R}^2 .
\]
At most $n_w$ paths contain that chain. This is the cross-path cost. For $u$ the deepest node of $R$, $n_w\le n_u$. After this replacement, summing over $S\supseteq R$ gives the original $B_x^0$ on $R$, and the second moment $q_xq_x^\top+D_x/n_x$ on each other coordinate. The latter is dominated in positive semidefinite order by $\operatorname{diag}(q_x)$. Multiplication by other positive semidefinite tensor factors preserves the order. The scalar left is $\prod_{x\in R\setminus\{u\}}1/n_x$.

For each path the square root of this sum of quadratic forms is a seminorm. Apply the triangle inequality over its endpoints. On one endpoint, successive Hilbert-space contractions cost at most $K^2\beta^{|R|}$, including the integration over ordinary coordinates. For the product case a noise coordinate can first subtract one, giving the improved factor $\beta d^2$ on each such coordinate. Summing over $R$ by its deepest member proves \eqref{eq:7}--\eqref{eq:8}. This argument extends the product-measure expansion in \citet[Theorem~1 and the unequal-size extension]{kuntz} to the shared-path noise calculation. The product-empirical construction itself is classical.

For \eqref{eq:9}, independently permute the clean label assignments within each visited node. Conditional on paths and clean histograms, averaging the raw sum over these permutations gives $Z^0$, since a path visits each full history only once. Before that conditioning the raw path summands are independent given $X$. The variance inequality for conditional expectations proves \eqref{eq:9}.

\textbf{Checks of scale.} At one shared node copy the statistic $1-2Y^0$ on all $n$ paths with clean label zero, $\eta=1/2$ and replacement one. The recombined variance is $4/n$ instead of the erroneous $4/n^2$ obtained by treating these uses as independent. With $H$ such shared nodes, all paths identical and one product of these signs per path, the variance is $(1+4/n)^H-1$, equal to \eqref{eq:8}. With fair independent clean bits and no noise the corresponding variance is $n^{-H}$ instead of $1/n$ before recombination. These are sharpness examples for this calculation only. See exact enumeration (\texttt{exact\_variance.py}).

\outlineentry{2}{A.4. Choice of Comparison and Cutoff}{subsection.A.4}
\subsection{Choice of Comparison and Cutoff}\label{ap:frequency4}

\textbf{Direct test and common zeros.} On the prefix ending at $x_h$ with positive weight, first form $I_h=\{v\le h:\pi_i(\cdot\mid x_v)\ne\pi_j(\cdot\mid x_v)\}$. Delete every other coordinate \emph{before taking products}. Write $P',Q',U'$ for products on $I_h$ (the empty product is one). On this smaller space define
\[
 f(y)=\frac{\sqrt{P'(y)}-\sqrt{Q'(y)}}{\sqrt{P'(y)}+\sqrt{Q'(y)}} ,
\]
using zero if both reduced products vanish. Extend as a constant in deleted coordinates. For clean labels set $F=f$. The distance $d^\circ$ is unchanged and $D(P',U')\le e$, so full-prefix $d^\circ,e$ still work. For every endpoint
\begin{resultline}{10}
 E_U f\ge d^\circ/2-2e,\qquad E_U f^2\le4(d^\circ+e).
\end{resultline}
For this calculation alone use $P,Q,U$ for the reduced products. For the first inequality put $g=\sqrt P,g'=\sqrt Q,v=(g+g')/2$. Expand $U$ about $v^2$, use $2fv=g-g'$, $\sum f v^2=0$ and $f\ge-1$. For the second, $E_P f^2\le 2d^\circ$ and $U\le2P+2(\sqrt U-\sqrt P)^2$.

For $\eta>0$ take
\[
 t=\max\{1250/A,\ 1/(3\sqrt{1+r})\}\le1/3,\qquad
 z_{ah}=\eta\!\!\sum_{\substack{v<h\\x_{av}\in{\cal J}_{ij}}}1/n_{x_{av}} .
\]
On an endpoint with $\alpha>0$, membership in $\mathcal J_{ij}$ along the path uses just the two known action rows, since both prefix masses are positive. Ignore all zero-weight endpoints. Smaller $z$ means more visits to the relevant ancestors. The two possible endpoint functions obey
\begin{resultline}{11}
 E_U F\ge .55s-(17/t)e,\qquad E_U F^2\le64s+100 e/t^2 .
\end{resultline}
For $z\le4$ use $4f$ on $I_h$ as just defined in \eqref{eq:10}, including differing rows after any crossing. Using full products and then setting common zeros to zero would allow deleted coordinates to influence the test, invalidating \eqref{eq:7}. Indeed $d^\circ\ge1-\exp(-s/2)\ge(1-\exp(-1))s/2$ by $D\le J\le2D$ and $s\le2$. Also $d^\circ\le s$, including when the crossing occurred earlier. Use \eqref{eq:7} with $K=4$ on $I_h$. For instance, at $H=7,n=1,\eta=1/2$ take six common deterministic zero rows with deterministic zero teacher and replacement one. At the last row let only the second candidate take one deterministically, with teacher and replacement zero. The full-product residual has second moment $16(2^6-1)=1008$, exceeding the bound $64$ for one coordinate. The reduced statistic is constant $4$. See the implementation check (\texttt{test/zero\_regression.cpp}).

For $z>4$ use the analytic endpoint through the first crossing or the current history, whichever is earlier. The construction and the constants of \eqref{eq:11} are detailed in \app{ap:analytic}. It is the unmasked test of \citet{prior} averaged over its angle. In that lemma set
\[
 \rho^{-1}=\max\{1,(2^{27}t^2 z)^{1/3}\},\qquad c_0=4/9 .
\]
The function is the imaginary part of a centered integral of products with weight of total absolute mass at most $\rho\exp(22/\rho)/(\pi c_0t)$, $|g_v|\le1$ and $|g_v-1|\le4096t\rho$. Use \eqref{eq:7} on the differing coordinates through the crossing, replacing $\beta$ by $2^{27}\eta t^2\rho^2\ge\beta(4096t\rho)^2$, and multiply by the squared mass bound. These quantities use the observed paths and known inputs. This uses a deterministic angular average. The statistical rule allows exact real arithmetic and integration. \app{ap:analytic3} gives a finite approximation.

The two prescriptions yield the following common envelope with a universal $C$.
\begin{resultline}{12}
 B_{ah}\le Cr\exp\{C(z_{ah}/A^2)^{1/3}\}.
\end{resultline}
For the first, \eqref{eq:7} is at most $128r\exp(8z)$. For the second the product is at most $\exp(2^{27}t^2\rho^2 z)\le\exp(1/\rho)$ and the external $t^{-2}$ cancels. Finally $z\le r$ gives $\rho^{-1}\le C(1+(z/A^2)^{1/3})$. Constants here are large.

\textbf{Automatic cutoff.} Given a positive confidence multiplier $q_{\rm c}$, use the following cost for a cutoff $d\ge4$. Discard endpoints with $z>d$, put their $B$ to zero in \eqref{eq:8} and call the resulting value $V(d)$. Set
\begin{resultline}{13}
 b(d)=\frac{.55}{n}\sum_{a,h}\alpha_{ah}s_{ah}\mathbf1\{z_{ah}>d\},
 \qquad \Omega_{ij}=\min_{d\ge4}\{b(d)+\sqrt{q_{\rm c}V(d)}\}.
\end{resultline}
The finite search needs only $4$ and the observed $z>4$, with largest cutoff in this finite set on ties. Use the minimizing cutoff in \eqref{eq:6}. Make this choice \emph{before reading labels}, separately for each unordered pair in each block. It uses no risk oracle or unknown occupancy. Reversing the pair negates the statistic and leaves the cost unchanged. For the arc this follows from conjugation and angle reflection. With clean labels there is no trimming and $\Omega=0$.

\outlineentry{2}{A.5. From Frequencies to One Index}{subsection.A.5}
\subsection{From Frequencies to One Index}\label{ap:frequency5}

Let $\alpha_0$ denote a desired failure probability for the uniform collection rule alone. Use either one block with $q_{\rm c}=16M^2/\alpha_0$, or the least odd $K_b\ge16\log(8M^2/\alpha_0)$ independent blocks with $q_{\rm c}=64$. For the one-block \emph{clean} rule one may instead use $q_{\rm c}=(M-1)/\alpha_0$. Blocks are balanced, with minimum size $n$. Let $\overline Z_{ij}$ be the median of \eqref{eq:6} over blocks. Include diagonal zeros and choose the lowest index $j$ minimizing $\max_i\overline Z_{ij}$. Write $\Omega$ for the maximum over unordered pairs of the empirical $3/4$-quantile of \eqref{eq:13}, defined by order statistic $\lceil3K_b/4\rceil$ (use $K_b=1$ in single-block mode). With probability at least $1-\alpha_0$ the uniform rule satisfies the following bounds.
\begin{resultline}{14}
 \begin{array}{ll}
 \eta=0: &L_{\widehat i}\le240D_*+26000 m q_{\rm c}/n,\\[1mm]
 \eta>0: &L_{\widehat i}\le A D_*+
 \underbrace{18\big[(6525+2712/t)m q_{\rm c}/n+\Omega\big]}_{R_{\rm obs}} .
 \end{array}
\end{resultline}
An upper bound above one may always be capped at one. The rule does not evaluate the target loss.

\emph{Proof.} Fix an optimal candidate $o$ in advance. For pair $o,j$ in a block of size $n_b$ suppress pair indices. Put $G=\sum_h\alpha_h(.55s_h-17e_h/t)$ on an untrimmed path. It has expectation at least $.55 S-68D_*/t$. Even when the cutoffs and the endpoint functions were chosen from \emph{all} paths, \eqref{eq:11} gives
\[
 E[Z^0\mid X]\ge n_b^{-1}\sum_a G(X_a)-b(d).
\]
Only the positive signal is charged on discarded endpoints. For independent paths the variance of their mean of $G$ is at most $m(4.84 S+9248 D_*/t^2)/n_b$ by \eqref{eq:4}, $s^2\le2s$, $e^2\le e$ and \eqref{eq:5}. The conditional clean residual in \eqref{eq:9} is orthogonal to this mean. Its unconditional second moment is at most $m(256 S+1600D_*/t^2)/n_b$. First use the $L^2$ triangle inequality on each path with \eqref{eq:11}, then \eqref{eq:4} with $f=\sqrt{64s+100e/t^2}$. This last envelope is path-local even when the test is not.

Chebyshev on this sum and separately on \eqref{eq:8} given $X$ yields, with failure probability at most $2/q_{\rm c}$,
\[
 Z_{oj}\ge .55S-68D_*/t
 -\sqrt{(261S+10848D_*/t^2)m q_{\rm c}/n}
 -\Omega_{oj}.
\]
There is no union bound over possible cutoffs. If the conditional variance bound is zero, the residual is zero. Using $\sqrt{ab}\le \lambda a+b/(4\lambda)$ separately with charges $.01 S$ and $D_*/t$ gives
\begin{resultline}{15}
 Z_{oj}\ge .54S-69D_*/t-(6525+2712/t)m q_{\rm c}/n-\Omega_{oj}.
\end{resultline}
For clean data set $G=\sum_h\alpha_h(.5d_h^\circ-2e_h)$. The two variance bounds have coefficients $2,128$ and $16,64$ on $S^\circ,D_*$ respectively. There is no channel term. With failure probability at most $1/q_{\rm c}$ the resulting lower bound is $.49S^\circ-8.1D_*-930m q_{\rm c}/n$, using charges $.01S^\circ,.1D_*$.

For many blocks Hoeffding's inequality bounds the probability of at least one quarter failures for a fixed opponent by $\exp(-9K_b/128)$, since the failure probability is at most $1/16$. Union bound over $M-1$ opponents. More than three quarters of the blocks now obey the inequality and at least three quarters have cost at most $\Omega$. Their intersection contains a strict majority. This proves the median version of \eqref{eq:15} with $\Omega$ and the clean analogue. In one block use a direct union bound.

For a lower bound $a S_{oj}-bD_*-R$ on the median, antisymmetry implies $\max_i\overline Z_{io}\le bD_*+R$. The minimizer therefore satisfies $a S_{o\widehat i}\le2bD_*+2R$. Use \eqref{eq:5} and $L_{\widehat i}\le(1+u)D_{o\widehat i}+(1+1/u)D_*$ with $u=1/32$ for noisy and $1/14$ for clean data. The noisy coefficient is at most $(33/32)(9/.54)(69/t)+33<A$ by $t\ge1250/A$, and the clean coefficient is below 240. This proves \eqref{eq:14}.

\outlineentry{3}{A.5.1. Distinct Histories and the Cost of Trimming}{subsubsection.A.5.1}
\subsubsection{Distinct Histories and the Cost of Trimming}\label{ap:frequency5x1}

For a block size $j_0$, write
\[
 C_{ij}(j_0)=\sum_{x\in\mathcal J_{ij}}
     \frac{l_x}{\bar P(x)}[1-(1-\bar P(x))^{j_0}],\qquad
 c_n=\max_{i<j}\frac{\eta C_{ij}(n)}n .
\]
This is an expected, overlap-weighted distinct count, without any factor for action alphabet size. It is at most $mNH$ before the factor $\eta/n$. The quantity $C_{ij}(j_0)/j_0$ decreases weakly with block size, by the geometric series identity. As references for \eqref{eq:13}, consider deterministic cutoffs $d\ge4$ including $d\ge r$ (no trimming). Uniformly in a fixed pair,
\begin{resultline}{16}
 E b(d)\le1.1\,c_n/d,\qquad
 E V(d)\le \frac{Cmr}n\left[1+\frac{c_n}d
                  \exp\{C(d/A^2)^{1/3}\}\right].
\end{resultline}
For the no-trimming option the first expectation is zero and the second is also at most $(Cmr/n)\exp\{C(r/A^2)^{1/3}\}$.

To see why, condition on all paths \emph{except} path $a$. On that path the count at a visited history is exactly one plus the number of \emph{other} paths through it, so every prefix function in \eqref{eq:12} for a fixed cutoff is now deterministic. The other paths are independent of the focal path. For $p=\bar P(x)>0$,
\[
 E(1+\operatorname{Bin}(n_b-1,p))^{-1}
   =[1-(1-p)^{n_b}]/(n_b p).
\]
This follows by integrating the probability generating polynomial over $[0,1]$. Using the first identity of \eqref{eq:4} and the subtree mass $l_x$,
\begin{resultline}{17}
 E\sum_h\alpha_{ah} z_{ah}
 \le\frac{\eta C_{ij}(n_b)}{n_b}\le c_n.
\end{resultline}
For \eqref{eq:17} charge the node $x$ only at strict descendants and upper bound their total $k$ by $l_x$. The first part of \eqref{eq:16} follows from $s\le2$. For $0\le z\le d$ one has
\[
 \exp\{C(z/A^2)^{1/3}\}
 \le e^3+(z/d)\exp\{C(d/A^2)^{1/3}\}.
\]
Indeed once the exponent reaches three, the exponential divided by $z$ is nondecreasing. Apply \eqref{eq:4} a second time with prefix function $\sqrt{B_{ah}}\mathbf1\{z_{ah}\le d\}$, and then use \eqref{eq:12}, \eqref{eq:17}. This proves \eqref{eq:16}. The factor $c_n/d$ in the variance bound matters when $\epsilon$ is small.

For the multiple-block rule, Markov applied separately to $b(d)$ and $V(d)$ at 32 times their expectations costs at most $1/16$ per block. These bounds need hold only at one deterministic comparison cutoff. The observed minimum in \eqref{eq:13} is no worse. The same Hoeffding calculation and union over at most $M^2$ pairs bound the quantile $\Omega$ by
\begin{resultline}{18}
 C\left[\frac{c_n}{d}+\sqrt{\frac{mr}n
          \left(1+\frac{c_n}{d}\exp\{C(d/A^2)^{1/3}\}\right)}\right] .
\end{resultline}
The probability of failure of the combined events for \eqref{eq:14} and \eqref{eq:18} is below $\alpha_0$ with the stated block count. In particular the deterministic infimum over $d$ in \eqref{eq:18} is valid by taking a fixed optimizer of the bounds for the given instance, or a deterministic limiting sequence. Only the proof uses this choice. No trimming separately gives $C\sqrt{(mr/n)\exp\{C(r/A^2)^{1/3}\}}$.

Substitute $c_n\le mNr/n$. Choose as witness
\[
 d=\max\{4,c_1 A^2\ell_N^3\}
\]
for a sufficiently small absolute $c_1>0$. Then $\exp\{C(d/A^2)^{1/3}\}\le C'(e+N/A^2)^{1/2}\le C''(1+N/(A^2\ell_N^3))$. At $n\ge C_2m[R_0+Nr/(\epsilon A^2\ell_N^3)]$ we have $c_n/d\le\epsilon/(C_2c_1)$. Consequently
\[
 \frac{mr}n\left[1+\frac{c_n}d\exp\{C(d/A^2)^{1/3}\}\right]
 \le \frac{C_3\epsilon^2}{C_2}
\]
for $C_2 c_1\ge1$. Also $1/t\le3\sqrt{1+r}$, so the first term of the remainder in \eqref{eq:14} is at most $C_4\epsilon/C_2$. Increasing $C_2$ gives \eqref{eq:1}. This argument includes arbitrarily rare and unvisited histories. It has no positive minimum mass requirement. 

\textbf{Distribution-dependent version.} Fix a deterministic $B_n\ge\max_{i<j} C_{ij}(n)$ and write $N_{\rm eff}=B_n/(mH)$. In the sufficient condition \eqref{eq:1} replace $N$ \emph{everywhere}, including the logarithm, so the new width term is
\[
 \frac{N_{\rm eff}r}{\epsilon A^2\log^3(e+N_{\rm eff}/A^2)} .
\]
Use the same replacement in the comparison cutoff $d$ and in its exponential estimate. This works because $c_n\le mN_{\rm eff}r/n$. This is an implicit sufficient condition at the actual minimum block size $n$. The algorithm never uses it to stop sampling. Neither the learner nor the cutoff search needs $B_n$. Keeping $\ell_N$ from an arbitrarily wide, low-mass set while reducing only the numerator can contradict the lower bound.

\outlineentry{3}{A.5.2. Keeping the Worst-Case Guarantee}{subsubsection.A.5.2}
\subsubsection{Keeping the Worst-Case Guarantee}\label{ap:frequency5x2}

\textbf{Online guarantees used in the fallback.} The multiple-block frequency proof of \eqref{eq:1} stands on its own, including the clean case by \eqref{eq:14} with $q_{\rm c}=64$. For the stronger guarantees we use \citet[Theorems~1 and 2 and Appendix~C]{prior}. We state both results in the model of \sect{sec:model} with finite alphabets of arbitrary size, $M\ge2,H\ge1$ and independent resets.

\begin{itemize}
\item[$\bullet$] For $\eta=0$, integer budget $T'\ge1$, and $0<\delta'\le1/4$, Algorithm~1 of \citet{prior} with step $1/32768$ gives $L_{\hat i}\le240D_*+3.2\cdot10^6\log(M/\delta')/T'$ except with probability $\delta'$.
\item[$\bullet$] For known $0<\eta\le1/2,\nu$, $0<\delta'\le1/4$, $A\ge4000$, $0<\epsilon\le1/256$ and a fixed proposed $\kappa_g$, define validity by $\nu_x(y)\le\kappa_g(\pi_i(y|x)+q_x(y))$ for \emph{every} $i,x,y$ with positive right-hand sum. No restriction is imposed at a common zero of that sum, or for $\kappa_g=\infty$. With $b_g=\eta\kappa_g$, $b_+=b_g+\eta$, $d_g=\min(b_+,r/\epsilon)$, use $t_g,\rho_g$ below and $F_g=e^{64/\rho_g}$. If valid, the online Algorithm~1 of \citet{prior} with its original mask, score and step $1/[2^{16}F_g(1+d_g+t_g^{-2})]$ returns one index of loss at most $A D_*+\epsilon$ except with probability $\delta'$ whenever
\[
 T'\ge 10^{11} F_g (1+d_g)\log(4M/\delta')/\epsilon.
\]
\end{itemize}
Appendices~C.4 and C.5 of \citet{prior} give the fixed-parameter inequality and the grid reduction, respectively. These statements use the original online sampling rule without frequency pooling. They require no access to the teacher beyond the same after-episode labels. We invoke them with fresh episodes and a pre-specified budget. No guarantee is assumed at an invalid proposal.

The following specifies one rule, including its behavior below the asymptotic budgets. Use $\alpha_0=\delta/2$ for the noisy uniform procedure. Use multiple balanced blocks if the available uniform budget is at least $2K_b$. Otherwise use one block. In one block the observable statement \eqref{eq:14} continues to hold. Formula \eqref{eq:1} is a sufficient budget with constants large enough for the many-block case.

If $\eta>0$, check whether the grid of \citet[Appendix~C.5]{prior} at confidence $\delta/2$ and target $(A,\epsilon)$ contains any affordable point with $\lfloor T/2\rfloor$ episodes. This is a public calculation. When there is none, give all $T$ to the frequency rule. Otherwise allocate $\lceil T/2\rceil$ to it and the rest independently to the online rule on that grid. When the second output exists and $R_{\rm obs}>\epsilon$, return the second output. In every other case return the frequency output. Both possibilities select a single candidate. The bound on the joint bad event is
\begin{resultline}{19}
 \Pr\{L_{\widehat i}>A D_*+\epsilon,\ 
      [R_{\rm obs}\le\epsilon\ \text{or the grid has an affordable valid witness}]\}
 \le\delta .
\end{resultline}
The part of \eqref{eq:19} with $R_{\rm obs}\le\epsilon$ follows directly from \eqref{eq:14}, irrespective of the grid. The online guarantee is needed for the remaining part with an affordable valid proposal. When a valid witness is affordable, the largest affordable grid point is valid by nesting, even if the budget function is nonmonotone. A union bound proves \eqref{eq:19}. When \eqref{eq:1} holds, \eqref{eq:14} and \eqref{eq:18} instead ensure $R_{\rm obs}\le\epsilon$ with the requisite probability. The two procedures share a target. Either can select the better candidate on a particular instance. In particular, if a guard is run under an invalid domination guess and $R_{\rm obs}>\epsilon$, \eqref{eq:14} does not certify that guard.

More explicitly, write $b=\eta\kappa$ if the common bound $\nu(y|x)\le\kappa(\pi_i(y|x)+q_x(y))$ holds whenever the sum is positive. The unrestricted choice is $\kappa=\infty$. The worst-case sufficient condition preserved from \citet[Theorem~2]{prior} is
\[
 T\ge C\frac{1+\min(b,r/\epsilon)}{\epsilon}\log(M/\delta)
 \exp\!\left(C\max\left\{
 (\min(b,r)/A^2)^{1/3},\ \min\{b/A^2,(r/A^4)^{1/3}\}\right\}\right).
\]
For reproducibility the grid can be $\{0,1,\ldots,\lceil r/\epsilon\rceil\}\cup\{\infty\}$ in the coordinate $b$. At grid proposal $b_g$ in the guard, $b_+=b_g+\eta$, $t_g=\max(1250/A,1/(3\sqrt{1+\min(r,b_+)}))$, $1/\rho_g=\max(1,\min(2^{14} b_+t_g^2,[2^{34}t_g^2\min(r,rt_g^2+b_+)]^{1/3}))$. The affordability threshold is $10^{11}\exp(64/\rho_g)(1+\min(b_+,r/\epsilon))\log(8M/\delta)/\epsilon$. Indeed, substitute $\delta'=\delta/2$ into the online budget. For $b\ge r/\epsilon$ take the witness $\infty$, which preserves $X=\max(X_1,X_2)$ in the displayed worst-case budget since $X_2\le X_1$ here. Otherwise round $b$ up. The logarithmic prefactor changes by a constant, $1+\min(b_g,r/\epsilon)$ grows by at most a factor of two and $X$ grows by at most one by subadditivity of the cube root. The calculation in \citet[Appendix~C.4]{prior} gives $\rho_g^{-1}=O(1+X)$ uniformly for the witness. Thus a universal enlargement covers both rounding and the half budget. Only one preselected valid proposal has to succeed, with no confidence penalty for scanning the grid. This argument uses no feedback transfer between blocks or multiplication of approximation factors.

For $\eta=0$ compare the one-block clean remainder $26000m(M-1)/(\delta T)$ with $3.2\cdot10^6\log(M/\delta)/T$ and use the smaller on the full budget, breaking ties toward the one-block rule. The second option uses \citet[Theorem~1]{prior} at $\delta'=\delta$. The smaller clean remainder always has order at most $\log(M/\delta)/T$, which also suffices for \eqref{eq:1} after a universal change of constant. The choice precedes data collection. In particular there is no $M$ penalty in the worst-case clean guarantee. The clean Rao--Blackwellization improves or preserves the conditional score variance, but \eqref{eq:14} alone does not improve the minimax clean rate.

\outlineentry{2}{A.6. Lower Bound with Genuine Revisits to One Frozen Table}{subsection.A.6}
\subsection{Lower Bound with Genuine Revisits to One Frozen Table}\label{ap:frequency6}

First take $M=2$ and one initial state. The policies at every history are Bernoulli with probabilities zero and $16\epsilon/H$ of taking action one. Both have support on the all-zero prefix, their only common history at each depth. Use fair binary replacement. A realizable teacher equals one candidate, and the candidates are separated by
$1-(1-16\epsilon/H)^{H/2}\ge 1-\exp(-8\epsilon)>7\epsilon$. Any successful trajectory law decodes the bit by nearest candidate in $\sqrt D$. Under teacher zero versus teacher one the KL divergence of all $H$ labels of one episode is at most $32\epsilon$ by data processing from the clean labels, using $-\log(1-u)\le2u$ for $u\le1/2$. For $\eta>0$ it is also at most $1024\epsilon^2/r$, by $\operatorname{KL}\le\chi^2$ for Bernoulli probabilities and $q_1^{obs}(1-q_1^{obs})\ge\eta/4$. The full record is generated from $T$ such independent label strings and learner randomness by a common kernel. Binary data processing yields a required KL of at least $(1-2\delta)\log((1-\delta)/\delta)\ge\tfrac14\log(1/\delta)$. This proves the first term of \eqref{eq:3}, including $\eta=0$.

Now take $\eta>0$. Use natural logarithms and put
\[
 m_0=\lceil\log(e+N/A^2)\rceil,\quad L=2^{20}A,\quad \omega=32\epsilon.
\]
For clarity use the explicit sufficient condition
\begin{resultline}{20}
 r\ge128 L^2 m_0^4.
\end{resultline}
It follows from \eqref{eq:2} for a universal $C_0$, since $m_0\le2\ell_N$. This sufficient condition can require a very large horizon.

An initial state is inactive with probability $1-\omega$, otherwise it reveals a uniform key $k\in\{1,\ldots,N\}$. Later states are constant. Throughout an active episode let candidate zero choose zero deterministically, while candidate one chooses action one independently with probability $1/H$. Both act identically on inactive episodes. On an active key the clean teacher uses the Bernoulli parameter $x_k/H$ on every history, where $x_k$ will be drawn just once and is then frozen. At inactive histories use the same common policy for both students and teacher. Use fair binary replacement everywhere. Off the support of the environment, rows can be chosen equal. At each depth exactly $N$ histories are shared and have distinct student rows, one all-zero prefix per active key. The clean trajectory laws of the students have distance at least
\[
 \omega[1-(1-1/H)^{H/2}]\ge32\epsilon(1-\exp(-1/2))>12\epsilon .
\]

\textbf{Priors.} Put $\mathcal X=\{0,1\}\cup\{Lj^2:1\le j\le m_0\}$. For each node $x$ take the signed coefficient
\[
 w_x=\prod_{u\ne0}(-u)\Big/\prod_{u\ne x}(x-u),
 \qquad u\in\mathcal X .
\]
By polynomial interpolation the signed sum against $x^j$ is zero for $0\le j\le m_0$ (compare the leading coefficient of the interpolant). Also $w_0=1,w_1<0$. Divide the positive and negative parts by their common mass, at least one, obtaining $\mu_0,\mu_1$. Each has its respective main node $0$ or $1$. By canceling factors $(j-i)(j+i)$,
\[
 |w_{Lj^2}|=
 \frac{2(m_0!)^2}{(Lj^2-1)(m_0-j)!(m_0+j)!}
 \le4/(Lj^2).
\]
Hence each prior puts at most $8/L$ away from its main node. By \eqref{eq:20}, $W=Lm_0^2\le H/2$. All rows are legal.

For hidden bit $b$ independently sample $x_k\sim\mu_b$ for the $N$ keys before any interaction. For this fixed table, $L_b$ is at most $\omega$ times the fraction of keys not at the main node. Its expectation over tables is at most $256\epsilon/L=\epsilon/(4096A)$. Markov implies $\Pr(L_b>\epsilon/(64A))\le1/64$. The guarantee applies separately to each deterministic realization of the table. On success and a good table, the returned trajectory law lies within
$(\sqrt{65/64}+1/8)\sqrt\epsilon$ of the correct candidate in root distance. This is strictly below half the candidate separation in root distance. Both testing errors of the nearest decoder would thus be at most $\delta+1/64$.

\textbf{Full observation.} Reveal the entire sequence of activation flags and keys. It has a common law. Write $K_k$ for the number of episodes at key $k$. Conditional on the sequence, the label vectors for distinct keys are independent, with respective mixture laws
\[
 Q_{b,s}=\int\operatorname{Ber}(\eta/2+(1-\eta)x/H)^{\otimes Hs}\,d\mu_b(x),
 \qquad s=K_k .
\]
There is one integral \emph{outside} the product of all visits. The complete interactive record, including the chosen policies, student actions, states, all labels, and any output, is a common randomized function of these vectors and the key sequence. This is true even for arbitrary exploratory actions and sequential access to labels because neither the states nor the label parameters depend on those actions. Inactive labels can be added by the same kernel. The resulting bound on the KL from bit one to bit zero is
\begin{resultline}{21}
 \operatorname{KL}(\mathbb P_1^{\rm record}\Vert\mathbb P_0^{\rm record})
 \le N E_{K}\operatorname{KL}(Q_{1,K}\Vert Q_{0,K}),\qquad
 K\sim\operatorname{Bin}(T,\omega/N).
\end{resultline}
Only the marginal distribution of each count is used. No independence of counts is needed.

\textbf{Bounding all occupancy tails.} Let $p_0=\eta/2$ and $a_x=(1-\eta)x/(H\sqrt{p_0(1-p_0)})$. The reference $R_s=\operatorname{Ber}(p_0)^{\otimes Hs}$ satisfies $Q_{0,s}\ge R_s/2$. Under $R_s$ the products of $(Y_j-p_0)/\sqrt{p_0(1-p_0)}$ over distinct subsets are orthonormal. Expanding the two densities against this basis and using the vanishing moments,
\[
 \operatorname{KL}(Q_{1,s}\Vert Q_{0,s})\le
 2\sum_{j>m_0}^{Hs}\binom{Hs}j
       (E_{\mu_1}a_x^j-E_{\mu_0}a_x^j)^2 .
\]
For every $j\ge1$ both moments are nonnegative and at most $(9/L)a_W^j$ by the main node and tail bounds. For any $u>1$, the right side is at most
\[
 \frac{162}{L^2}u^{-m_0-1}(1+u a_W^2)^{Hs}.
\]
This bound works for all $s$, including zero or rare large counts. With $u=16$ and $\lambda=T\omega/N$,
\[
 E_K(1+16a_W^2)^{HK}
 \le \exp\{\lambda(\exp(64L^2m_0^4/r)-1)\}
 \le \exp(128\lambda L^2m_0^4/r).
\]
The last step uses \eqref{eq:20} and $\exp(x)-1\le2x$ on $[0,1/2]$. Thus whenever
\begin{resultline}{22}
 T\le \frac{Nr}{4096\omega L^2m_0^3},
\end{resultline}
\eqref{eq:21} is at most $162(N/L^2)16^{-m_0-1}\exp(m_0/32)<1/100$, since $N/A^2\le\exp(m_0)$. Total variation is then below $1/10$ by Pinsker, whereas the decoder would require at least $1-2(1/4+1/64)=15/32$. This is impossible. Substitution in \eqref{eq:22} and the first construction give \eqref{eq:3}, since the larger of two lower bounds dominates half their sum.

The interpolation and likelihood expansion build on \citet[Appendix~D]{prior} and on moment matching in population recovery \citep{psw}. The distinction here is the finite number of reachable common keys. There can be many genuine repeats per key, so an analysis that resamples the teacher on a repeat would not prove \eqref{eq:3}.

%% file: app-analytic.tex
\outlineentry{1}{B. The Analytic Comparison on a Fixed History}{appendix.B}
\section{The Analytic Comparison on a Fixed History}\label{ap:analytic}
The disk and outer-function argument below specializes \citet[Appendix~B]{prior} to the case without masking. It is included to specify the exact test used when a prefix has high inverse-count cost. The shared-history calculation in \eqref{eq:7}--\eqref{eq:8} applies to the deterministic angular average.

Fix one history and only retain the candidate rows through the inclusive first crossing of the sum of $J$ at one, or the entire prefix if shorter. Use $P,Q,U$ here for the truncated products. Write $s\le2$ for the sum of $J$, $e'=D(P,U)\le e$ and $0<t\le1/3$. At each coordinate define $x=(p-p')/(p+p')$ (zero at common zeros), $m=J(p,p')$. We use $x$ here for a scalar action contrast. Then $|x|\le1$, $E_p x=-E_{p'}x=m$, $E_p x^2+E_{p'}x^2=2m$. Fix $0<\rho\le1$.

\outlineentry{2}{B.1. A Bounded Analytic Factor}{subsection.B.1}
\subsection{A Bounded Analytic Factor}\label{ap:analytic1}

Put $c=4/9$ and $\gamma=\min(1,|x|/t)/1024$. If $\gamma\le2\rho$, set $\psi_x(z)=\exp(itx)$ on the disk. Otherwise let
\[
 v=\frac{1-z}{1+z},\qquad
 w=\frac{v}{\gamma+\sqrt{\gamma^2+v^2}},\qquad w_0=\sqrt{1+\gamma^2}-\gamma,
\]
\[
 P_\sigma(w)=2(w-w^3)-i\sigma(2w^2-w^4),\quad
 d=2w_0^2-w_0^4,\quad
 \psi_x(z)=\exp[-t|x|P_{\operatorname{sgn}x}(w)/d].
\]
In all cases put $g_x=1+c(\psi_x-1)$. The square root is principal since $\Re v>0$ implies $\gamma^2+v^2$ avoids the nonpositive real axis. The identities
\[
 w^2=(\sqrt{\gamma^2+v^2}-\gamma)/(\sqrt{\gamma^2+v^2}+\gamma),\qquad
 v=2\gamma w/(1-w^2)
\]
give $|w|<1$ and $\Re w>0$. On the imaginary diameter the polynomial has zero real part. On the right semicircle its real part is $8\cos u\sin^2u(1+\sigma\sin u)$ at $w=\exp(iu)$, hence nonnegative. The harmonic minimum principle gives $|\psi_x|\le1$. Also $1-w_0^2=2\gamma w_0$ implies $d=1-4\gamma^2 w_0^2\ge1-4/1024^2$. Using $|P_\sigma(w)|\le7|w|$ and $|1-\exp(-v')|\le|v'|$ when $\Re v'\ge0$ yields
\[
 |g_x|\le1,\quad |g_x-1|\le8ct|x|,\quad g_{-x}(z)=\overline{g_x(\bar z)}.
\]
On the boundary $I=\{\exp(i\theta):|\theta|<\rho\}$ one has $v=-i\tan(\theta/2)$ with $|v|\le\rho$. For the nonconstant case $|w|\le\rho/\gamma$. In the constant case $\min(1,|x|/t)\le2048\rho$. Thus on $I$,
\[
                    |g_x-1|\le4096t\rho.
\]
At zero the exponential is $\exp(-u_x+itx)$ with $0\le u_x\le4\gamma t|x|/d\le \min(x^2,t|x|)/250$ in the nonconstant case and $u_x=0$ otherwise. Hence $|g_x(0)-1|\le1.004ct|x|$.

\outlineentry{2}{B.2. The Comparison}{subsection.B.2}
\subsection{The Comparison}\label{ap:analytic2}

Let $G_y(z)=\prod_v g_{x_v(y_v)}(z)$ for a label vector $y$. Denote its means under $P,Q$ by $G_P,G_Q$, and let $C=(G_P+G_Q)/2$. At a point where $|g_x-1|\le Kt|x|$,
\[
 |G_P-G_Q|\le 2Kts,\qquad
 \operatorname{Var}_P(G_y)\le 2K^2t^2s .
\]
Indeed the product difference telescopes with factors bounded by one, and $\sum_y|p-p'||x|=2m$. For the variance telescope the difference of the products of the second moments and the squared means, bounding each one-coordinate variance by $E_p|g-1|^2$.

Define the weight on the disk by
\[
 W(z)=\exp\!\left(\log(1024)\left[
 \frac{1}{2\rho}\int_{-\rho}^{\rho}\frac{\exp(i\phi)+z}{\exp(i\phi)-z}\,d\phi-1\right]\right).
\]
Here $W(0)=1$ and $W(\bar z)=\overline{W(z)}$. Its log modulus uses the Poisson kernel. The boundary modulus is $1024^{\pi/\rho-1}\le\exp(22/\rho)$ on $I$ and $1/1024$ off its closure. The upper bound holds in the disk. The phase on the open arc is
\[
 \frac{\log1024}{\rho}
 \log\left|\frac{\sin((\theta+\rho)/2)}{\sin((\theta-\rho)/2)}\right|\pmod {2\pi},
\]
as follows by integrating the logarithmic derivative. Use
\[
 F(y)=\frac{1}{ct}\Im\int_I W(z)(G_y(z)-C(z))\,\frac{d\theta}{2\pi}.
\]
This is antisymmetric by angle reflection. In the learner's multilinear extension, $G_y$ becomes the product of means under the signed empirical rows. Centering still subtracts $C$, since the signed rows sum to one. No teacher row is used. By the analytic mean-value identity this integral equals its center value minus the integral on the complementary arc. The functions are bounded for fixed parameters and have radial limits except at finitely many points, which justifies taking the boundary limit.

At the center let $C_v=E_{p_v}g_{x_v}(0)$. The inequalities $1-\cos a\le a^2/2$, $|\sin a-a|\le |a|^3/6$, $E_p|x|^3\le2m$ give
\[
 1-\Re C_v\le c(2/250+t^2)m_v\le .053m_v,\qquad
 |\Im C_v-ct m_v|\le .068 ct m_v .
\]
For $p'_v$ reverse the target sign. In the recursion for the imaginary part of $\prod_v C_v$ the coefficient on $\Im C_v$ is $\Re(\prod_{b<v}C_b)\prod_{b>v}\Re C_b$. It is at least
\[
 \beta_0=1-.106-\tfrac12(2\cdot1.068 c/3)^2>0.
\]
Indeed real parts decrease by at most the sum of the one-factor real deficits plus $\sum_{b<j}|\Im C_b\Im C_j|$ by the product recursion, with each partial imaginary part bounded by the sum of individual magnitudes. Since the real factors are nonnegative, the same bound works for the displayed coefficient.

Put $F_P=E_P F$. Thus $F_P\ge(.932\beta_0-8/1024)s\ge .77s$. The omitted arc costs $8s/1024$ by the product difference bound. At the center take $K=1.004c$ and on the complement take $K=8c$. The same bounds give
\[
 |F_P|\le(1.004+8/1024)s,\quad
 \operatorname{Var}_P F\le 2(1.004+8/1024)^2s\le2.05s,\quad
 |F|,\ |F-F_P|\le 2(1+1/1024)/(ct)\le4.51/t.
\]
For the variance and centered sup norm use $G_y-G_P$ in the integral, with the $L^2$ triangle inequality. Expanding $U-P=2\sqrt P(\sqrt U-\sqrt P)+(\sqrt U-\sqrt P)^2$ against $F-F_P$ gives
\[
 E_U F\ge .77s-4.1\sqrt{se'}-9.1e'/t
 \ge .55s-17e/t
\]
by $4.1\sqrt{se'}\le .22s+19.2e'$. Finally $E_U F^2\le 2E_PF^2+4e'(4.51/t)^2\le64s+100 e/t^2$. This proves \eqref{eq:11}.

\outlineentry{2}{B.3. Finite Approximation}{subsection.B.3}
\subsection{Finite Approximation}\label{ap:analytic3}

The exact statement allows unrestricted computation with real rows. A finite quadrature variant can lose an arbitrarily small additive slack. On a fixed finite label table the integrand has magnitude bounded by $2\exp(22/\rho)/(ct)$ before multilinear extension. After extension one may multiply the bound by $[(1+\eta)/(1-\eta)]^H$ using the row total variations. Remove equal short pieces at the two ends of the arc until the integrated bound there is below half the chosen local absolute tolerance. On the remaining compact interval the explicit phase and factors are smooth, since the nonconstant square root stays away from zero ($\gamma>2\rho$). Ordinary interval enclosures or derivative bounds on this compact interval give a finite mesh for the other half. For computable inputs with the same exact candidate and switching comparisons as in the theorem, compute one orientation per pair, negate for the other. To keep block error at most $\zeta$, use endpoint tolerances at most $\zeta/(1+mH)$, since each $\alpha\le m$. A uniform score error of $\zeta$ moves the medians by at most $\zeta$ and adds at most $18\zeta$ to the noisy risk bound. Charge this in \eqref{eq:13}--\eqref{eq:19}, or run at half target tolerance and spend the slack. The precision and runtime can be very large. For the localized and count-weighted estimators see \app{ap:accuracy}. The short-tree tests use only the direct, finite branch.

%% file: app-upper.tex
\outlineentry{1}{C. Proof of Theorem 1, Upper Bound with Unknown Visit Probabilities}{appendix.C}
\section{Proof of Theorem 1, Upper Bound with Unknown Visit Probabilities}\label{ap:upper}
We construct an estimator with a certificate that can be evaluated from the same sample. We draw one set of anchor paths and several independent auxiliary batches. All pairs use these same paths and batches.

We prove the upper half of \eqref{eq:M5} in \thm{th:width}. The lower bound for two candidates is proved in \app{ap:lower}. For larger fixed $M$, add policies identical to candidate zero on reachable histories and make them distinct on states of zero probability. This neither increases pairwise width nor supplies information. In the range using \eqref{eq:3}, its lower bound already permits arbitrary outputs, so padding is equally valid there. Alternatively, one may formulate the width class with at most $M$ candidates. For bounds that allow all four parameters to vary, see \thm{th:local} and \app{ap:jointbounds}.

The same rule works for every $N$. In the intermediate range $\ell^3\ll r\ll\ell^4$ it uses order $Nr^2/\ell^7$, strictly smaller than the $Nr/\ell^3$ bound from using all frequencies without reweighting the visit counts. Even when the typical count is too low, some prefixes receive unusually many visits. Their inclusion probabilities are unknown and can be associated with different teacher rows. The construction estimates the missing comparison mass on the same sample.

\outlineentry{2}{C.1. A Comparison with Prescribed Visit Counts}{subsection.C.1}
\subsection{A Comparison with Prescribed Visit Counts}\label{ap:upper1}

Work with a fixed unordered pair $i,j$, oriented toward $i$. Let $P$ denote the uniform trajectory mixture and $m_0=M/2$. Use the overlap ratios $\alpha=k/P$ and discrepancies $s,e$ of \eqref{eq:4}--\eqref{eq:5}. On an independent student path let $W=\sum_h\alpha_h$. Then $EW=1$, $EW^2\le4m_0$. Put
\[
 \gamma=\epsilon/256,\qquad R=R_{\rm wt}=4m_0/\gamma .
\]
Keep the path only if $0<W\le R$ and then sample a single endpoint with probabilities $\alpha_h/W$. On discarded paths use zero throughout and set $W'=0$, otherwise $W'=W$. Discarded expected weight is at most $\gamma$. The sampled endpoint and path, without labels, constitute the anchor $Z$. Different pairs may draw different endpoints.

Through the sampled endpoint retain only differing candidate rows up to and including the first crossing of $J$ if earlier. These histories are jointly reachable because the endpoint has positive weight. Equal rows in the analytic test are identically one. An empty list needs no labels. Suppose each retained coordinate $v$ receives exactly $k_v\ge1$ independent noisy labels, independently across coordinates, with counts specified using the anchor alone. Define
\[
 z=\sum_v\eta/k_v,\qquad t=1250/A,\quad c=4/9,\quad
 \rho^{-1}=\max\{1,(2^{27}t^2 z)^{1/3}\}.
\]
Use the endpoint from \app{ap:analytic} on the signed deconvolved frequencies at these coordinates, multiplied by $W'$. Call it $U$ and its mean conditional on the anchor $f_i(Z)$. Use its negative in the reverse orientation. By the analytic lemma,
\[
 f_i(Z)\ge W'(.55s-17e/t),\qquad |f_i(Z)|\le4.51R/t .
\]
For one coordinate on the retained arc, the mean squared modulus of the signed frequency applied to $g_v$ is at most $1+2^{27}\eta t^2\rho^2/k_v$. Split into the latent clean frequency of modulus at most one and the noise residual in the one-row argument of \eqref{eq:7} with $|g_v-1|\le4096t\rho$. Here there is one endpoint and every inverse count is retained. The product of the bounds is at most $\exp(1/\rho)$. The center subtracted in the integral has modulus at most one and the normalized arc weight has absolute mass at most $\rho e^{22/\rho}/(\pi ct)$. The $L^2$ triangle inequality gives
\begin{resultline}{M6}
 E[U^2\mid Z]\le C_0 \exp(C_1 z^{1/3}),\quad
 C_0=4R^2 e^{45}/(\pi ct)^2,\qquad
 C_1=45(2^{27}t^2)^{1/3}.
\end{resultline}
Only prespecified $k_v$ are used when evaluating a nonzero statistic. Changing $k_v$ can change the mean through the analytic test.

\outlineentry{2}{C.2. Recovering a High-Count Contribution}{subsection.C.2}
\subsection{Recovering a High-Count Contribution}\label{ap:upper2}

For integers $D\ge256d\ge256$ there is an explicit signed function of a Poisson count $K\sim\operatorname{Pois}(t')$ with
\[
 G(k)=0\ (k<d),\qquad G(k)=1\ (k>D),\qquad |G|\le e^{6D},
\]
\begin{resultline}{M7}
 0\le Q(t'):=E G(K)\le1,\qquad
 1-Q(t')\le4^{-d}\quad\text{when }t'\ge2^{17}d^2/D.
\end{resultline}
Individual weights can be negative. They enter a signed estimator.

Take $m=\lfloor D/(2d)\rfloor$, $B=16D$, $h=B/m^2\le256d^2/D\le d$, and set
\[
 F(x)=\frac{1-T_m(1-2x)}{2m^2 x},\quad g(t')=(t')^{d-1} F(t'/B)^{2d},
 \quad I=\int_0^\infty e^{-s}g(s)\,ds .
\]
Here $T_m$ is the Chebyshev polynomial and $F(0)=1$. On $[0,1]$, $F(x)=[\sin(m\arcsin\sqrt x)/(m\sqrt x)]^2$. On $0\le t'\le h/4$ this is at least $1/4$, since $m\arcsin(\sqrt{t'/B})\le\pi/4$. Consequently $I\ge(h/128)^d/d$ by integrating there. For $0<t'\le B$ use $F(t'/B)\le h/t'$. For $t'>B$ use $|T_m(1-2x)|\le(4x)^m$ at $x>1$, giving $|F(t'/B)|\le(h/t')(4t'/B)^m$. Since $2dm\le D$ and $\log(4t'/B)\le2t'/B$, we have $e^{-t'}g(t')\le h^{2d}(t')^{-d-1}$ throughout. The normalized density therefore has mass at most $4^{-d}$ beyond $512h$.

Let $Q$ be its cumulative integral. Since $g$ is a nonnegative polynomial on the half line of degree at most $D$, integration by parts gives
\[
 Q(t')=1-e^{-t'}P_D(t'),\quad P_D=I^{-1}\sum_{j=0}^D g^{(j)},\quad
 G(k)=1-k![x^k]P_D(x).
\]
This gives the Poisson expectation and plateau. The zero of order $d$ at the origin gives the initial vanishing coefficients of $e^{t'}Q(t')$. The polynomial $P_D(Dx)$ lies between zero and $e^D$ on $[0,1]$. Its coefficients in $T_j(2x-1)$ have absolute value at most $2e^D$ by cosine orthogonality. The sum of monomial coefficient magnitudes of $T_j(2x-1)$ is at most $7^j$ by the three-term recursion. Thus $k!|[x^k]P_D|\le2e^D(D+1)7^D$ for $k\le D$, proving \eqref{eq:M7}.

\outlineentry{2}{C.3. Sampling Plans from the Budget, without the Width}{subsection.C.3}
\subsection{Sampling Plans from the Budget, without the Width}\label{ap:upper3}

Consider $\eta>0$. Let $T_p$ be the episode budget of this component, with confidence parameter $\delta_p$. Set
\[
 S_8=(1-2^{-1/8})^{-1},\quad S_4=(1-2^{-1/4})^{-1},\qquad
 n=\lfloor T_p/(4S_8)\rfloor,\quad b=1/(1000 S_8).
\]
If $n<3$ the component is unavailable. Otherwise set $L_n=\log n$ and let
\[
 C_2=S_4(100 C_1)^3,\qquad
 m=\max(1,C_2r/L_n^3),\quad
 a=\gamma/(8R S_8),\qquad c_*=\lceil\log_4(8R/\gamma)\rceil.
\]
The following degree condition and both inequalities in \eqref{eq:M12} of \app{ap:upper5} must hold.
\begin{resultline}{M8}
 m\le b L_n/[512(c_*+1)].
\end{resultline}
Failure of a precheck makes the component unavailable. None of the prechecks uses $N$.

Use $n$ independent uniform-mixture episodes as anchors. Each anchor is a full trajectory with one label per visited history. Its path and the sampled endpoint determine the list of coordinates in \app{ap:upper1}. For each coordinate let $u$ be the number of listed coordinates at or after it. Place it in segment $j\ge0$ when
\[
                       H2^{-j-1}<u\le H2^{-j}.
\]
Call the last listed history of a nonempty segment $x_j$. The segment boundaries are computed backwards using only the student path and candidate probabilities. Use the following prescriptions.

\begin{itemize}
\item[$\bullet$] If $m2^{-3j/4}<1$, use the anchor's own labels on that segment, one per coordinate.
\item[$\bullet$] For each other possible $j$ (at most $\lfloor(4/3)\log_2 m\rfloor+1$ groups), independently draw a Poisson number of additional uniform-mixture episodes of mean $n_j=n2^{-j/8}$. Use each such group for \emph{all} anchors and pairs. Prescribe
\[
 d_j=\lceil c_*m2^{-3j/4}\rceil,\qquad
 D_j=\lfloor b L_n2^{-j/8}\rfloor .
\]
\end{itemize}
On a nonempty such segment, let $K_j$ count the group episodes passing through $x_j$. If $K_j<d_j$, the reweighted score is zero. Otherwise choose a uniform subset of $d_j$ such episodes and use their labels at every listed coordinate of the segment. Subset draws are independent for different anchors, conditional on paths. They do not depend on labels. Use $G_j$ from \eqref{eq:M7} with $D_j,d_j$. Empty segments have no factor.

The group sizes may be drawn before the interaction. If their total exceeds $\lceil2S_8 n\rceil$, return no certificate without starting this component. The event has probability at most $\exp(-(2\log 2-1)S_8n)$ by the Poisson exponential moment. The allocated maximum $n+\lceil2S_8 n\rceil$ is at most $T_p$. All calculations below first use the uncapped experiment, adding this tail probability at the end. They do not condition on passing the cap.

The inequalities $D_j\ge (b/2)L_n2^{-j/8}\ge256d_j$ follow from \eqref{eq:M8} and $m2^{-3j/4}\ge1$ in each additional group. For all groups together the prescribed counts satisfy $k_v\ge m2^{-3j/4}$. Since the segment length is at most $H2^{-j}$, \eqref{eq:M6} has
\begin{resultline}{M9}
 z\le S_4 r/m\le S_4L_n^3/C_2,
               \qquad E[U^2\mid Z]\le C_0 n^{.01}.
\end{resultline}
An episode passing through $x_j$ has necessarily visited every previous listed history in its segment. Doing this does not involve a prefix reset. Conditional on all student paths and selected subsets, labels used at different coordinates of one anchor are independent, including when supplied by the same episode. This statement relies on fixing the teacher and using label-independent collection throughout this component.

\outlineentry{2}{C.4. Scores, Missing Mass and Bias}{subsection.C.4}
\subsection{Scores, Missing Mass and Bias}\label{ap:upper4}

For each anchor and pair return the two numbers
\[
       Y=U\,\Phi,\qquad B'=W'(1-\Phi),\qquad
       \Phi=\prod_j G_j(K_j),
\]
where the product runs over nonempty segments using the additional groups. If any count is insufficient, set $\Phi=0$ and $Y=0$, still recording $B'=W'$. If the anchor was discarded, use $Y=B'=0$. With $p(x)$ the probability under $P$ of visiting the history $x$ (unknown to the learner), set
$Q_Z=\prod_j Q_j(n_jp(x_j))$.
Conditional on $Z$, independence across additional groups and Poisson thinning give
\[
 E[Y\mid Z]=f_i(Z)Q_Z,\quad E[B'\mid Z]=W'(1-Q_Z),\quad 0\le Q_Z\le1.
\]
Thus $B'$ need not be nonnegative, but its mean is the actual expected missing weight in this calculation. Write $B_{\rm miss}=E B'$. From \eqref{eq:5}, \app{ap:upper1} and $s\le2$,
\begin{resultline}{M10}
 E Y\ge .55 S_{ij}-68 L_i/t -1.1(\gamma+B_{\rm miss}).
\end{resultline}
This holds without a width assumption. One must not apply the signal bound directly to signed $G_j$ on a realized sample.

The next inequality suffices for $B_{\rm miss}\le\gamma$. It is used only in the proof, since it depends on $N$.
\begin{resultline}{M11}
 n\ge \frac{2^{18}(c_*+1)^2}{ab}\frac{N m^2}{L_n}.
\end{resultline}
For group $j$ put $p_j^*=a2^{-j/8}2^{-j}/N$. The expected number of jointly reachable differing histories on a path with probability less than $p_j^*$ is at most $HNp_j^*$, by summing masses layer by layer. If $x_j$ exists and has probability below $p_j^*$ then it and all later listed coordinates have probability below that threshold. There are more than $H2^{-j-1}$ of them. Markov gives probability at most $2a2^{-j/8}$, even though selection of an endpoint and its list may depend on the path. This uses complete histories and does not bound the total number of leaves by $N$.

Otherwise, for a nonempty additional group,
\[
 n_j p(x_j)D_j\ge (nabL_n/(2N))2^{-11j/8}\ge2^{17}d_j^2 .
\]
For the last step use $d_j\le(c_*+1)m2^{-3j/4}$. Thus $1-Q_j\le4^{-d_j}$. Counting backwards from the last possible group by $v=0,1,\ldots$, we have $d_j\ge c_*2^{3v/4}\ge c_*(1+v/2)$, so the sum of these upper bounds is at most $2\cdot4^{-c_*}$. It follows that $B_{\rm miss}\le R(2aS_8+2\cdot4^{-c_*})\le\gamma$. The small-probability estimate is on the original anchor law. We did not treat the endpoint distribution as an independently prespecified collection distribution.

\outlineentry{2}{C.5. Shared Training Records}{subsection.C.5}
\subsection{Shared Training Records}\label{ap:upper5}

Different anchors can request nested histories from the same group. We bound the covariance directly.

For one pair both random variables $Y$ and $B'$ have second moments bounded by $V=C_0 n^{.022}$ even after conditioning on all student paths, chosen endpoints and subsets but before drawing labels. This follows from \eqref{eq:M9}, $|\Phi|\le\exp(6\sum_jD_j)\le n^{.006}$ and $4R^2\le C_0$. It also bounds the squares of the conditional means if any weight factors are replaced by 1 in the formula for the \emph{mean}. We may use the formal function $f_i(Z)$ for the latter replacement even at an insufficient count. No score needs to be generated in that case.

Fix two independent anchors including the selected endpoints but excluding their labels. Within group $j$, each requested history describes a cylinder of paths. If the two cylinders are disjoint, their Poisson counts are independent, and the selected records cannot coincide. Otherwise one is contained in the other. Suppose the first anchor requests $x$ and the second requests $y$ at or below $x$, including equality. Let $p=p(x)>0$. There are two sources of covariance.

\begin{itemize}
\item[$\bullet$] \textbf{Label sharing.} Conditional on all paths and subsets, if no group uses the same record for both anchors the statistics are independent over labels. On a collision the absolute conditional covariance is at most $2V$ by Cauchy--Schwarz. Given group paths, when both subsets can be drawn the probability of an intersecting pair in group $j$ is at most $d_j^2/K_x$, by first fixing the subset below $x$. Here $K_x$ counts records through $x$. For zero or insufficient counts no collision is needed. Since $K_x\sim\operatorname{Pois}(n_jp)$, the resulting bound on the collision probability is $2d_j^2/(n_jp)$ by $1/k\le2/(k+1)$ for positive $k$ and $E[1/(K_x+1)]\le1/(n_jp)$.
\item[$\bullet$] \textbf{Count sharing.} The conditional means given the group paths and subsets are $f_i(Z)\Phi$ and $W'(1-\Phi)$, respectively. Their covariance for the two anchors can be bounded without assuming independence of nested counts. In every nested group replace the \emph{ancestor} factor by 1 in these formulas, choosing one side arbitrarily for equality. The modified means for the two anchors are independent conditional on the anchors, since each group now either uses disjoint Poisson cylinders or affects only one anchor. The replacement changes a factor only at $K_x\le D_j$, of probability at most $(D_j+1)/(n_jp)$ by the same reciprocal moment. Each original or modified mean has magnitude at most $\sqrt V$. Thus the joint expectation changes by at most $2V$ times the sum of these probabilities. The product of expectations changes by at most another $2V$ times that sum, by applying the same comparison to independent copies of the group paths.
\end{itemize}

For fixed first anchor the event that the second anchor requests a descendant of $x$ in this group has probability at most $p$. The second path has to visit $x$, including when its endpoint was selected retrospectively. This cancels $1/p$ after averaging. The reverse orientation costs the same. The conditional means given just the anchors are independent functions of the two independent anchors, so the cross-covariance averaged over the group randomness is all that remains. For either sample mean $\overline Y,\overline B'$ the variance is therefore at most
\[
 V\left[\frac1n+16\sum_j\frac{(D_j+1)^2}{n_j}\right]
 \le \frac{C_0 n^{.022}}{n}\left[1+64 b^2 S_8 L_n^2\right].
\]
The first inequality uses $8(d_j^2+D_j+1)\le16(D_j+1)^2$. This proof needs no independence across pairs or across different depths of a group.

Require the public precheck
\begin{resultline}{M12}
 e^{-(2\log 2-1)S_8n}\le\delta_p/2,\qquad
 \frac{C_0 n^{.022}}{n}\left[1+64 b^2 S_8 L_n^2\right]
       \le\frac{\delta_p\gamma^2}{2M^2}.
\end{resultline}
By Chebyshev and a union bound over the two statistics for every unordered pair, except with probability $\delta_p$ no budget overflow occurs and all estimates are within $\gamma$ of their respective expectations. Each ordered reverse score is defined by negation and the reverse missing-mass charge is identical.

\outlineentry{2}{C.6. Observable Decision and Adaptation}{subsection.C.6}
\subsection{Observable Decision and Adaptation}\label{ap:upper6}

If all $\overline B'_{ij}\le2\gamma$ return the single index minimizing $\max_i\overline Y_{ij}$ with zero diagonal and lowest-index ties. Otherwise give no certificate. On the event of \app{ap:upper5} any certified answer has $B_{\rm miss}\le3\gamma$ for every pair. By \eqref{eq:M10}, with $o$ a fixed optimizer, we have
\[
 \overline Y_{oj}\ge .55 S_{oj}-(68/t)D_*-6\gamma.
\]
As in the proof of \eqref{eq:14}, antisymmetry and the zero diagonal imply
$.55 S_{o\hat i}\le2(68/t)D_*+12\gamma$.
Since $D_{o\hat i}\le4.5 S_{o\hat i}$,
\[
 L_{\hat i}\le
 \left[33+\frac{33}{32}\frac{9\cdot68}{.55t}\right]D_*
  +\frac{33}{32}\frac{9\cdot6}{.55}\gamma
 \le A D_*+\epsilon .
\]
The inputs are sufficient since $t=1250/A$, $A\ge4000$. For every instance, the joint probability of a certified return and failure is at most $\delta_p$. Whenever \eqref{eq:M11} holds the certificate also passes on this event of simultaneous accuracy. There is no division by a data-dependent acceptance rate.

Use the following combined rule. At $\eta=0$ go directly to the clean choice in \app{ap:frequency5x2}. For $\eta>0$, try the count procedure with $T_p=\lfloor T/3\rfloor$ and $\delta_p=\delta/2$ only if $n\ge3$ and \eqref{eq:M8}, \eqref{eq:M12} hold. If unavailable, give \app{ap:local7} the full budget and confidence parameter. If the count procedure certifies an index, return it. On overflow or failure to certify, give \app{ap:local7} the remaining $T-T_p$ fresh episodes and failure budget $\delta/2$. Pad unused slots, if required, by running a fixed student and ignoring its data. The rule never needs $N$ or the reset probabilities.

At positive noise, the count stage and the localized stage each spend at most one third of the budget offered to them. If both are tried, the failure budgets for the two certificates and the last procedure are $\delta/2,\delta/4,\delta/4$. At least $4T/9$ episodes remain for the last procedure, or at least $2T/9-1/2$ for either member of its optional split. Skipping an unavailable stage only improves these allocations. Thus the joint error bounds preserve \eqref{eq:1}, \eqref{eq:L1} and the additional guarantees in \app{ap:frequency5x2} up to universal changes in sufficient budgets. The last paragraph of \app{ap:local7} specifies a version proving both theorems using only the results here.

\outlineentry{2}{C.7. Sample Size Calculation}{subsection.C.7}
\subsection{Sample Size Calculation}\label{ap:upper7}

Fix $A,\epsilon,\delta,M$. All constants in this paragraph may depend on them. Write $l=\log(eN)$. For large $N$, first suppose
\[
                C_A l^3\le r\le c_3 l^4,
\]
where $C_A$ is as in the converse and $c_3>0$ is sufficiently small. A budget $T\ge C_4 N r^2/l^7$ yields $n\ge c C_4 N r^2/l^7\gtrsim N/l$ and $L_n\ge l/2$. Hence $m\le C_5 r/l^3$ and \eqref{eq:M8} holds by choosing $c_3$ small. The public conditions \eqref{eq:M12} hold for all sufficiently large $N$ since $n^{-.978}(1+\log^2 n)\to0$. Taking $C_4$ large gives \eqref{eq:M11}. Larger budgets also work since the lower bound on $L_n$ persists and $m$ is nonincreasing in $n$. Thus the certificate suffices here.

If $r\ge c_3 l^4$ and $r\ge C_A l^3$, then \eqref{eq:1} already costs $O(Nr/l^3)$ with the four fixed parameters, which is within a factor $\max(1,1/c_3)$ of the target in \eqref{eq:M5}. Indeed $\log(e+N/A^2)\asymp_A l$ and $N/l^3$ has a positive lower bound on $N\ge1$. The bounded range of $N$ left over in the first case is also covered by increasing a constant in \eqref{eq:1}. This proves \eqref{eq:M5} together with \eqref{eq:M1}--\eqref{eq:M2}. The result leaves open the best constant at the lower edge $r\asymp l^3$. The effect of visit information is quantified separately in \app{ap:proxy}.

%% file: app-lower.tex
\outlineentry{1}{D. Proof of Theorem 1, Lower Bound with Unknown Visit Probabilities}{appendix.D}
\section{Proof of Theorem 1, Lower Bound with Unknown Visit Probabilities}\label{ap:lower}
We prove the matching lower bound in the intermediate range of \thm{th:width}. The key distinction from the uniform-key bound of \app{ap:jointbounds3} is that the reset probabilities are unknown. A revealed table of reset probabilities would invalidate the cancellation used here.

Let $M=2$, $A\ge1$, $0<\epsilon\le1/256$, $0<\delta\le1/4$, $0<\eta\le1/2$, $r=\eta H$, and let $N\ge1$ be an integer upper bound on the number of jointly reachable disagreement histories at each depth. The lower bound permits arbitrary output laws and arbitrary adaptive exploration, including seeing the current label before acting. It also covers an arbitrary output policy evaluated in the hidden environment. It uses an unknown reset law and deterministic later states. In particular, labels cannot be requested at a specified key.

\outlineentry{2}{D.1. An Explicit Lower Bound}{subsection.D.1}
\subsection{An Explicit Lower Bound}\label{ap:lower1}

Put $\ell=\log(eN)$ and
\[
 m=\lceil4\ell\rceil,\qquad L=2^{24}A,\qquad
 k=\min\{m,\lfloor r/(256 L^2m^3)\rfloor\},\qquad
 \theta=1/(2^{30} A).
\]
For $k\ge1$,
\begin{resultline}{M1}
 T_N^*\ \ge\ \frac{\theta N k^2}{102400m}.
\end{resultline}
In particular for fixed $A,\epsilon,\delta$ and $r\ge C_A\log^3(eN)$ the lower bound, combined with \eqref{eq:3} in \app{ap:frequency}, is
\begin{resultline}{M2}
 \Omega_{A,\epsilon,\delta}\!\left(
    \frac{Nr}{\log^3(eN)}
     \min\left\{1,\frac{r}{\log^4(eN)}\right\}\right).
\end{resultline}
Indeed the floor loses at most a factor two relative to its argument when active and below the cap. Below the cap \eqref{eq:M1} gives a fixed multiple of $Nr^2/\log^7(eN)$, which suffices in both ranges. At the cap $r\ge256L^2m^4$, so \eqref{eq:20} applies and \eqref{eq:3} supplies the other rate. In fact $m\le5\ell$, so $C_A=256(2^{24}A)^2 5^3$ ensures $k\ge1$ for $r\ge C_A\ell^3$. The ratio of the threshold $256 L^2m^4$ to the right side of \eqref{eq:20} is $512(m/m_0)^4$, with $m_0=\lceil\log(e+N/A^2)\rceil$ as in \app{ap:frequency6}. Since $m_0\le m$, the implication holds also for $N=1$. The constants in \eqref{eq:M2} can be very small.

\outlineentry{2}{D.2. An Intensity Prior That Hides Frequent Keys}{subsection.D.2}
\subsection{An Intensity Prior That Hides Frequent Keys}\label{ap:lower2}

Write
\[
 B=m/100,\qquad a=B(k/(4m))^2=k^2/(1600m),\qquad \lambda_0=\theta a,\qquad D=2m-k-1.
\]
Use the $D+1$ distinct Chebyshev extrema $x_j$, $0\le j\le D$, affinely mapped to $[a,B]$ in decreasing order. Let $l_j$ be their degree-$D$ cardinal interpolation polynomials. There is no singular endpoint since $a>0$ and $D\ge m-1\ge3$. Define a signed measure
\[
 \sigma=\delta_{\lambda_0}-\sum_{j=0}^D
           l_j(\lambda_0)(\lambda_0/x_j)^{k+1}\delta_{x_j}.
\]
Then
\begin{resultline}{M3}
 \int \lambda^s\,d\sigma=0\quad (k+1\le s\le2m),\qquad
 \frac{1}{\lambda_0}\int_{[a,B]}\lambda\,d|\sigma|
       \le(8\theta)^k.
\end{resultline}
For the first assertion interpolate the monomial of degree $s-k-1$. For the second, outside the interpolation interval $\operatorname{sgn}l_j(\lambda_0)=(-1)^{D+j}$ in decreasing node order. The mapped Chebyshev polynomial takes the values $(-1)^j$, so the two sign patterns agree up to the common factor $(-1)^D$. Thus their absolute values sum to the absolute value of the mapped Chebyshev polynomial at $\lambda_0$. This is at most
\[
 \exp\left\{D\,\operatorname{arcosh}\frac{B+a}{B-a}\right\}
 =\exp\left\{2D\,\operatorname{artanh}\frac{k}{4m}\right\}
 \le e^{2k}\le8^k .
\]
Use $\operatorname{artanh}v\le v/(1-v^2)$ for $0\le v\le1/4$. Multiplication by $(\lambda_0/x_j)^k$ gives \eqref{eq:M3}. The first moment is needed because reset probabilities are proportional to the intensities.

\outlineentry{2}{D.3. A Fixed Controlled Process for Each Draw}{subsection.D.3}
\subsection{A Fixed Controlled Process for Each Draw}\label{ap:lower3}

Take the label-parameter laws $\mu_0,\mu_1$ on $\{0,1,L,4L,\ldots,Lm^2\}$ from \app{ap:frequency6}, using $m,L$ above. They agree in moments through $m$ and have at most $8/L$ mass off their respective main nodes. Since $k\ge1$, $H\ge2r\ge512 L^2m^3$ and the parameters are legal. For bit $b$, independently for each of $N$ keys, make the following draws.

\begin{enumerate}
\item Draw $\lambda_i$ from $|\sigma|/\|\sigma\|_1$ and note the sign of the atom.
\item Draw $z_i$ from $\mu_b$ at a positive atom and $\mu_{1-b}$ at a negative atom.
\end{enumerate}

Freeze \emph{both} arrays. Reset independently each episode with probabilities $\lambda_i/\Lambda$, where $\Lambda=\sum_i\lambda_i$. The initial state names the key and all later states are constant. Student zero chooses zero and student one uses Bernoulli parameter $1/H$ at all histories. The clean teacher uses $z_i/H$ throughout the episode, including off the shared path. Replacement is fair binary. Only all-zero prefixes per key are shared, so the width is exactly $N$. Both candidate tables, and all public inputs, are the same across worlds. The initial distribution is part of the unknown environment.

Let $J$ be the reset mass of the keys with $z_i\ne b$. The loss of student $b$ is at most $J$. Since $\Lambda\ge N\lambda_0$ deterministically and $\|\sigma\|_1\ge1$, \eqref{eq:M3} gives
\[
 E J\le 8/L+(8\theta)^k,\qquad
 \Pr\{L_b>1/(4096 A)\}<1/100.
\]
On a good draw of the environment and teacher, any successful output decodes $b$. To see this without knowing the reset weights, map the output to the probability law of the event of at least one action one. The two candidate probabilities are $0$ and $1-(1-1/H)^H$, independent of the key law. Their squared Hellinger distance is at least $1-e^{-1/2}$. By contraction and the triangle inequality, the output in root distance to the correct event law is at most
$\sqrt{1/4096+1/256}+1/64<.081$, less than half the separation. Nearest-event decoding uses only the separation of the two event laws. For a single candidate one can just read its index.

\textbf{A policy output and the unknown reset law.} If the output specifies a policy instead of an explicit joint law, its true event marginal need not be known. Write $U_N$ for the uniform key law and $p$ for the true one. Then
\[
 p_i\ge(1-\xi)/N,\qquad
 \operatorname{TV}(p,U_N)\le\xi=1-N\lambda_0/\Lambda,\qquad
 E\xi\le E[(\Lambda-N\lambda_0)/(N\lambda_0)]\le(8\theta)^k.
\]
The last step uses \eqref{eq:M3} and the absolute-intensity prior, with all deviations from $\lambda_0$ nonnegative. Charge probability $.001$ to the event $\xi>\tau_k=1000(8\theta)^k$. On its complement, compute the output policy's event law \emph{under uniform keys} and deterministic later states. Its distance in root Hellinger to the true output marginal is at most $\sqrt{\operatorname{TV}(p,U_N)}\le\sqrt{\tau_k}<.003$ by contraction, even for data-dependent policies. This leaves total radius below $.084$. The decoder needs no hidden reset parameters, and it works even if success was promised only for environments with $p_i\ge(1-\tau_k)/N$ at every key. A promise restricted to these draws can be used by charging the exceptional probability before testing, without conditioning the product prior.

\outlineentry{2}{D.4. The Entire Interactive Record}{subsection.D.4}
\subsection{The Entire Interactive Record}\label{ap:lower4}

In a larger experiment, for each key independently observe a count $S_i\sim\operatorname{Pois}(\lambda_i)$ and its $H S_i$ labels in order. The sampled intensities and teacher parameters themselves are not observed. Given the two arrays, the total is Poisson with mean $\Lambda$. Conditional on the total, a uniform shuffle of the multiset of keys has the product law with probabilities $\lambda_i/\Lambda$ at that length. Interleave each key's label strings in the order of its occurrences.

If $N\lambda_0\ge64$ and $T\le N\lambda_0/2$, the probability of insufficient episodes is at most $\exp(-N\lambda_0/8)<.001$ by the Poisson lower-tail inequality. On sufficiency, the learner can be simulated from the first $T$ interleaved strings with independent randomness. Its actions do not affect later states or label parameters. It can select policies adaptively, deviate from the two students, and use labels before choosing actions. The shuffle, learner and decoder are a single randomized kernel common to both bits. The success guarantee is applied conditional on each fixed pair of arrays, for which the first $T$ episodes on sufficiency have exactly the original law. Thus the two error probabilities would each be at most $\delta+.01+.001+.001$.

We show that the Poisson data do not permit this test. For one key write
\[
 Q_{b,s}=\int\operatorname{Ber}\big(\eta/2+(1-\eta)z/H\big)^{\otimes Hs}\,d\mu_b(z).
\]
Because the prior on the label parameter swaps according to the sign of the intensity atom, the difference of the two joint laws on the slice $S_i=s$ is exactly
\begin{resultline}{M4}
 \frac{Q_{0,s}-Q_{1,s}}{\|\sigma\|_1}
             \int e^{-\lambda}\frac{\lambda^s}{s!}\,d\sigma(\lambda).
\end{resultline}
The prior integral defining $Q_{b,s}$ occurs once, outside all visits. Counts are not labels and are included in \eqref{eq:M4}.

\begin{itemize}
\item[$\bullet$] For $s\le k$, the moment expansion in \app{ap:frequency6} gives
\[
 \operatorname{KL}(Q_{1,s}\Vert Q_{0,s})
 \le (162/L^2)16^{-m-1}\exp(64sL^2 m^4/r)
 \le (162/L^2)16^{-m-1} e^{m/4}.
\]
Thus total variation is at most $e^{-m}$ by Pinsker. The sum over these slices costs at most this much, since their absolute mixing coefficients sum to at most one.
\item[$\bullet$] For $k<s\le m$, insert the degree-$m$ Taylor polynomial of $e^{-\lambda}$ about zero into \eqref{eq:M4}. All terms vanish by \eqref{eq:M3}. The uniform absolute remainder is at most $B^{m+1}/(m+1)!$. Since the conditional total variation never exceeds one, the sum of slice variations is at most $e^B B^{m+1}/(m+1)!\le e^{-3m}$ by $(m+1)!\ge((m+1)/e)^{m+1}$.
\item[$\bullet$] For $s>m$, the Poisson tail is at most $(eB/m)^m\le e^{-3m}$, uniformly in the intensity. The data on this event may be completely informative.
\end{itemize}

The total variation of all independent key records is at most $N(e^{-m}+2e^{-3m})\le e^{-4}+2e^{-12}<.01833$ by the product inequality and $m\ge4\log(eN)$. This contradicts the required $1-2(\delta+.012)\ge .476$. Thus $T_N^*>N\lambda_0/2$ for $N\lambda_0\ge64$. If $N\lambda_0<64$, the trivial $T_N^*\ge1$ follows by the two candidate teachers with a uniform key law before any observation. Together the cases give \eqref{eq:M1}.

\textbf{Scope of the gain.} This construction varies the reset probabilities. Under uniform sampling, exceptional high counts can expose the parameter even when the mean count is much smaller. The additional signed interpolation makes the entire marked count law close, including those high counts, by mixing different fixed environments. A minimax lower bound over unknown reset laws permits this prior because the required guarantee is pointwise in the environment and teacher.

\textbf{Known deterministic initial state.} The same obstruction holds if the reset is a publicly known point mass and just one transition kernel is unknown. Put a common deterministic action at the first step with a common clean teacher row there. After any first action, reveal a key drawn independently with law $p$. Use the construction for $H-1$ remaining steps and replace $r$ by $\eta(H-1)$ in the parameters. The extra observed label and any initial learner action are simulated without the key. The event for decoding ignores the first action. The common initial row carries no disagreement and the candidates reach only one first action. Thus the pairwise width is unchanged. Conversely, allowing the exact probabilities on all visited prefixes as side information changes the experiment.

%% file: app-local.tex
\outlineentry{1}{E. Proof of Theorem 2, Localization over Candidates}{appendix.E}
\section{Proof of Theorem 2, Localization over Candidates}\label{ap:local}
We prove \eqref{eq:L1} under the hypotheses of \thm{th:local}. The localized rule needs neither $N$ nor $D_*$. We first analyze it in isolation, including at zero noise. We then specify the combination that also retains the one-block bound \eqref{eq:14} when it uses that rule and the additional guarantees of \citet{prior} up to universal changes in sufficient budgets.

The extra factor $M$ in \eqref{eq:1} comes from uniformly collecting paths from all candidates. Here each block is drawn from the current weights. At a prefix where even the smaller of two candidate probabilities exceeds a large multiple of the sampling probability, the pair stops using that subtree. The lost mass averaged over opponents is charged to the distance from the comparator to the sampling mixture. A second deletion, chosen by the observed visit counts, is paid for explicitly. The procedure changes the weights once per block, and retains plausible candidates between scales. To avoid optimizing over an unknown $D_*$, the proof considers the first scale where an optimal candidate is dropped.

\outlineentry{2}{E.1. A Comparison with a Smaller Mismatch Coefficient}{subsection.E.1}
\subsection{A Comparison with a Smaller Mismatch Coefficient}\label{ap:local1}

Use
\[
 t=\max\{2000/(3A),1/(6\sqrt{1+r})\}\le1/6,\qquad a=.42,\quad b=10/(3t).
\]
Let $z$ be the inverse-count sum in \app{ap:frequency4}, setting $z=0$ if $\eta=0$. For $z\le4$ use $4f$ from \eqref{eq:10} at every noise level. Remove equal rows before forming the products and testing for common zeros. For $z>4$ use the test in \app{ap:analytic} through the same inclusive crossing, now with $c=1$ (so $g_x=\psi_x$), and set
\[
 \rho^{-1}=\max\{1,(2^{30}t^2z)^{1/3}\}.
\]
The normalization in the integral also uses $c=1$. Denote the resulting endpoint by $F$. For $s,e$ of the full prefix,
\begin{resultline}{L2}
 E_U F\ge a s-b e,\qquad
 |E_U F|\le32(s+e/t),\qquad
 E_U F^2\le64(s+e/t^2).
\end{resultline}
The first constants matter for keeping $A=4000$. We prove the improvement here.

For the direct test, \eqref{eq:10} and the argument of \eqref{eq:11} give the first and third claims. On the reduced products, $|E_P f|\le1.5d^\circ$ follows by subtracting $v^2$, $v=(\sqrt P+\sqrt Q)/2$, and using $|f(P-v^2)|\le(3/4)(\sqrt P-\sqrt Q)^2$ pointwise. Expand $U-P$ as in the analytic lemma. Since $E_P(4f)^2\le32s$ and $|4f|\le4$, this costs at most $16\sqrt{se}+8e$. Together with $6s$ this is below the second envelope.

For the analytic test, use the derivation of the analytic lemma with the following numerical changes. At the center,
\[
 1-\Re C_v\le(2/250+1/36)m_v,\qquad
 |\Im C_v-t m_v|\le(2/250+1/108)t m_v.
\]
These follow from $u_x\le x^2/250$, $E_p|x|^3\le 2m_v$ and the sine remainder. The same bounds with reversed sign hold for the other candidate. Put $h=2/250+1/108$. The product recursion and complement-arc estimate in that lemma give
\[
 E_P F\ \ge\
 \left[(1-h)\left(1-2(2/250+1/36)-\tfrac12(2(1+h)/6)^2\right)-8/1024\right]s
 > .84s
\]
for positive $s$. If $s=0$, $F=0$. As before $|E_P F|\le1.012s$, $E_P F^2\le4.1s$, $|F|\le2.002/t$. For the last bound we use the value at zero and the omitted arc. The absolute mass on the retained arc can be much larger. Thus $U\le2P+2(\sqrt U-\sqrt P)^2$ gives the third claim. The absolute mean estimate also follows by expanding $U-P$, bounding the change by $2\sqrt{2e\cdot4.1s}+4.004e/t$.

For the one-sided bound we exploit that both $U$ and $P$ on this fixed prefix are products. If $e\le2/3$, the sum $d_0$ of local row distances through the crossing satisfies $d_0\le-\log(1-e)\le1.65e$. At the center and on the omitted arc respectively $|g_x-1|\le Kt|x|$ with $K=1.004,8$. At one coordinate with clean teacher row $u$,
\[
 |(E_u-E_p)g|\le Kt\sum_y|u_y-p_y|\,|x(y)|
 \le Kt(4\sqrt{m_vD(p,u)}+2D(p,u)).
\]
This uses the expansion about $\sqrt p$, $E_p x^2\le2m_v$ and $|x|\le1$. Telescope products of means of modulus at most one. The common centering terms cancel. Cauchy--Schwarz over coordinates and the complement-arc formula then give
\[
 |E_U F-E_P F|
 \le1.012(4\sqrt{s d_0}+2d_0)
 \le .42s+20e .
\]
Indeed $2(1.012)1.65+(4.048)^2\,1.65/(4\cdot.42)<19.434<20$. Since $b\ge20$, this proves the desired bound. For $e>2/3$, $F\ge-2.002/t$ and $a s\le.84$. The inequality $2.002+.84/6<20/9$ finishes \eqref{eq:L2}.

For noise use \eqref{eq:7} exactly as in \app{ap:frequency4}, with $K=4$ for direct endpoints. On the new retained arc $|g_x-1|\le8192t\rho$. Use in the product version of \eqref{eq:7} the value $2^{30}\eta t^2\rho^2$ in place of $\beta$ and multiply by $[\rho\exp(22/\rho)/(\pi t)]^2$. This dominates the cost since $\beta\le8\eta$, also in the case of constant factors. As in \eqref{eq:12} we obtain
\begin{resultline}{L3}
 B_{ah}\le C r\exp\{C(z_{ah}/A^2)^{1/3}\}.
\end{resultline}
Indeed the product is at most $\exp(1/\rho)$, $z\le r$, and $t^2z\le(2000/3)^2 z/A^2+1/36$. The directly evaluated branch has product at most $e^{8z}\le e^{32}$. Constants are absolute. Equal candidate rows in the analytic test have $g=1$.

\outlineentry{2}{E.2. Stopping at a Small Sampling Probability}{subsection.E.2}
\subsection{Stopping at a Small Sampling Probability}\label{ap:local2}

Fix a set of active candidates and positive weights $w$ on it. Independently run one $j\sim w$ per episode of a block, without within-block updates. Let $P_w=\sum_j w_jP_j$. Quantities given past blocks are considered conditionally throughout. Use
\[
 B_0=4096,\qquad \Delta_i(w)=\sum_jw_jD_{ij}.
\]
For each unordered pair $i,j$ stop \emph{before} the first history with $l_x>B_0P_w(x)$. Delete that endpoint and all descendants. These ratios are computable from the candidate products. Call the undeleted part of the tree $G_{ij}$ and set $\alpha_x=k_x/P_w(x)$ on it, zero elsewhere. This deletion does not move any mass to an earlier endpoint. A path that never reaches a removed history keeps all its endpoints. Let
$S^G_{ij}=\sum_{x\in G_{ij}} k_xs_x$.
The clean and noise calculations \eqref{eq:4}, \eqref{eq:7}--\eqref{eq:9}, \eqref{eq:16} hold for these weights, with $m=B_0$ and with subtree masses \emph{at most} $l_x$ for retained nodes and zero elsewhere. In particular the conditional expected remaining sum at a retained node is at most $l_x/P_w(x)\le B_0$. This uses the sampling mixture, marginalizing the executed index. The path probabilities and this rule do not involve any teacher parameter.

\textbf{Lost signal.} Let $E_i$ be the event that on a path $P_i(x)>B_0P_w(x)$ occurs at any prefix. For every $j$, lost $k$-mass is the sum of $l_x$ over the disjoint first deletions for this pair, and is at most $P_j(E_i)$. The first crossings for $i$ form an antichain. By the Hellinger contraction on reporting these first crossings or no crossing,
\[
 \sum_j w_j P_j(E_i)=P_w(E_i)
 \le \frac{2D(P_i,P_w)}{(\sqrt{B_0}-1)^2}
 \le \frac{2\Delta_i(w)}{(\sqrt{B_0}-1)^2}.
\]
The last inequality is concavity of the affinity in its second input. This is where a uniform bound per pair on the mass lost would be too strong. Since $s\le2$, \eqref{eq:5} yields
\begin{resultline}{L4}
 a\sum_j w_j S^G_{ij}\ \ge\
 \left(\frac{a}{4.5}-\frac{4a}{(\sqrt{B_0}-1)^2}\right)\Delta_i(w)
 \ \ge\ .092\Delta_i(w).
\end{resultline}
Also $S_{ij}\le2D_{ij}$ since $S_{ij}$ is the sum of $l_xJ_x$ up through the crossing, $l_x\le\sqrt{P_i(x)P_j(x)}$, $J_x\le2D(\pi_i,\pi_j)$ and the latter loss telescopes after weighting by the root product. All pair statistics below are zero on the diagonal.

\outlineentry{2}{E.3. One Block at a Fixed Scale}{subsection.E.3}
\subsection{One Block at a Fixed Scale}\label{ap:local3}

Let $0<R\le1$ and $n\ge10^8\sqrt{1+r}/R$ be the block size. Call the diameter of an active set $\max_{i,j}D_{ij}$. The following bounds are needed only when this diameter is at most $9R$. Here $R$ denotes a localization scale, distinct from the weight cutoff $R_{\rm wt}$ in \app{ap:upper1}. We do not check this unobserved event in the algorithm.

Run the block in \app{ap:local2}. Before reading labels do the following for each pair. Use \eqref{eq:6}--\eqref{eq:8} with the retained weights, the test of \app{ap:local1} and the observed counts on complete histories. For $d$ in $\{4\}\cup\{z_{ah}:z_{ah}>4\}$ delete all retained endpoints with $z>d$ and form $V(d)$ as in \eqref{eq:8}. Among cutoffs with $V(d)\le R^2$, take the largest from this set. If none qualifies, delete all endpoints for this pair. The sample statistic of the remaining endpoints is $Z_{ij}$, with $Z_{ji}=-Z_{ij}$. For cutoffs between observed values, the largest qualifying member retains at least the same terms. Define the observable charge and its upper envelope by
\[
 U_{ij}=\frac{a}{n}\sum_{a',h:\ \text{second deletion}}\alpha_{a'h}s_{a'h},
 \qquad U^{\rm all}_{ij}=\frac{a}{n}\sum_{a',h}\alpha_{a'h}s_{a'h}.
\]
The charge covers only deletions by the count-based rule after \app{ap:local2}. It is symmetric. Here and below the test functions themselves need no true teacher row. By \eqref{eq:L2}, independent sampling and \eqref{eq:5},
\begin{resultline}{L5}
 E[Z_{ij}+U_{ij}]\ \ge\ aS^G_{ij}-4bL_i.
\end{resultline}
Indeed a deleted endpoint loses at most the positive term of \eqref{eq:L2} in this lower bound. This argument does not require a fixed cutoff.

Let $o$ be one fixed optimal index. The moment bounds used in the update are
\begin{resultline}{L6}
 E(U_{ij}^{\rm all})^2\le100R^2,\qquad
 E Z_{oj}^2\le10^6 R^2
 \quad\text{if }o\text{ is active and }D_*\le10R/A.
\end{resultline}
The first bound needs only the diameter assumption. By \eqref{eq:4}, $S_{ij}\le18R$ and $s\le2$, its left side is at most
$a^2[(18R)^2+4B_0(36R)/n]$.
For the second, the absolute conditional mean given the paths is bounded using \eqref{eq:L2} by $32$ times the average of the path function
$Y=\sum_h\alpha_h(s_h+e_h/t)$
before the second deletion. Its expectation is at most $18R+4D_*/t\le18.06R$. Its second moment is at most $4B_0(72R+8D_*/t^2)$ by \eqref{eq:4}. Since $D_*/t\le.015R$ and $1/t\le6\sqrt{1+r}$, the second moment of its independent block average is at most $327R^2$. The contribution from the conditional mean of $Z_{oj}$ is thus at most $32^2\cdot327R^2$. Conditional clean fluctuations cost at most
$4B_0\cdot64(18R+4D_*/t^2)/n$
in expectation, by \eqref{eq:9}, the $L^2$ triangle inequality on one path and \eqref{eq:4}. The noise residual costs at most $R^2$ by construction. The three terms are orthogonal after centering as in \eqref{eq:8}--\eqref{eq:9}, which proves \eqref{eq:L6}. No second moment of this size is required for scores between two poor candidates.

\outlineentry{2}{E.4. Why the Observable Charge Is Small with Repeated Visits}{subsection.E.4}
\subsection{Why the Observable Charge Is Small with Repeated Visits}\label{ap:local4}

Put $\ell=\log(e+N/A^2)$, $\gamma=10^{-4}$. Under the diameter condition alone there is a universal $C_*$ such that
\begin{resultline}{L7}
 n\ge C_*\left[1/R+r/R^2+Nr/(R A^2\ell^3)\right]
 \quad\Longrightarrow\quad E U_{ij}\le\gamma R .
\end{resultline}
This estimate holds conditionally on any past leading to the current weights and active set. The uniform occupancy calculation \eqref{eq:16} has the following exact substitution. Use $P_w$ and
\[
 C^G_{ij}(n)=\sum_{x\in G_{ij}\cap{\cal J}_{ij}}
             \frac{l_x}{P_w(x)}[1-(1-P_w(x))^n]\le B_0 NH .
\]
For a deterministic $d\ge4$, write $U(d)$ for the charge with only endpoints $z>d$ removed in the second deletion. Then
\[
 E U(d)\le 2a\,c_n/d,\qquad
 E V(d)\le\frac{C B_0 r}{n}
 \big[1+(c_n/d)\exp\{C(d/A^2)^{1/3}\}\big],\qquad
 c_n=\eta C^G_{ij}(n)/n.
\]
To see this, condition on all paths except one. On the retained tree the weights and the fixed-cutoff bound \eqref{eq:L3} are prefix functions on the remaining path with each count equal to one plus the number on the other paths. Its subtree mass is bounded by $l_x$. This proves the same estimate by \eqref{eq:4} and the inverse binomial identity in \eqref{eq:17}. All retained ancestors lie in $G_{ij}$. The exponential interpolation after \eqref{eq:17} still applies. No use is made of the learner knowing $P_w$ as an absolute probability.

Choose $d=\max(4,c_1A^2\ell^3)$ with $c_1$ sufficiently small. As in \eqref{eq:18} the exponential factor is at most $C'(1+N/(A^2\ell^3))$. The budget implies $c_n/d\le B_0R/(C_* c_1)$ and $r/n\le R^2/[C_*(1+RN/(A^2\ell^3))]$. By increasing $C_*$, this gives $E U(d)\le\gamma R/2$ and $E V(d)\le(\gamma/20)^2R^2$. The selected charge is bounded by
\[
 U_{ij}\le U(d)+U^{\rm all}_{ij}{\bf1}_{\{V(d)>R^2\}} .
\]
Apply Cauchy--Schwarz, \eqref{eq:L6}, and Markov's inequality. This proves \eqref{eq:L7} without a union bound over pairs inside a block. This step also gives a distributional sufficient condition if the same upper bound on $C^G_{ij}(n)/(B_0 H)$ holds for all reachable weights and pairs in the relevant blocks. Any replacement for $N$ must also replace it in the logarithm.

\outlineentry{2}{E.5. Update, Certificate and Confidence at a Scale}{subsection.E.5}
\subsection{Update, Certificate and Confidence at a Scale}\label{ap:local5}

Take $L=10^{11}$, $0<\xi\le1/4$ and
\[
 K=\left\lceil 10^4 L^2\gamma^{-2}\log(32M/\xi)\right\rceil,\qquad
 \lambda=\gamma/(4L^2R).
\]
All these constants are conservative. Start with uniform weights on the current active set. Use $K$ fresh blocks of size $n$ at the current scale. In each block form
\[
 Y_i=\sum_j w_j\big[\operatorname{clip}_{[-LR,LR]} Z_{ij}
                     +\min(U_{ij},LR)\big],\qquad
 h_w=\sum_{i,j}w_iw_j\min(U_{ij},LR).
\]
Update $w_i$ proportionally to $w_i\exp(\lambda Y_i)$ only after the block. The clipping is applied to a \emph{whole pair score}, after multiplying signed frequencies. By antisymmetry $\sum_i w_iY_i=h_w$ on every transcript. The scale passes the observable check if
\begin{resultline}{L8}
 \overline h\le2\gamma R,
\end{resultline}
where bars here denote equal block averages. A failure returns no certificate, so the combined algorithm uses its reserved fallback. Let $\Delta_i$ be the average of $\Delta_i(w)$ over these blocks, using the pre-update weights.

For any fixed active $o$, the exponential weights potential and Hoeffding's lemma on the interval $[-LR,2LR]$ give the deterministic inequality
\begin{resultline}{L9}
 \overline Y_o\le\overline h+
 \frac{\log M}{\lambda K}+\frac98\lambda L^2R^2
 \le\overline h+\gamma R .
\end{resultline}
For clarity, a single update has log normalizer bounded by $\lambda h_w+9\lambda^2L^2R^2/8$ and the final unnormalized mass dominates the one at $o$. In the following expectations let $E_-$ condition on all earlier blocks. Hoeffding's bound on the centered block differences, using conditional ranges $3LR$ and $LR$, implies
\begin{resultline}{L10}
 \overline{E_-Y_o}\le\overline Y_o+\gamma R,\qquad
 \overline h\le\overline{E_-h_w}+\gamma R .
\end{resultline}
The first inequality is needed only for a fixed optimizer chosen before data collection and still active at scale entry. Each failure probability is at most $\exp[-2K\gamma^2/(9L^2)]\le\xi/4$, conditional on the past at entry. This follows by multiplying the conditional exponential bounds and applying Markov's inequality. It requires no independence across different pairs.

If the starting diameter is at most $9R$ and \eqref{eq:L7} holds, then $E_- h_w\le\gamma R$ since the weights sum to one. The second bound in \eqref{eq:L10} implies passage of \eqref{eq:L8}. Regardless of \eqref{eq:L7}, when $o$ is active, $D_*\le10R/A$ and the diameter condition holds, \eqref{eq:L5}--\eqref{eq:L6} imply
\[
 E_-Y_o\ge .092\Delta_o(w)-.02 A D_*-\gamma R.
\]
Indeed the clipping losses are bounded above by $E_-[Z_{oj}^2+U_{oj}^2]/(LR)\le (10^6+100)R/L\le\gamma R$ for each pair. Use \eqref{eq:L4} and $4b=40/(3t)\le.02 A$. Thus on \eqref{eq:L8}--\eqref{eq:L10},
\begin{resultline}{L11}
 .092\Delta_o\le .02 A D_*+5\gamma R.
\end{resultline}
The probability argument bounds a joint bad event with \eqref{eq:L8}. It does not assume that conditioning on passage preserves the data law.

\textbf{Measuring $\Delta_i$.} Use the $Kn$ actual sampled student trajectories at this scale. If candidate $j$ was executed and $\tau$ observed, record
$B_i=\max(-1000,1-\sqrt{P_i(\tau)/P_j(\tau)})$
for all active $i$, using the known products. Let $\widehat\Delta_i$ be their average. With probability at least $1-\xi/2$ simultaneously,
\begin{resultline}{L12}
 .999\Delta_i-.001R\le\widehat\Delta_i
       \le1.003\Delta_i+.001R.
\end{resultline}
To prove it, before truncation the first moment under $P_j$ is $D_{ij}$ and the second is at most $2D_{ij}$, also on nonmatching supports. Truncation raises the mean by at most $.002D_{ij}$, since the increase is bounded by the square of the unclipped score divided by $1000$. For example, take $P_i=(1,0)$ and $P_j=(1/(4\,000\,000),1-1/(4\,000\,000))$, where the denominator is four million. The unclipped expectation is $.9995$ and the clipped one is $.99974975$. For $v=1/4096$ use $e^z\le1+z+z^2$ for $|z|\le1$. The conditional exponential moments for $vB_i,-vB_i$ are at most $\exp(1.003v\Delta_i(w))$ and $\exp(-.999v\Delta_i(w))$. This conditions immediately before each new draw of $j$, using within-block independent randomization. Multiplying and applying Markov to each of the $2M$ bounds costs additive $4096\log(4M/\xi)/(Kn)\le .001R$. This also proves \eqref{eq:L12} for weights that have been updated from the same stream. No sample from the teacher's trajectory law is used.

\outlineentry{2}{E.6. Localization and Budget}{subsection.E.6}
\subsection{Localization and Budget}\label{ap:local6}

Choose a total confidence budget $\delta_c\le1/4$ and a total of $T_c$ episodes for this component. Run stages $s=0,\ldots,J$, where
\[
 J=\lceil\log_2(16/\epsilon)\rceil,\quad R_s=2^{-s},\quad
 \xi_s=\delta_c 2^{s-J-1},\qquad
 n_s=\left\lfloor\frac{T_c\,2^s}{\sum_{v=0}^J K_v 2^v}\right\rfloor.
\]
Here $K_v$ uses $\xi_v$ in \app{ap:local5}. If any public floor $n_s\ge10^8\sqrt{1+r}/R_s$ fails, declare this component unavailable before collecting data. Otherwise start with all candidates, resetting weights to uniform on each new active set. At each stage proceed as follows.

\begin{enumerate}
\item Perform \app{ap:local5}. If \eqref{eq:L8} fails, return no certificate.
\item Retain precisely the active indices with $\widehat\Delta_i\le R_s$. If none qualifies, return a minimizing active index for $\widehat\Delta_i$, with a certificate. If only one remains or the stage is the last, return any retained index with a certificate. Use the smallest index to settle ties. Otherwise continue on the retained set.
\end{enumerate}

The maximum total number of episodes is at most $T_c$. Unused episodes need not be collected. If an exact number is required, execute a fixed candidate for the remaining episodes and ignore those labels. Since $\sum_{k\ge0}(1+k)2^{-k}<\infty$, $\sum K_v 2^v\le C2^J\log(M/\delta_c)$, absorbing the fixed $L,\gamma$. Also $\epsilon/32<R_J\le\epsilon/16$. The sufficient condition \eqref{eq:L1} on $T_c$ with $\delta_c$ and a large enough universal constant gives all the floors and \eqref{eq:L7} at every stage. To check the floors use $\sqrt{1+r}\le 1+r/R_s$. Multiplying the per-block requirement by $R_s$ leaves the term $r/R_s$, which is largest at the final scale. There is no extra logarithm in $1/\epsilon$.

\textbf{Proof that the first loss of the optimum is safe.} Use the joint event \eqref{eq:L10},\eqref{eq:L12} at each reached stage. Its complement has probability at most $\sum_s \xi_s\le\delta_c$. Conditional bounds at stage entry give this conclusion even with random active sets. At $R_0=1$ the active diameter is at most one (here $R_s$ denotes a scale). If two indices are retained, their $\Delta_i,\Delta_j$ are at most $1.001R_s/.999<1.003R_s$. The metric inequality
\begin{resultline}{L13}
 \sqrt{D_{ij}}\le\sqrt{\Delta_i}+\sqrt{\Delta_j}
\end{resultline}
is the root-distance triangle inequality through a random candidate from the average weights, followed by the $L^2$ triangle inequality. Thus the next diameter is at most $4.012 R_s<9R_{s+1}$. In particular, under the sufficient budget all reached stages pass \eqref{eq:L8}, whether or not $o$ is still active.

Consider any certified return. If at any stage with $o$ active one has $D_*>10R/A$, any later return $j$ is in this stage's active set. Hence $D_{oj}\le9R<.9 A D_*$. The inequality
$L_j\le(33/32)D_{oj}+33D_*$
then suffices, since $(33/32)\cdot.9+33/4000=.936375$. Otherwise consider the first stage at which $o$ fails the retention threshold. This includes an empty retained set. Then $\Delta_o\ge.999R/1.003>.996R$. From \eqref{eq:L11},
\[
 \Delta_o \le \frac{.02}{.092-.0005/.996} A D_* <.22 A D_*.
\]
This case is impossible for $D_*=0$, since $\Delta_o>.996R>0$. If any candidates remain, all of them have $\Delta_j\le1.003R<1.008\Delta_o$ at \emph{this} stage. In the empty case the empirical minimizer has
$\Delta_j\le(1.003\Delta_o+.002R)/.999\le1.008\Delta_o$.
Every possible final answer is one of these indices. Therefore \eqref{eq:L13} gives $D_{oj}\le4.02\Delta_o$, and $(33/32)4.02\cdot.22+33/4000=.9202875<1$ proves the target. If $o$ is never lost, the only alternatives are returning $o$ or ending with $D_{oj}\le4.012R_J$. Then $L_j\le2D_*+8.024R_J\le A D_*+\epsilon$.

In summary, the probability of an incorrect \emph{certified} return is at most $\delta_c$ for every budget. When \eqref{eq:L1} holds, a certificate is returned and correct on the same high-probability event. The two statements are distinct. In particular, we never infer accuracy merely from observing many repeated histories.

\paragraph{Clean labels within the localized rule.}
At $\eta=0$ we have $t=1/6$, $b=20$ and $4b=80\le .02A$. The first deletion in \app{ap:local2} still applies. By \eqref{eq:7}--\eqref{eq:8}, $\beta=0$ gives $B_{ah}=V(4)=0$. Every retained endpoint has $z=0$, so the second deletion removes nothing. Thus $U_{ij}=h_w=0$ and every reached stage passes \eqref{eq:L8}. The clean fluctuations in \eqref{eq:9} and \eqref{eq:L6} remain. With $\mathcal D=\sum_{v=0}^J K_v2^v$, the bound above gives $\mathcal D\le C2^J\log(M/\delta_c)$ and $2^J<32/\epsilon$. Taking $T_c\ge C'\log(M/\delta_c)/\epsilon$ makes $T_c\ge10^8\mathcal D$ and hence $n_s\ge10^8/R_s$ even after flooring. The events \eqref{eq:L10} and \eqref{eq:L12} and the same first-loss argument now give \eqref{eq:L1} at $r=0$.

\outlineentry{2}{E.7. Combined Single-Index Rule}{subsection.E.7}
\subsection{Combined Single-Index Rule}\label{ap:local7}

The combined rule uses the explicit clean choice in \app{ap:frequency5x2} when $\eta=0$. The smaller of the two stated remainders is at most $3.2\cdot10^6\log(M/\delta)/T$, so this choice also satisfies \eqref{eq:L1}. For $\eta>0$, check availability in \app{ap:local6} for $T_c=\lfloor T/3\rfloor$ and $\delta_c=\delta/2$. If unavailable, run the combined rule in \app{ap:frequency5} on the whole budget and confidence $\delta$. This includes the one-block rule used in \sect{sec:data}. If available, allocate the prescribed $T_c$ to \app{ap:local6}. Return its certified output when present. Otherwise run the rule of \app{ap:frequency5} with the remaining $T-T_c$ episodes and confidence $\delta/2$ using fresh randomness. This is equivalent in law to pre-allocating two independent streams, including when the unused one is never sampled.

For $\eta>0$ and a budget satisfying \eqref{eq:L1}, the certified output is present and correct except on an event of probability at most $\delta_c$, after a universal increase in the sufficient constant. Under the previously proved width budget \eqref{eq:1} or the online budget in \app{ap:frequency5x2}, the reserved rule has its guarantee if needed, allowing the changed confidence and constant fraction of the budget. Union with the event of an erroneous certified output gives failure probability at most $\delta$. The common noise domination assumption is used only for the corresponding online guarantee. Both returns are compared to the original $D_*$, so their approximation factors do not multiply.

\paragraph{A self-contained choice for the two theorems.}
In \app{ap:upper6} and here, one may instead use \app{ap:local6} with $(T_c,\delta_c)=(T,\delta)$ at $\eta=0$, returning index one if the public floors fail. At positive noise keep the count and localized stages and use only the uniform frequency procedure of \app{ap:frequency5} as the final fallback, with its entire remaining budget and the block rule of \app{ap:frequency5x2}. Its bound \eqref{eq:1} follows from \eqref{eq:14} and \eqref{eq:18}. This gives one rule for both \eqref{eq:M5} and \eqref{eq:L1} using no external online guarantee. The clean comparison with the explicit $240D_*$ guarantee and the refinement for unknown noise domination belong to the combined rule above.

%% file: app-accuracy.tex
\outlineentry{1}{F. Finite Integration, Confidence and the Cost of the Explicit Rules}{appendix.F}
\section{Finite Integration, Confidence and the Cost of the Explicit Rules}\label{ap:accuracy}

This appendix connects the integral comparisons to finite sums and gives a way to amplify the count experiment. We then compute separate budget thresholds for the public tests and trace which procedures the combined rule can actually run. These computations concern a particular implementation of the proof.

\outlineentry{2}{F.1. Precision for Path Comparisons}{subsection.F.1}
\subsection{Precision for Path Comparisons}\label{ap:precision}

Only the angular integral is approximated. Keep exact candidate-row operations, randomization, tie decisions, first crossings, deletions and comparisons apart from the use of the resulting approximate scores. In particular, the following bounds give no bit complexity for deciding whether two arbitrary input rows coincide. Compute one orientation of each pair and use its negative for the other.

All tolerances below are absolute errors for the endpoint after multilinear extension to the signed rows and before applying the outer weight. If approximating the score on each label string first, multiply these tolerances by $3^{-H}$. Indeed, each signed row sums to one and has $\ell_1$ norm at most $(1+\eta)/(1-\eta)\le3$. The product has norm at most $3^H$. The compact-arc construction in \app{ap:analytic3} gives finite approximations at either precision.

\paragraph{Localized updates.}
At scale $R_s$, take
\[
                  \tau_s=\frac{10^{-6}R_s}{1+B_0 H},
                  \qquad B_0=4096 .
\]
Compute the direct branch exactly. Since every retained $\alpha$ is at most $B_0$ and each path has at most $H$ endpoints, each block has $|\widetilde Z_{ij}-Z_{ij}|\le10^{-6}R_s$. In this expression, condition on the \emph{actual past of the approximate algorithm}. Use the weights from that past and the very same current block to define the ideal statistic $Z_{ij}$. The two algorithms need never have identical active sets or identical weights at later stages.

Given the past and the current paths, neither deletion nor $U_{ij}$ uses angular integration. Thus \eqref{eq:L4}--\eqref{eq:L7} apply to the ideal statistic on this block. Clipping the entire score is 1-Lipschitz. Antisymmetry gives $\sum_iw_i\widetilde Y_i=h_w$ on every record, and the ranges in \eqref{eq:L9} and \eqref{eq:L10} stay the same. The total clipping and integration charge before \eqref{eq:L11} is at most
\[
          \left[(10^6+100)/10^{11}+10^{-6}\right]R_s
                    =.000011001 R_s<10^{-4}R_s .
\]
Here the second-moment bound is used on the exact comparison before applying the Lipschitz inequality. Predictability of the weights suffices for \eqref{eq:L12}, so both the diameter induction and the proof at the first loss of an optimum continue to hold.

\paragraph{Count weights and proxies.}
In \app{ap:upper5}, $W'\le R=R_{\rm wt}$ and $|\Phi|\le n^{.006}$. The corresponding proxy bound in \app{ap:proxy3} is $n^{.002}$. Use the common tolerance
\[
                           \tau=\frac{\gamma}{100R n^{.006}} .
\]
Keep the zero return on a skipped request, a discarded path or an insufficient count. The error in $Y$ and its average is at most $\gamma/100$, and $B'$ is unchanged. Apply \eqref{eq:M12} or the corresponding proxy variance inequality to the exact statistic on the same sample. On its joint accuracy event, a passing certificate gives $B_{\rm miss}\le3\gamma$, and \eqref{eq:M10} implies
\[
 \overline{\widetilde Y}_{oj}\ge
       .55 S_{oj}-(68/t)D_*-\big[1.1(1+3)+1+.01\big]\gamma .
\]
The coefficient is $5.41<6$. The original selection argument allows the minimizing index to change. This establishes the required precision even though a single count weight may greatly amplify the error in an unweighted endpoint.

\outlineentry{2}{F.2. Confidence Amplification by Independent Experiments}{subsection.F.2}
\subsection{Confidence Amplification by Independent Experiments}\label{ap:amplify}

The union bound in \eqref{eq:M12} is convenient when $M$ and $\delta$ are fixed. The following alternative uses logarithmically many copies for confidence. Keep $n$ fixed \emph{per copy}, impose \eqref{eq:M8}, require overflow probability at most $1/8$, and require the variance bound for each of $\overline Y$ and $\overline{B'}$ to be at most $\gamma^2/16$. Take the smallest odd integer
\[
     B\ \ge\ 8\log\bigl(\tbinom M2/\delta_p\bigr).
\]
Run $B$ independent copies of the complete experiment. Each copy has an allocation of $\lceil4S_8 n\rceil$ episodes, or any larger integer allocation using the same $n$. Use independent resets, student draws, labels and internal randomization, with the same fixed environment and teacher. On overflow charge the copy as a failure and insert a zero vector. For every unordered pair take the median across copies of its $\overline Y$ values and the median of its $\overline{B'}$ values. Define the reverse scores by negation and copy the reverse charges. Apply the original acceptance test and minimize the maximum column entry using these two arrays.

For any fixed pair the probability of no overflow and both exact statistics lying within $\gamma$ of their respective \emph{uncapped} means is at least $1-1/8-2/16=3/4$. Hoeffding's inequality bounds failure of a strict majority by $e^{-B/8}$. A union bound over the unordered pairs recovers the same simultaneous guarantees. If \eqref{eq:M11} holds per copy, the certificate passes on this event. The precision allowance in \app{ap:precision} still applies because the median is 1-Lipschitz for the maximum norm. A fallback, when needed, uses a separate allocation. The same proof works with the three corresponding conditions in the proxy experiment.

This corollary takes medians before making a decision. Voting over returned policies need not reproduce the comparison guarantee. Amplification removes the $M^2$ union factor from the per-copy variance threshold. The quantities $R,c_*,a,C_0$ and the required per-copy budget still depend on the class and the target parameters. The corollary does not establish a joint minimax rate.

\outlineentry{2}{F.3. When the Public Tests First Permit an Attempt}{subsection.F.3}
\subsection{When the Public Tests First Permit an Attempt}\label{ap:budgets}

For comparison with the finite experiments take $M=4$, $A=4000$, $\eps=1/256$, $\delta=1/8$, $\eta=1/2$, $H=7$ and $r=3.5$. Give each outer procedure in \tbl{tab:activation} the entire integer budget $T$ separately, retaining its internal allocation. The table refers to the original single count experiment. It separates availability from the probability of certification and from the minimax episode count. Even at $N=1$, $r=3.5$ lies below the sufficient range of \thm{th:width}, since the explicit $C_A$ is about $1.44115\cdot10^{26}$.

\begin{table}[ht]
\centering
\caption{Standalone budget thresholds at the parameters of \app{ap:budgets}. Each row uses its own allocation. The grid rows report affordability if called separately. The combined procedure never runs a grid learner at these parameters.}
\label{tab:activation}
\begin{tabular}{@{}lr@{}}
\toprule
Condition imposed & $\log_{10} T$ required\\
\midrule
Localized block floors, \app{ap:local6} with one third of $T$ & $47.671780$\\
Count experiment, \eqref{eq:M12} alone with one third of $T$ & $47.836855$\\
Count experiment, both \eqref{eq:M8} and \eqref{eq:M12} & $53\,583\,040.014079$\\
Online grid point $b_g=0$ with its own budget & $22\,250.205720$\\
Same grid point with half of the uniform rule's budget & $22\,250.506750$\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Count experiment.}
Use $T_p=\lfloor T/3\rfloor$, $\delta_p=\delta/2$, $n=\lfloor T_p/(4S_8)\rfloor$ and, when $n\ge3$, $u=\log n$. Here $\gamma=2^{-16}$, $R=2^{19}$ and $c_*=\lceil\log_4(8R/\gamma)\rceil=19$ exactly. Let $S_j=(1-2^{-1/j})^{-1}$ and
\[
 b=\frac1{1000S_8},\quad t=\frac{1250}{A},\quad
 C_2=S_4\,4500^3\,2^{27}t^2,\quad K=\frac{512(c_*+1)}{b}.
\]
Then \eqref{eq:M8} says $\max(1,C_2r/u^3)\le u/K$, or equivalently
\[
          u\ge\max\{K,(KC_2r)^{1/4}\}.
\]
The two entries are approximately $123\,379\,504.199852$ and $7\,545\,614.992147$. At $n=10^{46}$ the left side of \eqref{eq:M8} is about $2.21\cdot10^{13}$ and its right side about $8.58\cdot10^{-7}$, below even the minimum $m=1$.

The first restriction comes from the factor $256$ in the degree requirement $D_j\ge256d_j$, a factor two for rounding, and the choice $b=1/(1000S_8)$ that keeps $\prod_j|G_j|\le n^{.006}$. In general $8R_{\rm wt}/\gamma=2^{20}M/\eps^2$. Even with $m=1$, $\log n\ge512(c_*+1)/b$ implies
\[
                   n\ge(2^{20}M/\eps^2)^{512/(b\log4)} .
\]
The exponent is about $4.45\cdot10^6$. This concerns the sufficient degree test. A separate restriction comes from the stated range of \eqref{eq:M5}. For the displayed choice of $C_A$, having both $r\ge C_A\ell^3$ and $r<\ell^4$ forces $\ell>C_A$ and $H\ge2r>2C_A^4$. At $A=4000$ this last threshold exceeds $8.62\cdot10^{104}$. Neither calculation is a necessary condition for a statistical improvement.

For \eqref{eq:M12}, put $a_0=64b^2 S_8$. The log ratio of the variance bound to its threshold is
\[
 f(u)=\log\frac{2M^2C_0}{\delta_p\gamma^2}
             -.978u+\log(1+a_0u^2),\qquad C_0=\frac{4R^2e^{45}}{(\pi(4/9)t)^2}.
\]
It decreases strictly since $2a_0 u/(1+a_0u^2)\le\sqrt{a_0}<.978$. Bisection gives the second row of the table. At $u=K$ one has $f(K)/\log 10\approx-52\,404\,155.47$. The overflow bound suffices already at $n=1000$. Therefore the first budget satisfying both tests is
\[
 T_{\rm pre}=3\left\lceil4 S_8\lceil e^K\rceil\right\rceil.
\]
The error from using $K/\log 10+\log_{10}(12S_8)$ for its logarithm is at most $(1+1/(4S_8))e^{-K}/\log 10$. Condition \eqref{eq:M11} is a sufficient condition for acceptance in the proof. It is never a public check.

\paragraph{Localized stages and grid.}
For the localized procedure, $J=12$, $\xi_s=2^{s-17}$ and $K_s=\lceil10^{34}(24-s)\log2\rceil$. Put $D=\sum_{s=0}^{12}K_s2^s$. The first floor requires $\lfloor\lfloor T/3\rfloor/D\rfloor\ge\lceil10^8\sqrt{4.5}\rceil$. This implies every other floor, so $T_{\rm pre}=3D\lceil10^8\sqrt{4.5}\rceil$. For $b_g=0$ in \app{ap:frequency5x2}, $b_+=1/2$, $t_g=5/16$ and $\rho_g^{-1}=800$. The point's own real threshold is $10^{11}e^{51200}(3/2)\log(256)\cdot256$. Affordability alone gives no assurance that the proposed domination holds. The validity requirement and use of a reserved budget are exactly those in \app{ap:frequency5x2}. The script \script{additional/activation.py} checks these calculations at two decimal precisions. The script \script{validation/scales.py} computes the size of the sufficient constants.

\paragraph{Which procedure runs?}
For these parameters the combined rule in \app{ap:upper6} never runs a grid learner, for any integer $T$. To see this, $z\le(H-1)\eta=3$ at every retained endpoint in \app{ap:local3}, so each comparison uses $4f$. With $\beta=4$, $n_x\ge1$ and $\alpha\le B_0$, \eqref{eq:7}--\eqref{eq:8} give, on every path,
\[
 B_{ah}\le16\sum_{j=0}^{6}4\cdot5^j=16(5^7-1),\qquad
 V(4)\le W_0/n,\qquad W_0=(7B_0)^2\,16(5^7-1).
\]
Put $q=2^{12}W_0$. If $n_0\ge q$, then $n_s\ge2^sq\ge4^sW_0$ for $0\le s\le12$. This meets all public floors and gives $V(4)\le R_s^2$ in every block. The charge vanishes for every pair, so \eqref{eq:L8} passes at every reached stage. The rule returns an index even if the retained set is empty. The accuracy of that index remains a probabilistic statement.

Even after a count attempt, localization receives $T_c\ge\lfloor2T/9\rfloor$ and $\delta_c\ge\delta/4$. Thus $\sum_s 2^sK_s\le\mathcal D_1$ where
\[
 \mathcal D_1=\sum_{s=0}^{12}2^s\left\lceil10^{34}(25-s)\log2\right\rceil,
 \qquad T_1=\left\lceil9\mathcal D_1q/2\right\rceil<10^{62}.
\]
For $T\ge T_1$ this ensures $n_0\ge q$ whenever the localized rule is reached. For $T<T_1$ no grid learner is affordable even with all $T$ episodes. Indeed $b_+\ge1/2$ fixes $t_g=5/16$ and both arguments of the minimum in $\rho_g^{-1}$ are nondecreasing in $b_+$. Hence $\rho_g^{-1}\ge800$, so each grid threshold exceeds $e^{51200}>2^{51200}>10^{15360}$. The two cases exhaust all budgets. See \script{validation/routing.py}.

\outlineentry{2}{F.4. Checks of the Nonconstant Analytic Factors}{subsection.F.4}
\subsection{Checks of the Nonconstant Analytic Factors}\label{ap:arcs}

To test the branch switch, take $A=4000$, $\eta=1/2$ and $x=1/1024$. For the first $H-1$ coordinates use $P=((1+x)/2,(1-x)/2)$, $Q$ with the probabilities interchanged, and teacher $P$. At the last row use $P=(1,0)$, $Q=(0,1)$ and $U=((1-e)^2,1-(1-e)^2)$ for $e\in\{0,2/3-10^{-5},2/3,2/3+10^{-5},1\}$. The first crossing is the last row and $s=1+(H-1)x^2$. \tbl{tab:arcs} lists the three sets of endpoints.

\begin{table}[!htb]
\caption{Fixed endpoints used to test the switch of analytic factors. Each horizon is checked at all five teacher rows.}
\label{tab:arcs}
\centering
\begin{tabular}{@{}lll@{}}
\toprule
Endpoint & Values of $H$ & Count argument $z$\\
\midrule
Localized & $576,\ 578,\ 8192$ & $(H-1)/2$\\
Uniform & $1310,\ 1312,\ 8192$ & $(H-1)/2$\\
Count-weighted & $2490,\ 2492,\ 8192$ & $H(1+1/19)/4$\\
\bottomrule
\end{tabular}
\end{table}

For the first two rows use one observation at each strict ancestor. For the last row use $m=1,c_*=19$ and 19 observations at each coordinate in the first half, one in the second half. For each construction the smallest horizon stays on the constant branch. At the other two horizons the final coordinate is nonconstant. We decide the branch by an exact rational comparison of cubes.

Let $C$ be the real candidate average of the two center products and $U_0$ the teacher's mean product at the center. The complementary arc has weight modulus $1/1024$. Each product has modulus at most one. The mean-value identity and the triangle inequality therefore give
\[
 \left|E_UF-\frac{\Im U_0}{ct}\right|\le\frac2{1024ct},
 \qquad
 (E_U F^2)^{1/2}\le
       \frac{\sqrt{1-2C\Re U_0+C^2}+2/1024}{ct}.
\]
The script \script{additional/arc\_enclosures.py} rounds outward on a $10^{-48}$ grid. It uses integer square roots and degree-38 Taylor polynomials with remainder $2|y|^{39}/39!$ for real exponential and trigonometric evaluations at $|y|<1/2$. Of 45 cases, 30 exercise a nonconstant factor. The minimum lower bounds on the mean and second-moment margins are $.419051$ and $61.772441$, respectively. The script also checks the absolute mean inequality of \eqref{eq:L2}. It uses the center identity and bounds the complementary integral. A separate diagnostic in \script{validation/local.py} integrates on a truncated complementary arc with two mesh resolutions. These calculations test individual inequalities. Neither runs the learner at the asymptotic budgets.

%% file: app-jointbounds.tex
\outlineentry{1}{G. Bounds When the Accuracy, Confidence and Class Size Vary}{appendix.G}
\section{Bounds When the Accuracy, Confidence and Class Size Vary}\label{ap:jointbounds}
This proof uses the frozen-table method of \app{ap:frequency6} and the upper bound in \thm{th:local}.

Let $T_N^*$ be the least sufficient episode budget for the original interaction model over all classes of $M\ge2$ candidates of pairwise width at most the integer $N\ge1$. Do not impose a bound on noise domination. Take $0<\epsilon\le1/256$, $0<\delta\le1/4$, $A\ge4000$ for upper bounds and $A\ge1$ for lower bounds. Write
\[
 \mathcal B=\log(M/\delta),\quad R_0=1/\epsilon+r/\epsilon^2,\quad
 r=\eta H,\qquad \tau=(r/A^2)^{1/3}.
\]
All constants are universal. The lower bounds apply even with arbitrary exploration, access to each current label before choosing the action, knowledge of the environment and arbitrary output laws. Independent resets and one label per visited history remain essential.

\textbf{Joint bounds.} We have $T_N^*\ge c\mathcal B R_0$ for every $N\ge1$. Moreover for $r>0$ take any $128\epsilon\le d\le1$ and integer $K\le N$. Set
\[
 L=2^{24}A,\quad m=\big\lceil\log(e+K d^2/(A^2\mathcal B))\big\rceil .
\]
Whenever $K\ge2^{20}A^2\mathcal B/d^2$ and $Lm^2\le H/2$,
\begin{resultline}{C1}
 T_N^* \ \ge\ c\, \frac{K d}{\epsilon}\,
             \frac{m}{\exp(64 L^2m^4/r)-1}
 \ \ge\ c'\frac{K d r}{\epsilon A^2m^3}
                    \exp(-64 L^2m^4/r).
\end{resultline}
The earlier two-candidate bound \eqref{eq:3} under \eqref{eq:2} needs no size restriction on $N$. In \eqref{eq:C1} making $K$ smaller than the allowed width can improve the bound.

For the common range $A\ge4000$, including $r=0$, the \emph{logarithm of the budget} satisfies
\begin{resultline}{C2}
 \log(eT_N^*)\ \asymp\
 \log(e\mathcal B R_0)+
 \min\{\log(1+N/A^2),\tau\}.
\end{resultline}
This comparison is on a logarithmic scale. More informatively,
\begin{resultline}{C3}
 \begin{aligned}
 T_N^* &\ge c\mathcal B R_0\,
 \exp\!\left(c\min\{\log(1+N\epsilon^2/(A^2\mathcal B)),\tau\}\right),\\
 T_N^* &\le C\mathcal B R_0\,
 \min\!\left\{1+\frac{N\epsilon}{A^2\log^3(e+N/A^2)},\
              \exp(C\tau)\right\}.
 \end{aligned}
\end{resultline}
In particular, the full unrestricted dependence $\mathcal B R_0\exp(\Theta(\tau))$ already occurs for $N\ge A^2\mathcal B\epsilon^{-2}\exp(C\tau)$ as $\tau$ grows. With fixed $A,\epsilon,\delta,M$, a sequence of widths and noise levels allows polynomial episode complexity in $H$ exactly when
$\min(\log(1+N),r^{1/3})=O(\log(eH))$.
This criterion permits different terms of the minimum to be small on different subsequences.

\outlineentry{2}{G.1. Coding and Testing}{subsection.G.1}
\subsection{Coding and Testing}\label{ap:jointbounds1}

For length $D\ge64\log M$ take a binary code of $M$ words containing zero with relative Hamming distance at least $1/4$. Independent fair words after the first fixed word suffice by a union bound and Hoeffding's inequality since each pair's violation probability is at most $\exp(-D/8)$.

Suppose a decoder has error at most $p\le(5/4)\delta$ per word. Write $P^i$ for the full law of the record under word $i$, including learner randomness and output. With the uniform prior the mutual information is at most the maximum of $\operatorname{KL}(P^i\Vert R)$ for any common reference $R$, by averaging KL and subtracting the mixture's KL to $R$. Fano's inequality gives a lower bound $(1-p)\log M-\log 2\ge(3/16)\log M$ for $M\ge4$, by bounding the conditional entropy with the error indicator and allowing all $M$ possibilities on error. If the reference is one of the hypotheses, the KL from any other to that hypothesis is at least
\[
 (1-2p)\log((1-p)/p)\ \ge\ \tfrac1{10}\log(1/\delta).
\]
Apply binary data processing on the event of decoding the other word and use $1-2p\ge3/8$, $(1-p)/p\ge(11/20)/\delta$ and $\delta\le1/4$. With a reference hypothesis the required maximum KL is thus at least $\mathcal B/40$ for all $M$, including $2,3$ by the binary part alone.

\outlineentry{2}{G.2. Width One Pays the Full Base Cost}{subsection.G.2}
\subsection{Width One Pays the Full Base Cost}\label{ap:jointbounds2}

The binary construction of \app{ap:frequency6} gives $cR_0\log(1/\delta)$. To use it for larger $M$, make both extreme candidates choose zero after the first nonzero and add distinct policies interpolating the two action probabilities along the all-zero history, also choosing zero off it. The teachers are the two extremes. The distance of the extremes and the width are unchanged. For any explorer, pre-generating all labels for the all-zero history still simulates the record, adding common labels after leaving that history. Thus the same binary argument applies.

For the $\log M$ term take a one-state system and $D=\lceil64\log M\rceil$. Actions are zero and $2D$ symbols $(j,b)$ with $1\le j\le D$, $b=0,1$. On the all-zero history candidate $i$ puts mass $1-u$ at zero and $u/D$ on each $(j,c_{ij})$ of its codeword, where $u=64\epsilon/H\le1/4$. Off that history all candidates and teachers choose zero. Replacement is uniform on the $2D$ symbols. The teacher is exactly one candidate. At each depth only the all-zero prefix can belong to a pair's disagreement set.

The clean laws are separated by at least
$\tfrac14[1-(1-u)^H]\ge14\epsilon$
because the time of the first rare symbol has the same distribution for each candidate and at least a quarter of the symbols then differ. Use $1-e^{-x}\ge x-x^2/2$ with $64\epsilon\le1/4$. Successful estimation decodes the candidate by nearest root distance. All data can be generated from $TH$ independent labels for all-zero prefixes plus common randomization. In the reference, the clean rare mass $u$ is equally split on both symbols at every coordinate. The observed per-label KL to this reference is at most $u\log 2$ by data processing. When $\eta>0$ it is also at most
\[
 (1-\eta)^2u^2/[(1-\eta)u+\eta]\le u^2/\eta
\]
by chi-square divergence. Fano and the binary term together give the base cost, using the maximum of two lower bounds. The problem imposes no alphabet size restriction.

\outlineentry{2}{G.3. Finite Keys and All Occupancy Tails}{subsection.G.3}
\subsection{Finite Keys and All Occupancy Tails}\label{ap:jointbounds3}

Use $K$ bits for the code and activate an episode with probability $\omega=128\epsilon/d\le1$. The initial state then reveals a uniform key. All later states are constant. On active key $k$ the word-$i$ candidate takes Bernoulli actions with parameter $c_{ik}d/H$ on every history of the key. On inactive episodes all candidates and teachers choose zero. Use fair binary replacement. For a pair with different bits only the all-zero history is shared at that key and depth. At equal bits all rows agree. The width is at most $K$ even though a student can support exponentially many complete histories. The trajectories have distance at least
\[
 \frac{\omega}4(1-e^{-d/2})\ge12\epsilon ,
\]
by $1-e^{-d/2}\ge3d/8$ on $[0,1]$.

Take the interpolation priors of \app{ap:frequency6} on $\{0,d,L,4L,\ldots,Lm^2\}$. In place of the absolute coefficient on $Lj^2$ there we have
\[
       \frac{2d(m!)^2}{(Lj^2-d)(m-j)!(m+j)!}\le\frac{4d}{Lj^2}.
\]
This follows by rescaling $x$ by $d$. The two normalized laws $\mu_0,\mu_1$ match moments through degree $m$ and have mass at most $8d/L$ off their respective main nodes $0,d$. Draw $x_k\sim\mu_{c_{ik}}$ independently \emph{once per key}. The teacher uses parameter $x_k/H$ at every history of that key, including those that either student cannot reach.

If $J_i$ counts the nonmain keys then $L_i\le\omega J_i/K$. The event $L_i>\epsilon/(64A)$ requires $J_i>Kd/(8192A)=u_0$. Independence and the mass bound give $E J_i\le u_0/256$. The elementary Chernoff estimate $\Pr(J_i>u_0)\le(e/256)^{u_0}$ follows by exponentiating the count and using $1+v\le e^v$. Here $u_0\ge128\mathcal B$ by the size assumption, so this probability is at most $\delta/4$. The guarantee on every fixed teacher, followed by the root-distance decoding argument of \app{ap:frequency6}, gives testing error at most $5\delta/4$ per word.

Conditional on the common key stream, key $k$ visited $s$ times yields the law
\[
 Q_{c_{ik},s}
 =\int\operatorname{Ber}(\eta/2+(1-\eta)x/H)^{\otimes Hs}\,d\mu_{c_{ik}}(x).
\]
The whole interactive record is a common kernel of the key stream and these conditionally independent columns. Actions and future selection decisions therefore cannot increase KL. Against the all-zero codeword the maximum record KL is at most
$K E\operatorname{KL}(Q_{1,S}\Vert Q_{0,S})$ for $S\sim\operatorname{Bin}(T,\omega/K)$. As in \eqref{eq:21} we need only the one-key marginal. The orthogonal expansion of \app{ap:frequency6} uses the moment bound $(9d/L)a_W^j$ for $j\ge1$, $W=Lm^2$. Keeping the full binomial moment bound gives
\begin{resultline}{C4}
 \max_i\operatorname{KL}(P^i\Vert P^0)
 \le \frac{162K d^2}{L^2}16^{-m-1}
 \exp\left\{\frac{T\omega}{K}
      \left(\exp(64L^2m^4/r)-1\right)\right\}.
\end{resultline}
This bound includes exceptional high occupancies. If the outer exponential's argument is at most $m/32$, the bound is below $\mathcal B/40$, by $K d^2/(A^2\mathcal B)\le e^m$ and $L^2=2^{48}A^2$. This contradicts \app{ap:jointbounds1}. Rearranging proves \eqref{eq:C1}, since $\exp(x)-1\le x\exp x$.

\outlineentry{2}{G.4. Uniform Logarithmic Budget}{subsection.G.4}
\subsection{Uniform Logarithmic Budget}\label{ap:jointbounds4}

\paragraph{Upper bound with unrestricted replacement.}
We give two analyses of the same localized rule. The width-dependent term in \eqref{eq:C3} follows from \eqref{eq:L1} since $r/\epsilon\le\epsilon R_0$. For the exponential term, consider a block at scale $R$ in \app{ap:local3}, conditional on the past at block entry. Assume only that the active diameter is at most $9R$. Retain the first deletion. Write $V_{\rm all}$ for \eqref{eq:8} with no second deletion, equivalently with analysis cutoff $d=\max(4,r)$ since $z_{ah}\le r$. If $V_{\rm all}\le R^2$, the largest available cutoff keeps all these endpoints.

For a fixed active pair let $W_a=\sum_h\alpha_{ah}$ on the retained tree. By \eqref{eq:4} with $f=1$ as used in \app{ap:local2}, $\E W_a^2\le4B_0\sum_{x\in G_{ij}}k_x\le4B_0$. Apply the pointwise bound \eqref{eq:L3} before averaging over paths. This order allows all counts to depend on the entire block. It gives
\[
 \E V_{\rm all}\le \frac{C r e^{C\tau}}{n^2}\sum_{a=1}^n\E W_a^2
                  \le \frac{4B_0 C r e^{C\tau}}{n}.
\]
The charge is at most $U_{ij}^{\rm all}\ind_{\{V_{\rm all}>R^2\}}$. The first estimate in \eqref{eq:L6} requires no active optimizer. Cauchy--Schwarz and Markov's inequality therefore give
\[
 \E U_{ij}\le 10R\,\Pr(V_{\rm all}>R^2)^{1/2}
             \le 10\sqrt{\E V_{\rm all}}\le\gamma R
 \quad\text{if}\quad n\ge C'\big[R^{-1}+r e^{C\tau}R^{-2}\big].
\]
Here $\gamma=10^{-4}$. The constant absorbs the block floor since $\sqrt{1+r}\le 1+r/R$. This replaces the sufficient condition in \eqref{eq:L7}. The observable cutoff, update and acceptance test are unchanged.

As in \app{ap:local6}, multiply the block requirement by $R_s$ and use $R_J>\epsilon/32$ at the finest scale. A sufficient component budget is
\[
 T_c\ge C''\log(M/\delta_c)
      \left[\epsilon^{-1}+r e^{C\tau}\epsilon^{-2}\right].
\]
The right side is $O(\log(M/\delta_c)R_0e^{C\tau})$. The clean argument in \app{ap:local6} covers $r=0$. The allocations of \app{ap:upper6} and \app{ap:local7} cost only constant factors. Taking the smaller of the two sufficient budgets proves the upper bound in \eqref{eq:C3} without comparing unknown widths or assuming a noise domination bound. The additional adaptation to domination in \app{ap:frequency5x2} uses the cited online guarantee.

\paragraph{Lower bound.}
Take $d=128\epsilon$. Put
\[
 z=\min\{\log(1+Nd^2/(A^2\mathcal B)),\tau\},\qquad u=c_0z,
\]
where $0<c_0\le1/2$ is a sufficiently small universal constant. When $u$ is bounded by a sufficiently large absolute constant the width-one result suffices. Otherwise put $K=\lfloor A^2\mathcal B e^u/d^2\rfloor$. Then $2^{20}A^2\mathcal B/d^2\le K\le N$ and $u\le m\le2u$ for large $u$ (the addition of $e$ inside the logarithm covers the floor). Moreover
\[
 64L^2m^4/r\le 1024\cdot 2^{48}\,c_0^3 u\le u/4
\]
by choosing $c_0$ small enough. The horizon condition $Lm^2\le H/2$ follows from $H\ge2r$, $r\ge A^2(u/c_0)^3$ and large $u$. The second inequality in \eqref{eq:C1} gives a lower bound $c\mathcal B r\exp(3u/4)/(\epsilon d\,u^3)$, which dominates $c'\mathcal B R_0\exp(u/2)$ in this range. Decreasing the absolute constants gives \eqref{eq:C3}. These statements use only a width upper bound, so choosing a smaller hard family is legitimate.

Finally
\[
 \log(1+N/A^2)
 \le\log(1+N\epsilon^2/(A^2\mathcal B))+\log(\mathcal B/\epsilon^2).
\]
The second term is at most $2\log(\mathcal B R_0)$ and taking the minimum with $\tau$ costs at most that additive term. Taking logarithms in \eqref{eq:C3} proves \eqref{eq:C2}, with bounded small ranges covered by $T_N^*\ge1$. In particular, \eqref{eq:C2} does not close the ratio between upper and lower episode counts in every crossover regime. Even in the polynomial-width range the present proof leaves a multiplicative confidence and candidate-count gap on the width term when they vary.

%% file: app-proxy.tex
\outlineentry{1}{H. Side Information About Visit Probabilities}{appendix.H}
\section{Side Information About Visit Probabilities}\label{ap:proxy}
The learner in \thm{th:width} receives no visitation probabilities. Here the added information describes the students and environment only. In both experiments the teacher table is unknown, one label is returned per visited history, and neither targeted resets nor teacher continuations are allowed.

Let $p(x)=M^{-1}\sum_iP_i(x)$ be the probability of a pre-action history when the student is drawn uniformly once per episode. The learner is given a bound $G$ before interaction. At each visited history $x$ it also sees an entry $\widehat p(x)$ of a fixed table satisfying
\begin{resultline}{K1}
 \widehat p(x)/G\le p(x)\le G\widehat p(x),
                  \qquad 1\le G<\infty.
\end{resultline}
These numbers need not sum to one. Equivalently use $u(x)=\min(1,G\widehat p(x))$ with $p(x)\le u(x)\le G^2p(x)$. They are fixed before data collection. The guarantee is uniform over these tables and the constants are uniform in $G$. The rule may use the supplied $G$ in \app{ap:proxy2}. Adaptation to an unknown bound remains open. Write $T_{N,G}^*$ for the minimax episode budget with this information and the original single-index goal. Use $G=\infty$ for the original model. Exact knowledge of the environment suffices for $G=1$.

\textbf{Proxy bound.} Fix the four parameters of \thm{th:width}. For $N\ge1$ write
\[
 \ell=\log(eN),\quad v=r/\ell^3,\quad F=Nv\min(1,v/\ell),\quad
 x=\ell/(Gv).
\]
For $v\ge C_A$ there are positive constants $c,C$ depending only on the four fixed parameters such that, simultaneously for all $G$,
\begin{resultline}{K2}
 c F e^{-C x}\ \le\ T_{N,G}^*\ \le\ C F e^{-c x}.
\end{resultline}
In particular
\begin{resultline}{K3}
 \log\!\left(e\,T_{N,\infty}^*/T_{N,G}^*\right)
                   \asymp 1+\ell^4/(G r).
\end{resultline}
The upper bound does not require the width. The converse permits the entire proxy table in advance, arbitrary exploration and output, and the exact environment at $G=1$. The constants inside the exponent are not identified. Equation \eqref{eq:K3} follows from \eqref{eq:K2}, \thm{th:width} and the option to ignore extra information. At $G=1$ the gain is unbounded in the intermediate range $\ell^3\ll r\ll\ell^4$. A sufficiently coarse envelope, $G\gtrsim\ell^4/r$, gives at most a constant-factor minimax improvement.

\outlineentry{2}{H.1. A Count Polynomial on an Interval}{subsection.H.1}
\subsection{A Count Polynomial on an Interval}\label{ap:proxy1}

Let $d\ge1$ be an integer, $B>0$, $t\ge2$, $s=\sqrt t$, and put $h=\lceil 2s\rceil$. For a Poisson random variable $K$ of mean $\lambda$ we need a signed statistic $g(K)$ satisfying
\begin{resultline}{K4}
 \begin{split}
 &g(k)=0\ (k<d),\qquad g(k)=1\ (k>D),\qquad D\le13ds,\\
 &0\le E g(K)\le1\quad(0\le\lambda\le B),\qquad
       E g(K)\ge1-4^{-d}\quad(B/t\le\lambda\le B),\\
 &\log\max(1,\|g\|_\infty)\le D[6+\log_+(D/B)].
\end{split}
\end{resultline}
Here $\log_+(z)=\max(0,\log z)$. Importantly the first mean bound extends below the target interval. With $T_h$ the Chebyshev polynomial, define
\[
 R(y)=\left[\frac{T_h((t+1-2ty/B)/(t-1))}
                         {T_h((t+1)/(t-1))}\right]^2,\qquad
 P(y)=\sum_{j=d}^{2d}\binom{2d}{j}(1-R(y))^j R(y)^{2d-j}.
\]
We have $R(0)=1$, $0\le R\le1$ on $[0,B]$, and $R\le1/16$ on $[B/t,B]$. Indeed the denominator before squaring equals
$\cosh(2h\,\operatorname{artanh}(1/s))\ge\cosh4>4$.
Thus $P$ vanishes at zero to order at least $d$, lies in $[0,1]$ throughout $[0,B]$ and has $1-P\le 4^d16^{-d}=4^{-d}$ on the target interval, by summing the binomial complement. Put
\[
 A(y)=(1-P(y))\sum_{a=0}^{d-1}y^a/a!,\quad
 g(k)=1-k![y^k]A(y),\quad D=4dh+d-1 .
\]
Then $Eg(K)=1-e^{-\lambda}A(\lambda)$, giving both mean bounds and both plateaus. The polynomial $1-P(Bz)$ has absolute value at most one on $[0,1]$, so each monomial coefficient is bounded by $2(D+1)7^D$ by the shifted Chebyshev argument of \eqref{eq:M7}. For $k\le D$, use $k!/a!\le D^{k-a}$ for $0\le a\le k$ in the coefficient convolution. This gives
$|g(k)|\le1+2(D+1)^2 7^D\max(1,D/B)^D$,
which implies the last bound of \eqref{eq:K4}.

\outlineentry{2}{H.2. Access Only on the Anchor Paths}{subsection.H.2}
\subsection{Access Only on the Anchor Paths}\label{ap:proxy2}

Reuse the independent anchors, Poisson groups, retained coordinates, endpoint tests, truncation at $R$, and confidence parameter $\delta_p$ of \app{ap:upper}. From here on $R=R_{\rm wt}$ is the path-weight cutoff of \app{ap:upper1}. Keep $n,L_n=\log n,m=\max(1,C_2 r/L_n^3),c_*,a,n_j,d_j,C_0$ as in Appendices~\ref{ap:upper1}--\ref{ap:upper3}. The set of additional groups is $\{j\ge0:m2^{-3j/4}\ge1\}$. Put
\begin{resultline}{K5}
 C_d=c_*+1,\quad K_0=10^4 C_d[1+\log(26 C_d)],\quad
 \beta=1/(1000K_0),\qquad \text{require}\quad mG\le\beta L_n.
\end{resultline}
Require $n\ge3$ and the prechecks below. No step needs \eqref{eq:M8}, \eqref{eq:M11}, or a known $N$.

For each nonempty additional segment with last history $x_j$ set
\[
 p_{0j}=\frac{m}{nG}e^{-\beta L_n/(mG)}2^{-9j/8},\qquad
 u=u(x_j).
\]
If $u<p_{0j}$ use an identically zero factor. Otherwise use \eqref{eq:K4} with
\[
 B=n_j u,\qquad t=\max(2,\min(G^2,u/p_{0j})),\qquad d=d_j.
\]
Use $g(K_j)$ in place of the factor in \app{ap:upper4}. All groups with too few visits give zero. The true Poisson mean is in $[0,B]$ for every retained anchor. If $p(x_j)\ge p_{0j}$ then $p(x_j)\ge\max(u/G^2,p_{0j})\ge u/t$, so the mean is at least $B/t$ and the factor's expected deficit is at most $4^{-d_j}$. This conclusion uses a fixed proxy, independent of the group counts. When $p(x_j)<p_{0j}$ the deficit is at most one by the full interval bound, including a skipped factor. Thus the missing-mass argument of \eqref{eq:M11}, with exactly the same $a$, applies when
\begin{resultline}{K6}
 n\ge a^{-1} N (m/G) e^{-\beta L_n/(mG)}.
\end{resultline}
Indeed the probability of a request below threshold is at most $2Np_{0j}2^j\le2a2^{-j/8}$ by the backward-segment count. The sum of the other deficits is bounded by $2\cdot4^{-c_*}$. Consequently $B_{\rm miss}\le\gamma$ under \eqref{eq:K6}.

\outlineentry{2}{H.3. Cost of Local Degrees and Shared Records}{subsection.H.3}
\subsection{Cost of Local Degrees and Shared Records}\label{ap:proxy3}

For a nonzero factor write $s=\sqrt t$. Then $s\le2G$, $u\ge p_{0j}s^2/2$ and $D_j\le13 C_d m2^{-3j/4}s$. Therefore
\[
 D_j/B\le26 C_d(G/s)e^{\beta L_n/(mG)}2^{j/2}.
\]
This is the reason for setting the lower endpoint separately at every observed history. Using the same largest interval for all histories would introduce an unnecessary factor involving $G$. Since $y\log_+(1/y)\le1$ and $s/G\le2$,
\[
 \sum_j D_j[6+\log_+(D_j/B_j)]
 \le K_0(mG+\beta L_n)\le .002 L_n .
\]
For clarity, bound each summand by
$13 C_dmG2^{-3j/4}[2(6+\log(26C_d)+\beta L_n/(mG)+j\log2/2)+1]$,
and use $\sum 2^{-3j/4}<3,\ \sum j2^{-3j/4}<4$. Skipped factors are deterministic. This proves the second-moment envelope $V=C_0n^{.022}$ of \app{ap:upper} also for this construction, even when some random factors are formally replaced by 1.

Within group $j$, the two anchors may have different polynomials and degrees. Their counts still involve disjoint or nested cylinders. In the latter case replace the ancestor's random factor by 1 in the covariance comparison. Its probability of changing is at most $(\bar D_j+1)/(n_jp)$ with
$\bar D_j=26 C_d mG2^{-3j/4}$, since \eqref{eq:K4} is exactly 1 above its degree. A skipped factor stays zero. The same collision estimate applies since $d_j$ is unchanged. The shared-record variance bound becomes
\[
 V\left[\frac1n+16\sum_j\frac{(\bar D_j+1)^2}{n_j}\right]
 \ \le\ \frac{C_0n^{.022}}{n}\left[1+32(28 C_d mG)^2\right].
\]
Here $\sum_{j\ge0}2^{-11j/8}<2$. Require the final expression at most $\delta_p\gamma^2/(2M^2)$ and the Poisson overflow precheck of \eqref{eq:M12}. Then \eqref{eq:M9}, \eqref{eq:M10} and \app{ap:upper6} give a valid certified index, and acceptance on the joint accuracy event if \eqref{eq:K6} holds. The method may first try this proxy-based component on $\lfloor T/3\rfloor$ episodes with confidence parameter $\delta/2$, falling back to the original no-proxy rule on the unused budget at $\delta/2$. If a precheck fails, use the latter rule at full budget and confidence. This preserves its original bounds.

For the rate in \eqref{eq:K2} it suffices to consider $x$ exceeding a sufficiently large fixed constant, since the fallback handles bounded $x$. Here $Gv/\ell=1/x$ is bounded by a sufficiently small fixed constant, and $F=Nv^2/\ell$. Use a budget at least
\[
                  C' N(v/G)\exp(-c' x).
\]
The constant $c'$ can be so small that $L_n\ge\ell/2$ for all large $N$, because $x\le\ell$ and $v/G\ge1/\ell$ here. Thus $m\le C'' v$, \eqref{eq:K5} holds by the choice of the lower cutoff on $x$, and the variance and overflow conditions follow for large $N$. The exponent $\beta L_n/(mG)$ is at least $\beta x/(2C'')$, giving \eqref{eq:K6} for $c'\le\beta/(2C'')$ and large $C'$. Larger budgets preserve these sufficient estimates. Finally $N(v/G)=Fx$ and $x e^{-c'x}\le C'''e^{-c'x/2}$. This proves the upper bound including the bounded ranges by changing constants.

\outlineentry{2}{H.4. A Public Table That Hides the Informative Counts}{subsection.H.4}
\subsection{A Public Table That Hides the Informative Counts}\label{ap:proxy4}

When $r\ge C'_A\ell^4$ for a sufficiently large fixed constant, \eqref{eq:3} of \app{ap:frequency} gives the desired lower bound even with full environment knowledge. In the rest of the proof $C_A\ell^3\le r\le C'_A\ell^4$. For fixed $M,A,\epsilon,\delta$ and all sufficiently large $N$, \eqref{eq:C1} with $K=N,d=1$ gives
$T_{N,G}^*\ge c N v\exp(-C\ell/v)$
even with the exact environment. The horizon condition there follows from $H\ge2r$. This suffices when $G$ is bounded by any fixed constant, upon changing the exponent constant. Bounded $N$ is covered by the width-one lower bound. As usual those constants may depend on the four fixed parameters.

For larger $G$ use the proof in \app{ap:lower}, retaining \emph{two different interpolation orders}. Keep its teacher order $m=\lceil4\ell\rceil$, $L=2^{24}A$, $\theta=1/(2^{30}A)$ and $k=\min(m,\lfloor r/(256L^2m^3)\rfloor)\ge1$. Choose
\[
 G_0=\sqrt{128/\theta},\quad G\ge G_0,\qquad
 h=\min(m,\lfloor Gk/G_0\rfloor),\quad
 B=(h/100)e^{-4\ell/h},\quad
 a=B(k/(4h))^2,\quad \lambda_0=\theta a.
\]
The case $G=\infty$ uses $h=m$. We have $k\le h\le m$. In \eqref{eq:M3} replace the \emph{intensity} order by $h$ and the degree by $2h-k-1$. The radius $B$ has changed, but $a/B$ is still $(k/(4h))^2$, so the same proof gives
\[
 \int\lambda^j\,d\sigma=0\quad(k<j\le2h),\qquad
 \int_{[a,B]}\lambda\,d|\sigma|\le\lambda_0(8\theta)^k.
\]
There is one degree-zero case. When $h=k=1$, use the single interpolation node $a$ for the constant polynomial and set
\[
 \sigma=\delta_{\lambda_0}-(\lambda_0/a)^2\delta_a .
\]
Its second moment vanishes, and its first absolute tail moment divided by $\lambda_0$ is $\theta\le8\theta$. This convention avoids evaluating the positive-degree Chebyshev node formula at degree zero.

Use the fixed teacher and intensity arrays of \eqref{eq:M4}. The teacher moment bound at counts $s\le k$ is unchanged. For $k<s\le h$ use the Taylor polynomial of degree $h$, giving total slice error at most
$e^B B^{h+1}/(h+1)!\le e^{-3h-4\ell}$.
For $s>h$, the Poisson upper tail is at most $(eB/h)^h\le e^{-3h-4\ell}$. Hence the entire marked Poisson observation has variation distance at most
$N(e^{-m}+2e^{-3h-4\ell})<.03$.

\textbf{Making \eqref{eq:K1} valid without revealing the hidden draw.} For each key give the same public upper value $u_0=\min(1,B/(N\lambda_0))$. For every history multiply $u_0$ by the known conditional uniform-mixture probability given its initial key. In particular these values include the exact probabilities of the student action strings given the key. Histories with zero conditional mass receive zero. If $G<\infty$, issue the resulting upper values divided by $G$ as the proxy table. This is the same deterministic table in every world. The event $\xi\le\tau_k$ in the proof of \eqref{eq:M1} implies $\Lambda\le2N\lambda_0$, hence
\[
 p_i=\lambda_i/\Lambda\le u_0,\qquad
 \frac{u_0}{p_i}\le\frac{2B}{\lambda_0}
   =\frac{32h^2}{\theta k^2}\le G^2.
\]
Thus the table satisfies \eqref{eq:K1} on the same good event already used for decoding. For bad draws one may extend the algorithm arbitrarily to invalid inputs. When testing, its error there is charged in full. There is no conditioning on validity in the product-distance calculation. The deterministic table is supplied to the learner even when arbitrary exploration is allowed. Conditional on fixed arrays, all key labels can still be supplied in order by the simulator in \app{ap:lower4}, and the decoder under uniform keys still works. The same argument works with the unknown transition after a public reset, using exact public values on the first step.

The Poisson transfer (including $N\lambda_0<64$) now gives
\[
       T_{N,G}^*\ge c_A N\frac{k^2}{h}\exp(-4\ell/h).
\]
In the range under consideration $k\asymp_A v$, using $v\le C'_A\ell$, $m\asymp\ell$ and the floor bound. Thus $k^2/h\ge k^2/m\gtrsim_A v\min(1,v/\ell)$ and $\ell/h\lesssim_A 1+\ell/(Gv)$. This proves the lower bound. For $M>2$ use the padding of \app{ap:upper}. The public conditional student mixture then uses the actual multiplicities, which are identical in both hypotheses.

\outlineentry{2}{H.5. Interpretation}{subsection.H.5}
\subsection{Interpretation}\label{ap:proxy5}

The extra information is fixed precision about visit probabilities under the \emph{student mixture}. It does not involve the teacher probabilities. Access to candidates and observed states alone generally supplies ratios of candidate reach probabilities, without their common environmental factor. In particular, exact actions of the candidates on every history do not supply \eqref{eq:K1}. The original theorem uses no such table. The lower construction also illustrates why small total variation error in a visitation law alone does not justify weighting rare high-count observations as if that law were known exactly.

%% file: app-finite.tex
\outlineentry{1}{I. What Pooling Changes at a Fixed Budget}{appendix.I}
\section{What Pooling Changes at a Fixed Budget}\label{ap:finite}
This analysis was designed \emph{after} the held-out experiment and is separate from it. It uses the already frozen rule and thresholds, without fitting to this example. The calculations are exact rational comparisons (\texttt{verify/finite.py}) with decimal summaries (\texttt{verify/finite.json}).

\outlineentry{2}{I.1. A Uniform Guarantee in 200 Episodes}{subsection.I.1}
\subsection{A Uniform Guarantee in 200 Episodes}\label{ap:finite1}

Take $T=200,H=7,M=2,\eta=1/2,\nu=\delta_1$. Both students are zero after the first one. On an all-zero prefix student 0 plays zero. Student 1 plays one with probability $10^{-4}$ on the first six steps and $1-10^{-4}$ on the last. There is one state at each level. A second environment additionally draws an independent uniform initial key from $2^{52}$ choices on each reset. Both students ignore it. The teacher may depend on the entire history, including any such key. Fix the rule's inputs at $A=4000,\epsilon=1/256,\delta=1/8$.

\begin{itemize}
\item[$\bullet$] \emph{With just one initial state} the rule returns an index with $L_{\hat i}\le12D_*$ with probability at least $.884$, for every fixed teacher.
\item[$\bullet$] \emph{With the extra keys}, take the teacher to be student 0. The very same rule fails $L_{\hat i}\le A D_*+\epsilon$ with probability greater than $.208$. The unpooled single-record comparison fails with at least that probability even with one state.
\item[$\bullet$] \emph{The forward Brier baseline} on the same uniform records satisfies $L_{\hat i}\le12D_*$ with failure probability below $.00015$ in both environments, for every teacher.
\end{itemize}

Thus repeated histories can change the finite outcome for this rule. This example provides no information-theoretic necessity for repetition on this particular pair and no superiority over forward losses. The two environments have the same candidate risks when the teacher ignores the key. All costs are 1,400 teacher labels per method.

\textbf{Which component runs?} The precheck \eqref{eq:M8}, the localized block floor and the grid budget in \app{ap:frequency5} all fail. With $\alpha_0=\delta/2$, the least odd number at least $16\log(8M^2/\alpha_0)$ is 101. Since $200<202$ the rule uses one uniform block. Every $z\le3$, so there is no count-based trimming and only the direct test is evaluated. The proof yields the factor 12 while the algorithm receives $A=4000$.

\textbf{Exact score.} Let $v=1-10^{-4}$, and $b_h$ be student 1's probability of $h$ initial zeros, so $b_0=1$, $b_h=v^h$ for $h\le6$ and $b_7=10^{-4}v^6$. Only all-zero histories have positive comparison weight. With one initial state let $n_h$ count students reaching step $h$ on that branch and $K_h$ count observed zero labels there. Write $X_h=2K_h/n_h$ when $n_h>0$. Conditional on all student paths the counts $K_h$ are independent binomials with parameters $n_h,a_h/2$, where $a_h$ is the clean teacher's probability of zero at that history. Write $\mu=\prod_h a_h$ for the clean probability of seven zeros. For $k_h=b_{h-1}-b_h$ when $h<7$ and $k_7=b_6$, the score favoring student 0, divided by four, is
\begin{resultline}{F1}
 \sum_{h:n_h>0}W_h\left(\frac{2}{1+\sqrt{b_h}}\prod_{\ell=1}^h X_\ell-1\right),
 \qquad W_h=\frac{n_h}{T}\frac{2k_h}{1+b_{h-1}}.
\end{resultline}
Indeed, on this prefix all candidate rows differ. Student 1 has positive product on every label string, while student 0 supports only the zero string. Multilinearity with row sum one gives \eqref{eq:F1}.

In either environment $\Pr(n_7<196)\le\binom{200}{5}[(1-v^6)/2]^5<6.2\cdot10^{-9}$, where counts and weights are summed over keys, with each label frequency computed within its own key. Otherwise $W_7>.979$, and $\sum_{h<7}W_h<.0012$. Each bracket before the last lies between $-1$ and $127$. Thus for one initial state an error against student 0 requires $\prod X_h\le .507$, while an error against student 1 requires $\prod X_h\ge .42$. These are conservative thresholds including ties.

\textbf{Near student 0.} If $D_*\ge1/12$ the guarantee is automatic. If $L_0=D_*<1/12$, then $\mu>(11/12)^2=:m_0$ and every $p_h=a_h/2\ge p_0=m_0/2$. Work conditionally on the paths with $n_h\ge196$. The chance of any zero count $K_h$ is at most $7(1-p_0)^{196}$. On all positive counts $K_h/(n_hp_h)\ge1/100$. Use the convex function $\phi(z)=z^{-9}$ above $1/100$ and the tangent extension below that point. For each $h$,
\[
 E\phi(K_h/(n_hp_h))
 \le C_9:=\sum_{j=0}^{196}\binom{196}j p_0^j(1-p_0)^{196-j}
                  \phi(j/(196p_0)).
\]
Reducing the count to 196 increases a convex expectation by conditioning on a uniformly chosen subset of draws and applying Jensen. More precisely the full average is the conditional mean of the subset average given all draws. Thinning each Bernoulli success from $p_h$ to $p_0$ independently likewise preserves the conditional mean of the normalized count. Hence by independence and Markov the error probability is at most
\[
 6.2\cdot10^{-9}+7(1-p_0)^{196}+(.507/m_0)^9 C_9^7<.116 .
\]

\textbf{Near student 1.} If $L_1=D_*<1/12$, projecting to the event of seven zeros gives $\sqrt\mu\le\sqrt{b_7}+\sqrt{2L_1}\le.01+1/\sqrt6$, hence $\mu<.176$. With $n=196$ and $B\sim\operatorname{Bin}(n,z/2)$ put $f(z)=E(2B/n)^3$. This is a polynomial with nonnegative coefficients by the factorial-moment expansion. Therefore $f(x)f(y)\le f(xy)f(1)$ on $[0,1]^2$, by nonnegative covariance of $x^J,y^J$ for degree $J$ drawn proportionally to those coefficients. As before decreasing the count to 196 increases this convex moment. Iterating the polynomial inequality bounds the error by
\[
 6.2\cdot10^{-9}+ f(.176) f(1)^6/.42^3 <.094.
\]

\textbf{No pooling.} When the teacher is student 0, no episode has seven zero labels with probability $(127/128)^{200}$. In the keyed environment the probability of any repeated key is at most $\binom{200}{2}2^{-52}$. Except for this and the exceptional low count, every reached terminal bracket is $-1$ on that event and the earlier terms cannot offset it. This argument also works without keys for unpooled estimates. Failure is genuine since $D_*=0$ and $D_{01}=1-\sqrt{b_7}\ge .99$. Subtraction gives the claimed lower bound.

\textbf{Strong baseline.} The Brier rule minimizes summed squared errors of the predicted noisy probabilities of one. Only the all-zero student prefixes matter. Conditional on the indicators of reaching the last such prefix, the observed terminal labels there are independent with a common mean, even for a keyed teacher. Indeed the two student policies ignore the independent fresh key, the indicator depends only on independent student randomization, and the teacher table is fixed. The first six steps perturb the threshold for the terminal sample mean from $.749975$ by at most
$1200(.00005)(1.00005)/(2\cdot196\cdot.49995)$.
Thus the comparison threshold is in $[.749,.751]$ except at the low-count event.

If $L_0<1/12$, the clean probability of a nonzero trajectory is at most $2L_0$, by contraction to this event. It dominates the average teacher probability of one at the final all-zero prefix over keys, since $1-\prod a_h\ge1-a_7$. Thus the mean noisy probability of one is at most $1/2+1/12$. If $L_1<1/12$, the probability of the trajectory $0^61$ (ignoring keys) is at least $1-(\sqrt{1-v^7}+1/\sqrt6)^2>1-.436^2$ by projecting to its complement. It lower bounds the average teacher probability of one at the final all-zero prefix. Hence the noisy probability is at least $1-.436^2/2$. In both cases a wrong decision needs a deviation of at least $.15$. The one-sided Hoeffding bound gives $6.2\cdot10^{-9}+\exp[-2\cdot196(.15)^2]<.00015$. This proof does not give the learner any teacher probability.

\outlineentry{2}{I.2. Smaller Variance Need Not Imply a Better Index}{subsection.I.2}
\subsection{Smaller Variance Need Not Imply a Better Index}\label{ap:finite2}

For fixed path-only endpoint functions, apply the within-history permutation argument of \eqref{eq:9} to \emph{observed noisy} labels, with the single-record inverse already applied. Conditional on the paths and the noisy histograms, the multilinear frequency score is the conditional mean of the unpooled score. Permutations at distinct histories are independent. This holds jointly for the score vector when the same functions and weights are used in both estimators. Thus its covariance matrix decreases in positive semidefinite order and the expectation of any convex function of that vector cannot increase. This statement does not compare different choices of endpoints or the final nonlinear selection loss.

Here is a realizable counterexample. Set $T=H=2$, $M=2$, $\eta=1/10$, replacement one at the root and zero thereafter. The teacher and first student always choose zero. The second student plays one with probability $u=9/25$ at the root, $24/25$ after zero, and zero after one. Take the uniform single-block rule. The clean candidate distances from the teacher are zero and $21/25$. For one record let $x$ be the first student action and $y$ the first noisy label. Then $x\sim\operatorname{Ber}(u/2)$ and $y\sim\operatorname{Ber}(\eta)$ independently. At the second step the label is deterministically zero, and after one the comparison weight is zero. The known replacement rows are identical across methods. With $p=4/5$, $q=1/5$, put $c=(1-p)/(1+p)$, $d=(1-pq)/(1+pq)$, $w=2(1-u)/(2-u)$ and $g_z(y)=(1-y)(1+z)/(1-\eta)-1$. The unpooled score divided by four is the two-record average of
\[
                    u g_c(y)+w(1-x)g_d(y).
\]
The pooled score averages this expression over the two assignments of the observed root labels. The 16-outcome rational enumeration (\texttt{verify/noisy\_projection.py}) gives a common mean $73/145$. The variances decrease from $31808338/193955625$ to $30368338/193955625$, yet the error probability increases from $20429/125000$ to $19/100$. A clean misspecified example (\texttt{verify/projection.py}) has the same reversal. These examples rule out instance-wise dominance in index risk.

%% file: app-separation.tex
\outlineentry{1}{J. A Separation on the Same Paths and Labels}{appendix.J}
\section{A Separation on the Same Paths and Labels}\label{ap:separation}
This is a constructed example after the holdout, using its already fixed scoring rules. It separates two effects on \emph{the same student paths and labels}. An unweighted forward loss can give decisive weight to a history that only the worse student visits. Suppressing those histories is insufficient if the remaining comparison uses individual label strings. All probabilities below concern the specified rules and instance. The comparison gives no minimax lower bound. The separate example in \app{ap:finite} and the held-out data both include settings favorable to Brier.

\outlineentry{2}{J.1. Joint Statement}{subsection.J.1}
\subsection{Joint Statement}\label{ap:separation1}

Use $H=7,T=200,M=2,\eta=1/2,\nu_x=\delta_1$ at every history, $A=4000,\epsilon=1/256,\delta=1/8$. Each method has 1,400 noisy labels. There is a family of strictly misspecified teachers such that the bounds in \tbl{tab:joint} hold uniformly over the family.

\begin{table}[!htb]
\caption{Selection errors on the constructed family. All methods have the same budget. Within one environment they use identical paths and labels.}
\label{tab:joint}
\centering
\begin{tabular}{@{}lr@{}}\toprule
Procedure & Probability of returning the worse student \\
\midrule
Pool, one state per depth & $<.0030$ \\
Pair, same records, without pooling & $>.332$ \\
Pool, histories distinguished by irrelevant random keys & $>.332$ \\
Forward Brier, either environment & $>.9893$ \\
Forward log loss clipped at $[.001,.999]$, either environment & $>.99995$ \\
\bottomrule\end{tabular}
\end{table}

The loss gap is greater than $.986$. Choosing the worse candidate violates the target, while choosing the better one meets it. With probability greater than $.9863$ Pool with one state is correct and \emph{both} forward losses are wrong. Under the coupling that only adds a key, the same event and simultaneous failure of Pair and keyed Pool has probability greater than $.3184$. The expected reduction in loss for unkeyed Pool versus each forward loss exceeds $.9725$, and versus Pair exceeds $.324$.

\outlineentry{2}{J.2. Model and Scores}{subsection.J.2}
\subsection{Model and Scores}\label{ap:separation2}

Write $s=.6$ and $v=10^{-7}$. At an all-zero history student 0 plays zero. Student 1 plays one with probability $s$ at the root, $v$ on steps 2 through 6, and $.9999$ on step 7. On every history starting with one, student 0 always plays one and student 1 always plays zero. If the first one came after step 1, both play zero thereafter. The teacher plays one at the root with probability $0<u\le10^{-5}$ and always plays zero thereafter. In the second environment a new independent uniform key in $[2^{52}]$ is drawn at each reset. All rows ignore it.

Set $b_0=1$, $b_h=.4(1-v)^{h-1}$ for $1\le h\le6$, and $b_7=10^{-4} b_6$. The teacher supports two clean strings. Direct summation gives
\[
 L_0=1-\sqrt{1-u}\le10^{-5},\qquad
 L_1=1-\sqrt{(1-u)b_7}-\sqrt{su}>.987 .
\]
Student 0 has a mismatch at a root action of very small probability. Its predictions after taking that action do not affect its own trajectory law.

As in \app{ap:finite}, the budget gives one uniform block with all 200 records and no trimming or analytic evaluation. The uniform student mixture is over policies per episode. Only histories of all zeros have positive comparison weights. Every row on those histories differs, and student 1 gives positive probability to every \emph{label} string in the frozen-row product. Let $n$ be the number of student first actions equal to zero and $K$ the number of root labels equal to zero. They are independent with laws $\mathrm{Bin}(200,.7)$ and $\mathrm{Bin}(200,(1-u)/2)$. For the six further columns on those $n$ paths use independent potential zero-label counts $J_h\sim\mathrm{Bin}(n,1/2)$ conditional on $n$. This is a coupling for the proof. The learner only sees visited rows. Discard, for bounding error, the event of some deviation from these histories at steps 2 through 6 and the event $n<110$. Their probabilities are bounded by $200(.2)5v=.00002$ and $.000002753$ respectively. No independence after discarding is used.

On the remaining paths set $X_1=K/100$, $X_h=2J_h/n$ otherwise. By \eqref{eq:F1} the unkeyed pooled score divided by four is
\[
 \begin{gathered}\sum_{h=1}^7 W_h\left(d_h\prod_{a=1}^h X_a-1\right),\quad
 d_h=\frac{2}{1+\sqrt{b_h}},\quad W_1=.6,\\
 W_h=\frac{n}{200}\frac{2(b_{h-1}-b_h)}{1+b_{h-1}}\ (2\le h\le6),
 \quad W_7=\frac n{200}\frac{2b_6}{1+b_6}.\end{gathered}
\]
The interior weights sum to at most $\sigma=10^{-6}$. The first multiplier belongs to $[1.224,1.226]$, $d_7>1.98$, and $W_7\in[l,h']=[.571n/200,.572n/200]$.

\outlineentry{2}{J.3. Pool and Pair}{subsection.J.3}
\subsection{Pool and Pair}\label{ap:separation3}

For $K>0$ define
\[
 a=\sigma-.6(1.224K/100-1),\quad
 z=\frac{\max(0,1+a/W')}{1.98 K/100},\qquad W'=l\ \text{if }a\ge0,\quad W'=h'\ \text{otherwise}.
\]
A nonpositive score requires $\prod_{h=2}^7 X_h\le z$. Charge 1 at $K=0$. For each other $K$ the following upper bound includes all zero counts and then applies Markov to the inverse product on positive counts.
\[
 \min\left(1,\,6\,2^{-n}+
 \min_{d\in\{4,7,10,12,15,18\}}
 z^d\left[\sum_{j=1}^n2^{-n}\binom nj(n/(2j))^d\right]^6\right).
\]
The minimum only combines valid probability bounds. The decision rule has no moment parameter. Average at $u=10^{-5}$ since this bound decreases in $K$. With the two exceptional events above the bound is less than $.002967$.

For Pair, no root-zero student path has seven zero labels with probability at least $(1-.7/128)^{200}$ under the coupling. In that event every reached terminal bracket is $-1$. If $K\le120$ and $n\ge110$, the earlier contribution is at most
$.6(1.226\cdot1.2-1)+127\sigma<.571(110/200)$,
including the largest possible earlier single-record brackets. Subtract the two exceptional probabilities and $\Pr\{\mathrm{Bin}(200,.5)>120\}$. The resulting lower bound exceeds $.33211$. With distinct keys the keyed Pool score equals Pair identically. Subtract another $\binom{200}{2}2^{-52}$ to include that failure on the same sample.

\outlineentry{2}{J.4. Brier and Log Loss}{subsection.J.4}
\subsection{Brier and Log Loss}\label{ap:separation4}

Conditional on $n$, let $m'=6(200-n)$ and let $B$ be the zero-label count among those $m'$ observations after an initial student action one. It is fair binomial and independent of the zero-history columns and root labels, conditional on the visited root branches. Hence $Z=B+n-J_7$ has law $\mathrm{Bin}(m'+n,.5)$ independent of $K$ conditional on $n$.

Write differences as loss of 1 minus loss of 0. Correct selection requires a nonnegative difference. The Brier contributions at the root, terminal zero history, and off the shared branch are respectively
$-42+.6K$, at most $J_7-.25n+200(.00005)^2$, and $.25m'-B$.
The five interior columns add at most $1000(v/2)(1+v/2)$. Thus success requires
\[
                   Z\le258+.6K-.75n+.001.
\]
For clipped log loss the root term is $K\log(2.5)+(200-K)\log(.625)$, the terminal term is $J_7\log999-n\log1.998$, and the off-branch term is $m'\log1.998-B\log999$. The interior terms sum to at most $1000v/(1-v)$. Success requires
\[
 Z\log999\le K\log(2.5)+(200-K)\log(.625)
                  +(m'-n)\log1.998+n\log999+.001 .
\]
The $.001$ allowances leave more than $.0004$ for numerical ties. Both right sides increase with $K$, so use the upper envelope $\mathrm{Bin}(200,.5)$. Summing the binomial CDF at the larger integer threshold, then adding the exceptional probabilities, gives probability below $.01066$ of \emph{either} selecting correctly. The log-only figure is below $.00005$. The joint assertions follow by subtraction, without assuming independence of the procedures. The integer calculation (\texttt{verify/joint\_constant.py}) uses outward log enclosures from an atanh series with geometric remainder and imports the inverse-moment calculation (\texttt{verify/joint.py}). The saved joint values (\texttt{verify/joint\_constant.json}) are rounded for display.

\textbf{Variant.} Replacing by zero instead of one after an initial one leaves the paired comparisons and trajectory risks unchanged. The off-branch Brier difference becomes $-.25m'$ and correct selection requires $J_7\ge342-1.25n-.6K-.001$. The first calculation (\texttt{verify/joint.json}) gives success below $.002890$ for Brier. Only the constant-channel case above is used for the joint comparison with log loss.

\textbf{Support and scope.} For each fixed $u>0$ all strict displayed conclusions in the opening table also hold under a sufficiently small common smoothing of the two policies and the teacher toward fair binary rows, keeping the replacement fixed. On every originally supported record, ratios for reached histories are continuous, all off-shared comparison weights converge to zero, and the bounded inverse on seven labels has norm at most $3^7$. Along the all-zero histories the product denominator is positive for every label string. The charged success and failure events use strict signs, and the sample space at fixed budget is finite. Previously impossible records have vanishing total probability. The construction is intentionally adverse to unweighted forward objectives. It makes no assertion against a differently weighted forward loss, against Plug-in on these instances, or about the frequency of such examples in applications.

%% file: app-forward.tex
\outlineentry{1}{K. Limits of Forward Losses and Affine Decisions}{appendix.K}
\section{Limits of Forward Losses and Affine Decisions}\label{ap:forward}
The performance of overlap-weighted log loss in \app{ap:experiments} motivates the following comparisons. We give two different obstructions. The first allows adaptive collection but restricts how losses are weighted. The second allows arbitrary signed affine coefficients after seeing all paths, but requires label-independent collection. Neither restricts the minimax learner in \thm{th:local}. Both constructions retain full support of the binary action rows, including the clean teacher. These results were derived after the empirical comparison.

Write $L_i=D(P_i,P_*)$ with $D=1-\mathrm{affinity}$, $D_*=\min_i L_i$, and take $A\ge1,\ 0<\epsilon\le1/256$. Throughout, $\eta=1/2$ and the replacement is a fair binary draw. The probability of a reported one is $1/4+p/2$ at a row of clean probability $p$. The learner's observations are the students' visited histories and one fresh label at each visit. No learner in these statements gets a teacher probability.

\outlineentry{2}{K.1. More Data Can Make Forward Loss Choose the Worse Student}{subsection.K.1}
\subsection{More Data Can Make Forward Loss Choose the Worse Student}\label{ap:forward1}

Consider two candidates and a decision by the smaller total weighted forward loss. At each episode choose any student using the past. We allow even arbitrary exploratory policies with the same timing of the feedback. After seeing that episode's entire path, before seeing its labels, fix weights $w_1=1,\ 0\le w_h\le W$ for $h\ge2$, $W\ge1$. The same weights are used for both candidates. They can depend on all previous observations and fresh randomness. This includes unweighted Brier and log loss and both overlap-weighted implementations OB and OL, since for a uniform two-student mixture
\[
                  \frac{\min(P_0(x),P_1(x))}{(P_0(x)+P_1(x))/2}\le1 .
\]
For the arbitrary-exploration extension, define the ratios using the two candidates. Every binary student string has positive mass in this construction.

\textbf{Proposition F.} At every integer $H\ge64AW$ there is a one-state, width-one, full-support instance, common to the four losses above, with
\[
 L_0\le4W/H,\qquad L_1>1/8>A D_*+\epsilon .
\]
For each such weighted rule the probability of choosing the \emph{better} candidate is at most
\begin{resultline}{F2}
 e^{-9T/(40H)}\quad\text{(Brier)},\qquad
                 e^{-T/(40H)}\quad\text{(log loss)}.
\end{resultline}
This includes all ties as possibly correct. Clipping log predictions at $[.001,.999]$ has no effect. In particular, for $W=1$ and all four rules on the same data the probability that all fail is at least $1-4e^{-T/(40H)}$.

\textbf{Construction.} At the first step let student 0 choose one with probability $1/4$ and student 1 with probability $1/4+2\sqrt{W/H}\le1/2$. The teacher matches student 1 there. On later all-zero histories student 0 and the teacher play one with probability $H^{-2}$, and student 1 with probability $1/H$. After the first one all rows are fair. Only the all-zero pre-action history has a disagreement at each depth.

For student 0, only the first row contributes. For $p,q\in[1/4,1/2]$ each difference of square roots can be bounded by $|p-q|$, so $D(\mathrm{Ber}(p),\mathrm{Ber}(q))\le(p-q)^2$. For student 1 the first row matches. Conditional on a first zero, the teacher plays any one thereafter with probability at most $1/H$, while the student plays only zeros with probability $(1-1/H)^{H-1}$. Contract to this event. The conditional loss is at least
$1-H^{-1/2}-\exp(-(H-1)/(2H))>1/4$ for $H\ge64$.
The common probability of a first zero is at least $1/2$. Hence $L_1>1/8$ while $A L_0+\epsilon\le 1/16+1/256<1/8$.

\textbf{Signal and concentration.} Write the loss difference as loss of 1 minus loss of 0. Conditional on the past, path and current weights, the absolute noisy prediction differences are $\sqrt{W/H}$ at the root and at most $1/(2H)$ elsewhere. The teacher matches the second prediction (student 1) at the root and the first prediction (student 0) on every later row. For Brier the conditional expected sum is at most
$-W/H+ WH/(4H^2)=-3W/(4H)$.
For log loss, the negative term is minus a Bernoulli KL of magnitude at least $2W/H$ by Pinsker. The positive terms each have unweighted expectation at most $4/(3H^2)$ by $\mathrm{KL}(p\Vert q)\le(p-q)^2/[q(1-q)]$ on $[1/4,3/4]$. The conditional expected sum is at most $-2W/(3H)$. All conclusions hold for every path, including one with no later disagreements.

The ranges over a binary label of an unweighted difference are at most $2|\Delta|$ for Brier and $(16/3)|\Delta|$ for log loss by the derivative of the log odds. Thus the sum of squared weighted ranges in one episode is bounded respectively by
$5W^2/H$ and $(320/9)W^2/H$.
Conditionally independent labels permit Hoeffding's exponential moment calculation. The bounds are uniform in the current path, so tower conditioning over adaptive episodes gives
\[
             \Pr\{\text{sum}\ge0\}\le \exp(-2T a^2/b)
\]
for per-episode drift at most $-a$ and squared range budget $b$. Substitution gives \eqref{eq:F2}. The argument does not condition on later choices.

\textbf{Other proper pointwise scores.} Suppose the excess conditional expectation for prediction $q$ under truth $p$ lies in $[c(p-q)^2,C(p-q)^2]$ on $[1/4,3/4]$, $c>0$, and the range of a difference is at most $L|p-q|$. Replace $\sqrt{W/H}$ by $\alpha\sqrt{W/H}$ in the prediction gap, taking $\alpha\ge1$ and $d=c\alpha^2-C/4>0$, $H\ge64 A\alpha^2 W$. The same argument bounds the success probability by
$\exp[-2d^2 T/(L^2(\alpha^2+1/4)H)]$.
This shows why merely assigning bounded visitation weights to local losses cannot justify the trajectory guarantee. It leaves open tests with very different weighting or multi-label comparisons.

For fixed $A\ge4000,\epsilon,\delta$ both the new uniform frequency upper bound \eqref{eq:1} and the localized one \eqref{eq:L1} suffice with $O(H)$ episodes on the entire width-one class. By taking the constant large one can simultaneously force the forward rules to fail with high probability on the example. The width-one lower bound \eqref{eq:3}, first term, costs $\Omega(H)$ in the same regime.

\outlineentry{2}{K.2. Any One Affine Threshold After Label-Independent Collection}{subsection.K.2}
\subsection{Any One Affine Threshold After Label-Independent Collection}\label{ap:forward2}

Now allow arbitrary weights, signs, intercepts and dependence on all student histories. Choose the entire collection without using teacher labels. Conditional on the paths and independent randomization, decide by the sign of
\[
                            Z=b+\sum_{t,h} a_{th}Y_{th}
\]
with a preassigned tie decision. The coefficients may depend on $T$ and the paths. This includes arbitrary binary-label losses added along a label-independent batch, and any linear function of visit histograms. It does not cover majority votes of thresholds, products, or decisions that use feedback to change the collection.

\textbf{Proposition A.} Put $K=\lceil8A\rceil$, $h\ge\max(100,2K)$ an integer, and $H=Kh$. There is a family of $K+1$ feasible teachers, a common pair of candidates and a common known environment of width \emph{one} on which every such decision at \emph{every} $T$ has worst-case failure probability at least
\begin{resultline}{F3}
 \frac{1}{12(K+1)}.
\end{resultline}
This rules out the whole class for arbitrary confidence. It is a small floor for large $A$, and alone does not rule out constant confidence such as $7/8$.

\textbf{Staggered windows.} At each independent reset reveal a uniform key in $[K]$. Use a constant state thereafter. The window for key $j$ is steps $(j-1)h+1$ through $jh$. At an all-zero prefix on key $j$ in its own window the students use probabilities $p_0=H^{-2}$ and $p_1=1/h$ of action one. At all other histories both use $p_0$. Thus a given depth has exactly one jointly reachable differing history over all keys, and all probabilities are strictly between zero and one.

Teacher $+$ equals student 1. For $j\in[K]$, teacher $-j$ equals student 0 except on the disagreement rows of key $j$, where its probability is $p_0+K(p_1-p_0)\le1/2$. Freeze this table for the entire run. At every history, even a history reached by neither proposed collection strategy, the uniform average of the $K$ negative rows equals the positive row. This holds also after replacement. Under each negative teacher $L_0\le1/K$. On any fixed key, the clean student laws have distance greater than $1/4$. Indeed the chance of a one before or in that key's window is at most $1/H$ for student 0, and its complement has probability at most $(1-1/h)^h\le e^{-1}$ for student 1. So the distance is at least $1-H^{-1/2}-e^{-1/2}>1/4$. Under $+$ only student 1 meets the target. Under $-j$ the loss of student 1 is greater than $(1-1/K)/4$ from the other keys, while $A L_0+\epsilon\le1/8+1/256$. Only student 0 qualifies.

\textbf{From means to finite decisions.} Orient the threshold so $Z>0$ picks student 1. Fix the label-independent paths and all auxiliary randomization. Their law is common across worlds. By row averaging $E_+ Z=K^{-1}\sum_j E_{-j}Z$. If $E_+Z\le0$ then the positive teacher has a weakly wrong mean. Otherwise at least one negative teacher does. The identity is about means only. The joint label laws are generally very different.

If some coefficient is nonzero, the conditional variance $\sigma^2$ is positive in every world. For $X=Z-E Z$, independence and $p_{\rm obs}\in[1/4,3/4]$ imply $EX^4\le3\sigma^4$. Indeed the standardized fourth moment of a Bernoulli variable is $1/[p_{\rm obs}(1-p_{\rm obs})]-3\le7/3$, and the cross terms in the sum have coefficient six. Interpolation between first, second and fourth absolute moments gives $E|X|\ge\sigma/\sqrt3$. Thus $E X_+=E X_-\ge\sigma/(2\sqrt3)$ and Cauchy--Schwarz gives probability at least $1/12$ on \emph{each strict side} of zero. The weakly wrong mean therefore gives error at least $1/12$ in some world. If all coefficients vanish, the common fixed decision already errs in a world with probability one. Sum the conditional error probabilities over the $K+1$ worlds before averaging over paths, then take their maximum. This proves \eqref{eq:F3} without picking a teacher after seeing random paths.

\textbf{Relation to previous barriers.} \citet[Definition~4.6 and Theorem~4.7]{rohatgi} study iterative fitting with no cross-layer parameter sharing and direct access to the expert up to the current layer. Their lower bound concerns the approximation factor in that setting. Here the candidates are two tied, whole policies. The estimates above use noisy labels along student paths and the decoder sees the whole batch. The restrictions on weights in \eqref{eq:F2} and on labeling and aggregation in \eqref{eq:F3} are essential to the stated conclusions. Neither result is an information lower bound for the original experiment.

%% file: app-degree.tex
\outlineentry{1}{L. The Degree of a Comparison at High Confidence}{appendix.L}
\section{The Degree of a Comparison at High Confidence}\label{ap:degree}
This is a restriction on \emph{selection rules}, separate from the minimax episode bounds for unrestricted selectors. It sharpens the affine obstruction in \app{ap:forward}. The same width-one family has a matching upper bound in this measure.

\outlineentry{2}{L.1. Experiment and Claim}{subsection.L.1}
\subsection{Experiment and Claim}\label{ap:degree1}

Fix $A\ge1,\ 0<\epsilon\le1/256,\ 0<\delta\le1/4$. Use binary actions, $M=2$, known $\eta=1/2$, and fair replacement. A degree-$d$ rule collects all the paths without using any teacher labels. Conditional on the paths and independent randomization it chooses student 1 if a real polynomial of total degree at most $d$ in all observed binary labels is positive and student 0 if negative. Ties use a fixed choice given paths and randomization. Coefficients may depend arbitrarily on the entire batch of paths, its size, and all public inputs. No restriction on the number of monomials is imposed. Thus products across episodes as well as within episodes are allowed. This definition is not a computational model and does not limit an unrestricted adaptive learner.

\textbf{Family $\mathcal W_A$.} Let $K\ge1,\ h\ge100$ be integers, $H=Kh$ and $p_0=H^{-2}$. Each independent reset gives a uniform key $j\in[K]$. All later states are constant. Key $j$ is active in steps $(j-1)h+1$ through $jh$ at pre-action histories with every previous action zero. Only one key can be active at any time. Both students and the teacher use probability $p_0$ of one elsewhere. At active histories on key $j$, the two students use $p_0$ and $p_0+1/h$, while the teacher uses $p_0+x_j/h$. The unknown fixed array satisfies $0\le x_j\le h/4$. For one $b\in\{0,1\}$ at most a fraction $1/(64A)$ of its entries differ from $b$. Public information includes $K,h$, the candidates, the channel and the environment, but neither $b$ nor the array. All rows have full support, and the pairwise width is one.

\textbf{Degree bound.} Let $d^*(A,\epsilon,\delta)$ be the smallest degree sufficient uniformly over this family for the original event $L_{\hat i}\le A D_*+\epsilon$, with probability at least $1-\delta$. An arbitrary finite episode budget depending on the public parameters is allowed. Then
\begin{resultline}{P1}
 d^*(A,\epsilon,\delta)
       \asymp 1+\frac{\log(1/\delta)}{\log(eA)} .
\end{resultline}
Constants are universal. More explicitly, for every $d\ge1$ there are public $K,h$ for which \emph{every} degree-$d$ threshold, regardless of the episode count, has worst-case error at least
\begin{resultline}{P2}
 (2^{-40}/A)^d/16 .
\end{resultline}
The matching order in \eqref{eq:P1} can be achieved with $O(H[\log(eA)+\log(1/\delta)])$ episodes on the whole family. This upper bound uses only the permitted label-independent collection and returns a single candidate.

\textbf{Decoding.} On a fixed key, under student 0 a one before or during that key's window has probability at most $1/H$. Under student 1 the complementary event has probability at most $(1-1/h)^h\le e^{-1}$. Projection onto this event shows that $D_{01}\ge1-H^{-1/2}-e^{-1/2}>1/4$. For any allowed teacher, $L_b\le1/(64A)$ since it agrees exactly with $b$ on the other keys. The other loss is greater than $(1/2-1/8)^2=9/64$ by the root-distance triangle inequality. Since $A D_*+\epsilon\le1/64+1/256$, success is equivalent to recovering $b$.

\outlineentry{2}{L.2. Why Matching Means Alone Is Insufficient}{subsection.L.2}
\subsection{Why Matching Means Alone Is Insufficient}\label{ap:degree2}

A comparison of polynomial expectations alone need not control the sign of a polynomial threshold. This distinction also arises in testing under Gaussian backgrounds \citep{ptf}. Here the number of visits can be arbitrarily large and each key has one latent parameter across all visits. We first give a moment inequality for the \emph{score itself} under two product priors. Appending a common part to the latent laws below keeps the degree dependence exponential with a universal base at fixed $A$. A bound using the smallest atom of the interpolation priors would give a much weaker estimate.

Set $L=2^{20}A$, $B=Ld^2$ and $\alpha=1/L$. Use the interpolation measures $\mu_0,\mu_1$ from \app{ap:frequency6} with order $d$ and scale $L$. They are supported on $\{0,1,L,4L,\ldots,Ld^2\}$, match moments through $d$, and place mass at most $8/L$ off their respective main nodes. Let $\omega$ be the law of $B(1+\cos U)/2$ for $U$ uniform on $[0,\pi]$. Use
\[
                       \zeta_b=(1-\alpha)\mu_b+\alpha\omega .
\]
One may equivalently use the $2d+1$ equally weighted midpoint angles $(j+1/2)\pi/(2d+1)$ for $j=0,\ldots,2d$. The cosines through degree $d$ have the same inner products under these angles by the finite cosine sum formula. The mixture still matches the required moments. Each law puts probability at most $9/L$ off its main node.

We give details of the product inequality. In one coordinate with law $\zeta_b$, for every polynomial $P$ of degree $j\le d$,
\[
           \|P\|_{\infty,[0,B]}\le\sqrt{(2j+1)/\alpha}\,\|P\|_2 .
\]
Expand in the orthonormal cosine basis $1,\sqrt2\cos U,\ldots,\sqrt2\cos(jU)$ for $\omega$, apply Cauchy--Schwarz, then use $\zeta_b\ge\alpha\omega$. With $\phi_j$ the orthonormal polynomials in $\zeta_b$, $\phi_0=1$, define a linear map $D_\rho\phi_j=\rho^j\phi_j$ for $j\le d$ and zero on the orthogonal complement. Take $\rho=\alpha^{1/4}/4$. For an input with constant coefficient $a$ and remaining squared norm $s^2$, the output is $a+Z$ with
\[
 EZ=0,\quad E Z^2\le\rho^2s^2,\qquad
 \|Z\|_\infty^2\le(s^2/\alpha)\sum_{j\ge1}(2j+1)\rho^{2j}
                        \le4\rho^2s^2/\alpha .
\]
The last geometric bound holds for $\rho\le1/4$. In particular $E Z^4\le4\rho^4s^4/\alpha$. By $4|aE Z^3|\le2a^2 E Z^2+2 E Z^4$,
\[
 E(a+Z)^4\le a^4+8a^2 E Z^2+3 E Z^4\le(a^2+s^2)^2.
\]
This is an $L^2$ to $L^4$ contraction. Such contractions tensorize by Minkowski. For two coordinates apply the first contraction inside the outer fourth norm, exchange the resulting $L^4_y L^2_x$ for the upper bound $L^2_x L^4_y$, and apply the second contraction. Iterate. On polynomials of total degree at most $d$ the inverse of the product map, restricted to this span, has $L^2$ norm at most $\rho^{-d}$ by the orthogonal product expansion. Thus for independent $x_i\sim\zeta_b$,
\begin{resultline}{P3}
 \|P(x)\|_4\le\rho^{-d}\|P(x)\|_2.
\end{resultline}

\outlineentry{2}{L.3. The Score under All Visits to a Fixed Table}{subsection.L.3}
\subsection{The Score under All Visits to a Fixed Table}\label{ap:degree3}

Choose $h=\lceil4B\rceil$. Draw the $K$ entries independently from $\zeta_b$ and freeze them before collection. Conditional on all the label-independent paths and auxiliary randomness, this is still their law. The labels $Y_v$ over all episodes and steps are independent given $x$ and have means $m_v(x)$ affine in one $x_j$ or constant. They lie in $[1/4,3/4]$. Across repeated visits it is always the \emph{same} $x_j$.

For a degree-$d$ score $F$, reduce to multilinear form using $Y_v^2=Y_v$. Given paths, its expectation under the two priors is the same. Each monomial averages to a product of at most $d$ conditional means, then to the expectation of a polynomial in independent entries whose moments agree through $d$. We need a fourth-moment bound, although the priors only match through degree $d$.

Conditionally on $x$ the binary product law satisfies $\|F\|_{4\mid x}\le2^d\|F\|_{2\mid x}$. Indeed the one-coordinate map multiplying the mean-zero component by $1/2$ is an $L^2$ to $L^4$ contraction by the preceding fourth-power calculation, since the standardized fourth moment is at most $7/3$. Tensorize and invert as above. To average over $x$, write
\[
 F=\sum_S a_S(x)\prod_{v\in S}(Y_v-m_v(x)),\qquad
 \deg a_S\le d-|S|.
\]
Here $S$ runs over label positions including the empty set. Conditional orthogonality and the variance range $[3/16,1/4]$ give
\[
 (3/16)^d\sum_S a_S(x)^2\le E(F^2\mid x)\le\sum_S a_S(x)^2 .
\]
Consequently the $L^2$ triangle inequality for the sum of squares and \eqref{eq:P3} yield
\begin{resultline}{P4}
 \|F\|_4\le2^d\left(\sum_S\|a_S\|_4^2\right)^{1/2}
       \le (8/(\sqrt3\,\rho))^d\|F\|_2.
\end{resultline}
All norms here include the latent array and the full batch of labels, with the paths and learner randomization fixed. There is no dependence on $K,T,H$ in the norm factor. The same proof applies after subtracting the conditional-on-paths prior mean.

\outlineentry{2}{L.4. From a Sign Error under Priors to a Legal Fixed Teacher}{subsection.L.4}
\subsection{From a Sign Error under Priors to a Legal Fixed Teacher}\label{ap:degree4}

Let $a$ be the common score mean given paths. If $a\le0$ the bit-one prior has a weakly wrong mean, otherwise the bit-zero prior does. For the corresponding centered score $X=F-a$ with $\|X\|_2>0$,
\[
 \Pr(X>0),\ \Pr(X<0)
 \ \ge\ \frac{\|X\|_2^4}{4\|X\|_4^4}
 \ \ge\ \frac14\left(\frac{\sqrt3\,\rho}{8}\right)^{4d}
 \ \ge\ \frac14(2^{-40}/A)^d.
\]
The first inequality follows from $E|X|\ge\|X\|_2^3/\|X\|_4^2$ and $E X_+=E X_-=E|X|/2$. For the last, $(\sqrt3\,\rho/8)^4=9\alpha/2^{20}$. If the score is constant in one world it is constant with the same value in both since every binary vector has positive probability. The fixed tie choice cannot be correct in both. Thus the sum of the two bit error probabilities is at least $b_d/4$ where $b_d=(2^{-40}/A)^d$, after integrating the common distribution of paths and randomness. On atypical arrays this error still means error in identifying the generating bit.

Take $K=\lceil64A\log(16/b_d)\rceil$. The probability in either prior of more than $K/(64A)$ nonmain keys is at most
\[
          \left(\frac{9e\cdot64}{2^{20}}\right)^{K/(64A)}
              \le e^{-K/(64A)}\le b_d/16
\]
by the binomial Chernoff bound. Removing these contributions from both worlds leaves sum of errors on legal arrays at least $b_d/8$. Some fixed legal array therefore incurs error at least $b_d/16$ under the original collection. The bit was never resampled across keys or visits. This proves \eqref{eq:P2}, including for a public bound on $K,h$ exactly equal to the constructed values. Degree zero cannot distinguish the two constant arrays with worst-case error below $1/2$. Combining the two bounds gives the lower half of \eqref{eq:P1}.

\outlineentry{2}{L.5. Upper Bound on Exactly the Same Family}{subsection.L.5}
\subsection{Upper Bound on Exactly the Same Family}\label{ap:degree5}

Use student 0 throughout. Make
\[
        m=\left\lceil3\log(1/\delta)/\log(3A)\right\rceil,\qquad
        s=\lceil512h\log(512A)\rceil
\]
and take $m$ independent blocks, each containing $1+4Ks$ episodes. In a block use the first reset key as the reference, still running the full episode. Of the next $4Ks$ episodes use the first $s$ with that key and a completely zero student action string. This is ordinary filtering after collection. The probability of qualifying is at least $(1-1/H)/K\ge1/(2K)$, so fewer than $s$ qualifies with probability at most $e^{-s/4}$. In this case set $\widehat x=1/2$. Otherwise put
\[
                  \widehat x=2h(\overline Y-1/4-p_0/2),
\]
using the mean of the $s h$ labels in the reference key's active windows. Selection did not depend on the labels. Conditional on the selected paths these are independent Bernoulli draws with the same mean. The probability of $|\widehat x-x_j|>1/16$ on sufficiency is at most $2e^{-s/(512h)}\le1/(256A)$. The reference key is nonmain with probability at most $1/(64A)$. Thus the block is good, with $|\widehat x-b|\le1/16$, except with probability at most $1/(32A)$.

In each block compute
\[
               R(z)=\frac{z^2-(z-1)^2}{z^2+(z-1)^2}
               \quad\text{at }z=\widehat x.
\]
This lies in $[-1,1]$ and favors the correct bit by more than $.99$ on a good block. The sum has the correct sign if fewer than a third of blocks are bad. For each fixed legal teacher the blocks are independent, including across coincidences of the reference keys. Their failure probability is at most
$(3e/(32A))^{m/3}\le(3A)^{-m/3}\le\delta$.
Return student 1 for a positive sum and student 0 otherwise. Conditional on paths each $\widehat x$ is affine in labels. Multiplying the sum by the product of all strictly positive denominators gives a single threshold of degree at most $2m-1$, with path-only coefficients. Finally $m(1+4Ks)=O(H[\log(eA)+\log(1/\delta)])$ as claimed. Unused labels still count toward the budget.

The upper construction uses the known structure of the window family. It is not an upper bound at this degree on arbitrary width-one environments. Conversely the degree obstruction for this family applies to the full class. The result leaves label-dependent collection and arbitrary nonlinear postprocessing outside the restriction.

%% file: app-experiments.tex
\outlineentry{1}{M. Finite Experiments and Reproducibility}{appendix.M}
\section{Finite Experiments and Reproducibility}\label{ap:experiments}

\outlineentry{2}{M.1. Questions and Observation Protocol}{subsection.M.1}
\subsection{Questions and Observation Protocol}\label{ap:protocol}

The stress design's worst Pool violation rate was $164/256$ in setting 26. The first design's worst rate was $303/512$ in setting 86. Both use 52 identifier bits and replacement rate $1/2$. The purpose of these experiments is to isolate the effect of sharing answers across visits, to compare it with changing the comparison rule, and to identify failures at a fixed budget. The finite constructions in Appendices~\ref{ap:finite}--\ref{ap:degree} were developed separately after the first experiment.

In each run we use $H=7$, $M=4$, $T=200$, $A=4000$, $\eps=1/256$ and $\delta=1/8$. A run therefore costs 1,400 labels per method. At the beginning of every episode, choose a candidate and independently sample a uniform type in $\{0,1\}$ and a uniform identifier with $b$ bits, $b\in\{52,4,0\}$. The student follows a binary action tree. Within a type its root index is 1 and action $a$ at node $x$ leads to $2x+a$. The history used for pooling includes the type, identifier and previous actions. The candidate, teacher and channel rows depend on the type and node, and ignore the identifier. An episode produces one independent noisy teacher label for each visited history. The label law in \sect{sec:model} is sampled in the simulator and has no influence on either the student's current actions or its path. At the end of each run a method chooses one index. For the contrast of varying $b$ we couple the runs by taking low bits of the same identifier and using the same random numbers for actions and labels. We keep all collisions.

The repeat fraction is one minus the number of distinct visited histories divided by 1,400. A 52-bit identifier makes collisions rare. We checked the realized draws and observed none at the root in this condition. The expected losses of the four fixed policies are identical across the three identifier lengths. A candidate which visited a particular prefix need not be the one being scored.

\outlineentry{2}{M.2. Two Fixed Designs}{subsection.M.2}
\subsection{Two Fixed Designs}\label{ap:designs}

\paragraph{First design.}
There are eight families of pairs of type-specific trees. They vary the positions and sizes of disagreements. The families include a rare branch reached after two specified actions, disjoint root supports, a narrow all-zero path, late disagreement, near-deterministic choices, and near ties. Each family has four parameter settings, a teacher chosen from the candidates or a different fixed teacher, and $\eta\in\{0,1/4,1/2\}$. This gives $8\cdot4\cdot2\cdot3=192$ settings before varying $b$. The 512 replicate numbers per setting give $294\,912$ rows. All probabilities in the input trees are integers divided by $10^4$. The first four entries at a node encode the students' probabilities of action one. The remaining two are the replacement and teacher probabilities. The teacher entry is private to the simulator and evaluator.

\paragraph{Stress design.}
After the first design we constructed twelve new pairs of trees. Each candidate has a designated time in $\{1,2,4,6\}$. At that time one specified branch has probability zero or $10^{-8}$ for that candidate. At the other designated times the corresponding branch probability before crossing is chosen from $\{.04,.20,.55\}$. Two settings control variation at other rows. The Cartesian product gives $2\cdot3\cdot2=12$ pairs. Each of the four candidates in turn is designated as a reference. Mode A copies that candidate. Mode B moves the last probability on the ordinary branch by $.001$ toward the center. Mode C also uses the next candidate's rows after the exceptional branch. A change to an unreachable row can leave the teacher trajectory law unchanged while altering labels on student paths. The stress design uses denominator $10^9$ for row probabilities.

There are $12\cdot4\cdot3=144$ blocks of tree pair, designated student and noise rate. The three teacher modes give 432 settings. Within each block, the modes and all three identifier lengths share random numbers in each of 256 independent replicates, giving $331\,776$ rows. The stress design adds two controls, OB and OL, which were not run on the first design. The inputs to both experiments, including all generator constants, are specified in the two \script{design.py} files and supplied in integer form. The scripts check that the candidate signatures of the first three levels are disjoint across designs and from the supplied smaller development trees. This is an input check, with no claim that such trees are representative of deployed systems.

\outlineentry{2}{M.3. Scores and Couplings}{subsection.M.3}
\subsection{Scores and Couplings}\label{ap:methods}

Every method ranks candidates using only the permitted observations. Clean trajectory losses enter only in evaluation. A pair score $Z_{ij}$ favors $i$ when positive, with $Z_{ji}=-Z_{ij}$. A tournament selects the smallest index minimizing $\max_i Z_{ij}$ with zero diagonal. For numerical comparisons the programs take the first index within $10^{-12}$ of the best score. Pairwise sums are divided by $T$ before this convention is applied.

\paragraph{Pool, Pair and Legacy.}
Pool is the direct single-block comparison of \app{ap:frequency}. For these inputs there are no analytic endpoints. Every inverse-count burden is at most $\eta(H-1)\le3$ and the count, localized and analytic grid budgets are unavailable. With $\eta>0$, $\alpha_0=\delta/2$ gives $K_b=123$ in \app{ap:frequency5}, so $T<2K_b$. At $\eta=0$ the smaller explicit clean remainder is the one-block remainder. On the noisy direct branch the implementation omits the common positive factor four from every pair score before resolving numerical ties.

Pool uses the multilinear extension of \eqref{eq:10} to the signed rows of all visits to an identical history. Pair inverts the channel separately in each single record. Both use the same endpoint masses and delete equal rows before taking products. Legacy keeps all factors and sets the ratio to zero at common zeros of the full products. The two designs contain respectively $90\,816$ and $98\,064$ equal candidate-pair rows, counting each setting and type separately. None is at a boundary probability. Hence common factors are strictly positive and cancel, and Pair and Legacy gave identical choices in every row of the data. The separate zero-support regression in \script{test/zero\_regression.cpp} produces contrasts $-3.96$ and $.02$ and opposite decisions. It also checks the second moments in \app{ap:frequency4}.

\paragraph{Plug.}
For $n_x$ visits with $s_x$ observed ones, start from $(s_x+1/2)/(n_x+1)$, subtract $\eta\nu_x(1)$, divide by $1-\eta$ and clip to $[0,1]$. Denote this row by $\widehat q_x$. At each visited node below an initial type and identifier $c$, add
\[
 \frac{n_c}{T}\sqrt{P_i(x\mid c)\widehat P(x\mid c)}\,D(\pi_i(\cdot|x),\widehat q_x)
\]
to candidate $i$'s loss. Here $n_c$ counts the initial history and the reaches are products of the candidate and estimated action probabilities along the path. Take the smallest total.

\paragraph{Forward losses.}
For a binary label $y$, let $p_i=(1-\eta)\pi_i(1|x)+\eta\nu_x(1)$. Brier minimizes the sum of $(p_i-y)^2$. Log minimizes negative log likelihood after clipping $p_i$ to $[.001,.999]$. In OB and OL, multiply the corresponding pairwise loss difference (loss of $j$ minus loss of $i$) by $\min(P_i(x),P_j(x))/\bar P(x)$ and use the tournament. These procedures, Plug, Zero and all three direct comparisons share the exact same uniform student trajectories and observed labels.

\paragraph{Signed and Zero.}
Signed is an online control based on the signed update of \citet[Appendix~C.3]{prior}. It samples from the current weights. For the executed index $j$, at each step independently keep the observed label with probability $1/(1+\eta)$ or replace it by an independent draw from $\nu_x$ otherwise. A keep multiplies the running weight by $(1+\eta)/(1-\eta)$ and a replacement by its negative. Use the same signed label string for all comparisons in that episode. At each prefix add the running signed weight times $k_x/P_j(x)$ times the full-product contrast favoring $i$ against $j$ to $Z_i$, with $Z_j=0$. Update $w_i$ proportionally to $w_i[1+\lambda Z_i+(\lambda Z_i)^2]$, where
\[
             \lambda=\big[32768\,((1+\eta)/(1-\eta))^{2H}\big]^{-1}.
\]
Each candidate's final score sums the floored likelihood statistic in \eqref{eq:L12} over the episodes. Zero sets $\lambda=0$. The labels affect this selection through changes in the sampling weights. With these small steps the two decisions often agree. For example, on the first design they differed on 88 of the $98\,304$ distinct setting--replicate pairs, all at zero noise. In the stress design they differed on 84 of $110\,592$ setting--replicate pairs. Signed uses the same budget and random numbers as Zero but can execute a different student, so a comparison involving Signed need not use the same trajectories.

\outlineentry{2}{M.4. Loss Evaluation and Simultaneous Uncertainty}{subsection.M.4}
\subsection{Loss Evaluation and Simultaneous Uncertainty}\label{ap:intervals}

The archived primary response is $L_{\hat i}-D_*$. An error in the index and a violation of $L_{\hat i}\le AD_*+\eps$ are distinct. In the 96 out-of-class settings of the first design the smallest target is greater than $4.9217$. For 78 other settings only the best candidate qualifies. In the stress design the largest target is below $.007057$ and the smallest loss of an incorrect candidate exceeds $.039962$. Only the best candidate qualifies in all 432 settings. Thus violation rates have different meanings across the two designs.

One implementation enumerates the clean leaf probabilities. Another uses a bottom-up affinity calculation with terminal value one. At an internal node with respective probabilities $p,q$ of playing one and child affinities $a_0,a_1$, the affinity is
\[
             \sqrt{(1-p)(1-q)}\,a_0+\sqrt{pq}\,a_1 .
\]
Average the two initial types and subtract from one. This computes the clean risk without Monte Carlo sampling. We compared the stored risks with a 50-digit recalculation after converting both to binary64. We also bounded all $624\cdot4=2496$ risks directly from the integer leaf masses. For both the decimal CSV values and their binary64 representations, the absolute discrepancies from the true risks were below $3\cdot10^{-16}$ in the first design and $1.90\cdot10^{-13}$ in the stress design. The largest stress discrepancy occurs near a support boundary. All $4992$ decisions about membership in the best set or the target set agreed.

\paragraph{Independent unit.}
We compare Pool to each other method using paired differences of excess losses. Average coupled rows within a replicate first. For an overall comparison these are the three identifier lengths in the first design and all nine mode--identifier combinations in a stress block. Thus the independent-unit counts in the Monte Carlo model are $98\,304$ and $36\,864$. When a contrast fixes part of the design, average only its included rows. Replicates within a stratum have identical distributions. Independence across distinct tapes is the ideal sampling assumption, separate from deterministic replay.

\paragraph{Intervals.}
Let $X_1,\ldots,X_n\in[-1,1]$ be the resulting independent paired differences. Pair adjacent replicate numbers within each included stratum and write $Q=\sum (X_{2j-1}-X_{2j})^2$. If $V=\sum_i\operatorname{Var}(X_i)$ then $E Q=V$. For each squared difference $Z\in[0,4]$, convexity gives $e^{-Z/4}\le1-(1-e^{-1})Z/4$. Multiplying over disjoint pairs and applying Markov's inequality bounds $V$ by $V_+$ except with probability $p$, where
\[
    p=\frac{.05}{2F},\qquad u=\log(2/p),\qquad
    V_+=\frac{Q+4\log(1/p)}{1-e^{-1}}.
\]
Use two-sided Bernstein with the deterministic $V$ and centered bound two. Its deviation probability is at most $p$ for a sum deviation of $2u/3+\sqrt{(2u/3)^2+2uV}$. Intersecting the events and taking a union bound over $F$ contrasts gives simultaneous 95\% intervals with half-width
\[
                    \frac{2u/3+\sqrt{(2u/3)^2+2uV_+}}{n}.
\]
This argument allows dependence between the estimate of $V$ and the sample mean. It concerns Monte Carlo variation on the fixed designs. We make no inference to a population of tasks.

The first family consists of seven controls times ten views (overall and the nine noise--identifier combinations). The stress family consists of nine controls times 28 views (overall and the 27 mode--noise--identifier combinations). We use $F=70$ and $F=252$ separately. For the first design the simultaneous analysis supplements the original paired summaries. Recalculation from the frozen choices changed the interval endpoints by less than $3.4\cdot10^{-14}$ in unscaled units. The decisions about exclusion of zero agreed for all 322 intervals. The counts excluding zero were 40 of 70 and 112 of 252. We round displayed interval endpoints outward.

\paragraph{Numerical enclosures.}
The script \script{validation/enclosures.py} bounds errors relative to the interval formula above at the fixed choices. For $S=10^{53}$ it floors $S$ times each leaf affinity by an integer square root. The two trees have 256 leaves in total. Thus a risk computed from the floored affinities has a one-sided error at most $256/(2S)$. A contrast of two risks has absolute error at most that same bound, which also holds after averaging a coupled replicate. For each summand of $Q$, enlarge and shrink the absolute paired difference by twice this bound, flooring the lower value at zero before squaring. Propagate both bounds through $V_+$ and the half-width by monotonicity. The script uses rational series bounds for logarithms and $e^{-1}$ and integer square roots for the final radical. This checks rounding error separately from the sampling uncertainty quantified by the intervals.

\begin{table}[!htbp]
\caption{All methods, in units of $10^{-3}$. Mean is the mean excess loss. The difference is Pool minus the listed method. A positive difference favors the listed method. Intervals are simultaneous within each design. Dashes mark an unavailable method or the reference comparison.}
\label{tab:allmethods}
\centering\small
\begin{tabular}{@{}lrrcrrc@{}}
\toprule
 &\multicolumn{3}{c}{First design} & \multicolumn{3}{c}{Stress design}\\
\cmidrule(lr){2-4}\cmidrule(l){5-7}
Method & Mean & Diff. & 95\% interval & Mean & Diff. & 95\% interval\\
\midrule
\detailrows
\bottomrule
\end{tabular}
\end{table}

\paragraph{Additional sensitivity analysis.}
None of the nine mode-C intervals for Pool minus OL in the original stress family excludes zero. A subsequent analysis adds 27 comparisons averaging the noise and identifier levels within each mode. Keeping the original 252 comparisons and enlarging the family to 279 gives a mode-C mean of $.00135278$ with interval $[.00014082,.00256475]$ in unscaled units. This aggregate is post hoc. It supports no claim about an individual noise--identifier cell. The aggregate in \tbl{tab:allmethods} over all three modes belongs to the original stress family. For the effect of the identifier length at each noise rate, see \tbl{tab:repeat}.

\begin{table}[!htbp]
\caption{Averages at each noise rate and identifier length. Repeat is the mean fraction of visits beyond the first visit to a history. Loss columns give $10^3$ times mean excess loss. The rows are descriptive, with all settings in the corresponding slice weighted equally.}
\label{tab:repeat}
\centering\small
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
Design & $\eta$ & Bits & Repeat & Pool & Pair & Brier & Log & OB & OL\\
\midrule
\visitrows
\bottomrule
\end{tabular}
\end{table}

\par
\outlineentry{2}{M.5. Replaying the Choices}{subsection.M.5}
\subsection{Replaying the Choices}\label{ap:replay}

The random number generator is SplitMix64. In the first design the stream starts at the hexadecimal value \script{0xA9535CC100000000} plus $2^{20}(512\,i+j)$ for setting $i$ and replicate $j$. For the stress design start at \script{0x64F80CB400000000} plus $2^{20}(256\,i+j)$ for block $i$ and replicate $j$. The auxiliary stream for Signed starts $2^{19}$ positions in the seed coordinate above the main stream. The supplementary files give the draw order, integer tables, tree generators and all choices. Each full replay verifies the regenerated decision digests before evaluating risks. Hashes document equality of data and code, without establishing a public registration date.

Among $294\,912$ first-design rows, Pool and Pair differed in $11\,823$. Among $331\,776$ stress rows they differed in $5659$. None differed in the respective $98\,304$ and $110\,592$ rows with no initial collision. To check the implementation shortcut for singleton groups, a separate replay disables both the singleton shortcut and the final assignment of equal scores on collision-free runs. It changes neither Pool nor Plug in any of the $626\,688$ rows. This test is separate from the common-zero regression. These are finite checks. The experiments do not run the large-budget estimators in \eqref{eq:M5} or \eqref{eq:L1}.

\outlineentry{2}{M.6. Checking the Results from the Supplement}{subsection.M.6}
\subsection{Checking the Results from the Supplement}\label{ap:checklist}

Use a fresh, writable extraction of the code archive. The following commands are independent entry points. They use local files and need no network access.

\begin{itemize}
\item[$\bullet$] \script{python3 -B check\_archive.py} verifies the file manifest, reads the archived decisions and recalculates risks, simultaneous intervals, table entries and coordinates of \fig{fig:revisits} using the Python standard library.
\item[$\bullet$] \script{bash reproduce.sh -{}-proof} compares the mathematical regressions with their recorded outputs. The \script{-{}-verify} option adds the numerical summaries and scalar checks of selected trajectories.
\item[$\bullet$] \script{bash reproduce.sh -{}-full} also compiles the C++17 simulators and regenerates both decision files. The separate command \script{bash reproduce.sh -{}-ablate} runs the experiment without the two shortcuts described above.
\end{itemize}

The reference replay uses CPython 3.12.16 and Apple clang 21 on macOS arm64. The shell commands use byte comparisons. The Python check also supports a numerical comparison of the archived analyses on other platforms. The full replay regenerated the choices before reading the regenerated risks. The file \script{additional/computed.tex} supplies the numerical rows of Tables~\ref{tab:finite}, \ref{tab:allmethods} and \ref{tab:repeat} and all six curves in \fig{fig:revisits}.

\paragraph{Count polynomials and shared records.}
For an independent check of \eqref{eq:M7}, write $g(y)=\sum_{j=0}^D g_jy^j$ as in \app{ap:upper2}. Differentiating the Poisson expectation gives
\[
       G(k)=\frac{\sum_{j<k}j!g_j}{\sum_{j=0}^D j!g_j},
       \qquad g_j=0\quad (j>D).
\]
The file \script{additional/independent.py} clears a common denominator before taking the two sums. At $(d,D)=(1,256),(2,512),(3,768)$ there are respectively 14, 30 and 47 negative weights. For independent $K_1,K_2\sim\Pois(1)$ the covariance of $G(K_1)$ and $G(K_1+K_2)$ is approximately $3.40,209.17,4833.21$ in the three cases. These computations use the finite series for $G-1$. They isolate dependence through counts alone. The script separately checks subset intersections for $1\le d\le z\le n\le41$, where the smaller set of eligible records has size $z$ inside a set of size $n$. Conditional on its chosen $d$-subset, the larger draw intersects it with probability $1-\binom{n-d}{d}/\binom nd$.

\paragraph{Converse and localization.}
The same file checks the canceled moments of \eqref{eq:M3} and the two adjacent orders in 12 examples with exact arithmetic. The script \script{additional/corners.py} checks the degree-zero case in \app{ap:proxy4} and both loss coefficients in \app{ap:local6}. The contrast between fixing a teacher and resampling it on a revisit is also tested separately. For example, for a random Bernoulli parameter $p$ at a single key, the probability of two all-zero strings of length $H$ is $\E[(1-p)^{2H}]$ when the row persists. Resampling replaces this with $(\E[(1-p)^H])^2$. The difference is a variance and can be strictly positive. This is why \eqref{eq:M4} integrates the product for all visits at once.

\paragraph{Additional checks.}
The files in \script{validation/} are standalone calculations with their numerical outputs. In particular, \script{m5.py} enumerates 21 nested subset sizes and checks the factorization in \eqref{eq:M4} on six count slices of a small marked experiment. The file \script{examples.py} computes the tail $1-Q(\lambda)$ directly by an integer recurrence before multiplying by $e^{-\lambda}$, avoiding cancellation. For the first two degrees above and $\lambda=512d$, the tails are about $1.17\cdot10^{-229}$ and $1.61\cdot10^{-455}$.

The script \script{branches.py} checks the deletions in Appendices~\ref{ap:local6} and~\ref{ap:jointbounds4} on a two-step tree at fixed mixture weights. In 32 clean cases, the first deletion removes positive mass, the second charge is zero and the clean score still has positive variance. The noisy cases include both acceptance and rejection of the cutoff. These examples check the block identities in isolation, below the public floors.